\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp thresholds for generalized jets of generic and fixed complete intersections}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{question}{Question}

\theoremstyle{remark}

\DeclareMathOperator{\Spec}{Spec}\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Sing}{Sing}\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Pic}{Pic}\DeclareMathOperator{\edim}{edim}
\DeclareMathOperator{\ord}{ord}\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\gr}{gr}\DeclareMathOperator{\inw}{in}
\DeclareMathOperator{\mld}{mld}\DeclareMathOperator{\lct}{lct}
\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\Hom}{Hom}
\newcommand{\A}{\mathbb A}\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}\newcommand{\N}{\mathbb N}
\newcommand{\cP}{\mathcal P}\newcommand{\cO}{\mathcal O}
\newcommand{\fm}{\mathfrak m}\newcommand{\fa}{\mathfrak a}

\DeclareMathOperator{\fpt}{fpt}\DeclareMathOperator{\im}{im}
\newcommand{\ini}{\operatorname{in}}
\newcommand{\fraka}{\mathfrak a}
\title[Sharp thresholds for generalized jets]{Sharp thresholds for generalized jets of generic and fixed complete intersections}
\author{Eren Ercan}
\email{eren321@gmail.com}
\subjclass[2020]{Primary 14E18; Secondary 14B05, 13A35}
\keywords{jet schemes, complete intersections, finite local algebras, F-regularity, rational singularities}
\begin{document}
\begin{abstract}
In every characteristic the sharp variable count for integral
generalized jets of generic complete intersections in $s\ge2$
source directions is $\sum_i d_i^s$. In one fewer direction it
gives rational singularities in characteristic zero and strong
$F$-regularity in positive characteristic. We determine the normal,
factorial and terminal thresholds and exact generic discrepancies.
At each prime one coefficient open controls all ordinary orders.
We prove the prediction of Ishii, Sannai and Watanabe for Fermat
hypersurfaces, sharp bounds for smooth pairs of quadrics, two classes
of triples and sums of smooth ternary cubics, quaternary quartics
or invertible forms in every degree. We give uniform bounds for all smooth
projective complete intersections. For square-zero sources we solve
the Nash problem, compute every vertex multiplier ideal and
characterize projective crepant resolutions. The bounds allow all
lengths, targets and coefficient changes preserving the residual
leading forms.
\end{abstract}
\maketitle
\tableofcontents

\section{The sharp thresholds}
The variable count for $s$ source directions is a sum of $s$th powers.
For generic equations we determine the thresholds in every
characteristic. Fixed equations require a different argument.
The finite operator in Section~\ref{sec:jetop} controls infinitely
many jet orders at once. Its trace proves the prediction of Ishii,
Sannai and Watanabe for Fermat hypersurfaces
(Theorem~\ref{main:orders}). The same method treats all smooth
intersections of two quadrics (Theorem~\ref{qci:sharp}), families
of nets of quadrics (Theorem~\ref{qci:nets}), and arbitrary sums
of smooth ternary cubics or quaternary quartics
(Theorem~\ref{thm:blocks}). In these hypersurface cases the
irreducibility question of Musta\c{t}\u{a} \cite[Question~5.10]{MustataSurvey}
has an affirmative answer at the necessary dimension, for all orders
simultaneously.

Two uniformity statements are useful here. At each prime,
Theorem~\ref{ci:uniform-open} supplies a single coefficient open
for \emph{all} ordinary orders, and Theorem~\ref{thm:joint-exact}
computes the generic discrepancies. For fixed smooth complete
intersections, Theorem~\ref{eq:all-smooth-quadrics} gives an
explicit bound for quadrics of arbitrary codimension, and
Theorem~\ref{hj:singular-codimension} treats all multidegrees
above a strength bound. A single good reduction already gives
the exact characteristic-zero discrepancies of the thirteen-variable
quadric--cubic in Corollary~\ref{ep:quadric-cubic-terminal}.

Theorem~\ref{sc:delsarte-sums} treats smooth invertible forms
in every degree using their transpose weights. For square-zero sources
the answer for a fixed smooth projective complete intersection is
exact in every multidegree. The blowup in
Theorem~\ref{sqzero:classification} has one smooth exceptional divisor.
It gives a bijective Nash map and decides the existence of a projective
crepant resolution (Theorem~\ref{sqzero:crepant}).

Let $A$ be a finite local algebra over a field $k$, with residue field
$k$. Write $\ell(A)=\dim_k A$ and
$\edim A=\dim_k\fm_A/\fm_A^2$. The generalized jet scheme $J_A(X)$
represents
\[
 T\longmapsto\Hom_k(T\times\Spec A,X).
\]
Its centre morphism $\pi_A:J_A(X)\to X$ comes from $A\to k$.
The rectangular source
$k[t_1,\ldots,t_s]/(t_1^{m_1+1},\ldots,t_s^{m_s+1})$
gives the iterated ordinary jet scheme
$J_{m_1}\cdots J_{m_s}(X)$. Our sources need no grading or
Gorenstein property, and their lengths are unrestricted.

Fix integers $d_i\ge2$ and put
\begin{equation}\label{eq:counts}
 D_s=\sum_{i=1}^c d_i^s,\qquad
 \nu_s=\begin{cases}5,&s=2,\ c=1,\ d_1=2,\\D_s,&\text{otherwise}.
 \end{cases}
\end{equation}
The coefficient space is
$\cP=\prod_i k[x_1,\ldots,x_N]_{d_i}$. A \emph{generic tuple}
means its geometric generic point. Over an uncountable algebraically
closed field, \emph{very general} means outside a specified countable
union of proper closed subsets. These qualifiers concern a single
leading tuple, which then works for every permitted source, including
sources defined over extensions of its field of definition.

\begin{maintheorem}\label{main:integrality}
In characteristic zero, let $X=V(f_1,\ldots,f_c)\subset\A^N$ be
a generic, or very general, homogeneous complete intersection of
degrees $d_1,\ldots,d_c$. The following bounds are necessary and
sufficient for the stated property to hold for every finite local source:
\begin{center}
\begin{tabular}{@{}p{.22\linewidth}>{\raggedright\arraybackslash}p{.50\linewidth}l@{}}
\toprule
Source bound & Property of every generalized jet & Exact bound\\
\midrule
$\edim A\le s$, $s\ge2$ & Geometrically integral complete intersection & $N\ge D_s$\\[3pt]
$\edim A\le s$, $s\ge2$ & Geometrically normal and factorial integral complete intersection & $N\ge\nu_s$\\[3pt]
$\edim A\le r$, $r\ge1$ & Geometrically integral complete intersection with rational singularities & $N\ge D_{r+1}$\\[3pt]
$\edim A\le r$, $r\ge1$ & Geometrically terminal and factorial integral complete intersection & $N\ge\nu_{r+1}$\\
\bottomrule
\end{tabular}
\end{center}
Every dimension is $(N-c)\ell(A)$. At each sufficient bound, the
corresponding conclusion holds for every full coefficient fibre of
\begin{equation}\label{eq:all-coefficients}
 F_i\in A[x_1,\ldots,x_N],\qquad \deg F_i\le d_i,
 \qquad (\overline F_i)_{d_i}=f_i,
\end{equation}
and every target $\eta\in A^c$. Here the bar denotes reduction to
$k$ and the subscript denotes the highest homogeneous part. Thus
nilpotent coefficients of degree $d_i$ are also arbitrary. Each map
$A^N\to A^c$ in the theorem is faithfully flat. A singular fibre
in the terminal range has no projective crepant resolution.
\end{maintheorem}

Factoriality here means that the entire affine coordinate ring is a
unique factorization domain. It follows from a class-group comparison,
so it requires no additional codimension-four condition on the
singularities of the generalized jet scheme.

\begin{maintheorem}\label{main:regularity}
Fix $r\ge1$ and a prime characteristic $p$. For a generic homogeneous
complete intersection of the prescribed degrees, every $J_A(X)$ with
$\edim A\le r$ is geometrically strongly $F$-regular if and only if
\[
                              N\ge D_{r+1}.
\]
At this bound all coefficient fibres in \eqref{eq:all-coefficients}
are geometrically strongly $F$-regular integral complete intersections
of dimension $(N-c)\ell(A)$, and their coefficient maps are faithfully
flat. For each length $\ell$ a nonempty Zariski open in $\cP$ works
simultaneously for every source of that length. Consequently the
same statement holds for very general coefficients over an
uncountable algebraically closed field of characteristic $p$.
There are no excluded primes.
\end{maintheorem}

The proof also gives quantitative control. For $N\ge D_{r+1}$ put
\begin{equation}\label{eq:kappa}
                    \kappa_r=N-\sum_{i=1}^c\sum_{j=1}^{d_i}j^r.
\end{equation}
On a homogeneous coefficient zero fibre, let $I_0$ be the ideal
generated by the $N$ original constant coordinates.

\begin{maintheorem}\label{main:discrepancies}
For a generic leading tuple and every finite local source with
$\edim A\le r$, the pair $(J_A(X),I_0^{\kappa_r})$ is sharply
$F$-pure in every positive characteristic and log canonical in
characteristic zero. Thus, in characteristic zero,
\begin{equation}\label{eq:discrepancy-bound}
 A_{J_A(X)}(E)\ge\kappa_r\ord_E(I_0)
\end{equation}
for every prime divisor over $J_A(X)$.
In characteristic zero, for generic and very general coefficients, every
source of embedding dimension at most $r+1$ gives singular codimension at least
$\kappa_r$, whenever the scheme is integral; this includes the
normal range of Theorem~\ref{main:integrality}. The same singular-codimension bound
holds after the coefficient changes in \eqref{eq:all-coefficients}.
\end{maintheorem}

We use log discrepancies, so terminality means $A_Y(E)>1$ for
exceptional prime divisors. At $r=1$, \eqref{eq:kappa} becomes
$N-\sum_i d_i(d_i+1)/2$. In higher source dimensions it is a
uniform lower bound; exact values can be larger in special families.
For a cubic in $27$ variables and $r=2$, it gives $\kappa_2=13$.

The exact hypersurface count also controls arbitrary independent scalar
polynomials. Here the number being bounded is the number of independent
summands; each summand may use any positive number of variables.

\begin{maintheorem}\label{main:scalar}
In characteristic zero, fix $d\ge2$, $s\ge2$, and put
\[
 \nu(d,s)=
 \begin{cases}
 5,&(d,s)=(2,2),\\
 d^s,&\text{otherwise}.
 \end{cases}
\]
Let $A$ be any finite algebra of geometric embedding dimension at most
$s$, and let $f_b\in A[X_b]$, $1\le b\le q$, use independent variable
sets. Suppose $\deg f_b\le d$ and every geometric residue of every
$f_b$ has degree exactly $d$. If $q\ge\nu(d,s)$, every full coefficient
fibre of $\sum_b f_b$ is geometrically integral and factorial, with
\[
                \Cl=\Pic=0
       \quad\hbox{and only ground-field scalar units}.
\]
Every fibre is a complete intersection of dimension
$(M-1)\ell(A)$, where $M$ is the total number of variables, and
the coefficient map is faithfully flat. The conclusion permits
all targets, arbitrary mixed lower-degree terms, arbitrary nilpotent
degree-$d$ coefficients, and additional independent polynomial
summands of arbitrary degrees. It is terminal when the source
embedding dimension is at most $s-1$.

The count $\nu(d,s)$ is necessary for this universal assertion.
Thus the sharp counts for sources of embedding dimension at most two
are nine cubic summands and five quadratic summands. Every assertion
persists after field extension, with no bound on the source length.
\end{maintheorem}

Musta\c{t}\u{a}'s Question~5.10 asks whether a degree-$d$ homogeneous
hypersurface with an isolated singularity has integral iterated jets
at $N\ge d^s$, and separately asks this for general coefficients
\cite{MustataSurvey}. Theorem~\ref{main:integrality} answers its very-general-coefficient
part for every $s\ge2$, and extends it to complete intersections
and all finite local sources. For hypersurfaces and $s=2$, the
very general rational-jet result of Ishii, Sannai and Watanabe
already supplies integrality \cite{ISW}. The assertion for every
smooth projective complete intersection at the same sharp counts
is a separate question.

\section{Coefficient equations and change of source}

If $X=V(f_1,\ldots,f_c)\subset\A^N$ and
$e_0=1,e_1,\ldots,e_{\ell-1}$ is a basis of $A$, substitute
$x_j=\sum_aX_{ja}e_a$ and expand
\begin{equation}\label{eq:coefficients}
                 f_i(x)=\sum_{a=0}^{\ell-1}G_{ia}e_a.
\end{equation}
These are the full $c\ell$ equations of $J_A(X)$ in $N\ell$
variables. A fibre as in \eqref{eq:all-coefficients} is defined
by the same expansion with $f_i$ replaced by $F_i-\eta_i$.

\begin{lemma}\label{lem:regular-initial}
Suppose the prescribed highest forms $h_1,\ldots,h_v$ of
$g_1,\ldots,g_v$ for a positive variable weight form a regular
sequence. Then
\[
              \inw_w(g_1,\ldots,g_v)=(h_1,\ldots,h_v).
\]
Thus the complete coefficient system has the asserted flat weighted
degeneration. Integrality and normality of the special quotient
lift to the original quotient. In positive characteristic, strong
$F$-regularity also lifts.
\end{lemma}

\begin{proof}
The first syzygies of a regular sequence are generated by the Koszul
syzygies. In a relation among the $g_i$, cancel a highest-weight
relation by a lifted Koszul syzygy and descend in weight. This proves
the equality of initial ideals and regularity of the $g_i$.
The associated graded domain criterion proves integrality.
Normality lifts in the flat weighted family: the geometrically normal
locus of its fibres is open, and positive scaling specializes every
point of a nonzero fibre to the homogeneous vertex of the normal
special fibre. The same argument applies after any field extension.
This is the positive-weight normality transfer of
\cite[Proposition~3.12(b)]{BrunsConca}.

Here is the Frobenius assertion directly. Work over a perfect field,
put $\Delta=\prod_i g_i$ and $\Delta_0=\prod_i h_i$, and choose
$0\ne a$ in the original quotient with a representative whose initial
class $a_0$ is nonzero in the special quotient. Fedder's
complete-intersection criterion and strong $F$-regularity at the
homogeneous vertex give $Q=p^e$ and a nonzero term $z^\alpha$ of
$a_0\Delta_0^{Q-1}$ with every $\alpha_j<Q$. Multiply by
$U=\prod_jz_j^{Q-1-\alpha_j}$. Every monomial of
$Ua\Delta^{Q-1}$ has weight at most that of $\prod_jz_j^{Q-1}$,
and this last monomial has nonzero coefficient. The polynomial
Cartier trace is a nonzero constant: a nonconstant output would
require strictly larger weight. After rescaling, trace with
multiplier $U\Delta^{Q-1}$ descends by the colon identity
\begin{equation}\label{eq:colon}
 ((g_i)^{[Q]}:(g_i))=(g_i)^{[Q]}+(\Delta^{Q-1})
\end{equation}
and takes $a$ to $1$. This is strong $F$-regularity. The colon
identity is the complete-intersection form of Fedder's criterion
\cite{Fedder}; algebraic closure and descent give the geometric
assertion.
\end{proof}

\begin{lemma}[Associated graded comparison]\label{lem:gr-source}
For any finite type scheme $X$, any closed subscheme $Z\subseteq X$
and any finite local source $A$,
\begin{equation}\label{eq:gr-dimension}
 \dim\pi_A^{-1}(Z)\le
 \dim\pi_{\gr_{\fm_A}A}^{-1}(Z).
\end{equation}
The sources have the same length and embedding dimension. No
homogeneity assumption on $X$ is needed.
\end{lemma}

\begin{proof}
On an affine chart let $I_A$ denote the coefficient equations
together with the residue equations for $Z$. Choose a basis $e_a$ of
$A$ adapted to powers of $\fm_A$, with orders $\nu_a$, and give
$X_{ja}$ weight $\nu_a$. In the coefficient of $e_a$ a product
has weight at most $\nu_a$. Its part of weight $\nu_a$ is the
coefficient over $A_0=\gr_{\fm_A}A$, possibly zero. The residue
equations have weight zero. Thus
\[
 I_{A_0}\subseteq\operatorname{in}_\nu I_A,\qquad
 \dim V(I_{A_0})\ge\dim V(\operatorname{in}_\nu I_A)=\dim V(I_A).
\]
For the equality refine the nonnegative weight by a monomial order.
Taking the weight initial ideal and breaking ties gives the same
monomial ideal as the refinement, even with weight-zero variables.
Finally $J_A(U)=\pi_A^{-1}(U)$ for each open $U$, since
$\operatorname{Spec}(A\otimes_k R)$ is a nilpotent thickening of
$\operatorname{Spec}R$. Take maxima
over a finite affine cover.
\end{proof}

\begin{lemma}[Source comparison]\label{lem:quotient}
Let $X$ be an integral local complete intersection of dimension $n$,
let $Z\subseteq X$ be closed, and let $B\twoheadrightarrow A$ be a
quotient of finite local sources. If $A$ is positively graded with
$A_0=k$, then
\[
 \dim\pi_A^{-1}(Z)\le\dim\pi_B^{-1}(Z)
                         -(\ell(B)-\ell(A))n.
\]
Consequently integrality, or normal integrality, of all rectangular
$s$-source schemes is equivalent to the same property for all finite
local sources of embedding dimension at most $s$. Their dimension
is $n\ell(A)$ and they are local complete intersections. Any fixed
lower bound on singular codimension transfers in the same way.
\end{lemma}

\begin{proof}
In a local embedding with $N$ coordinates and $c$ equations,
take a largest-dimensional component $T$ of $\pi_A^{-1}(Z)$.
Positive grading contracts it to a constant jet: the connected
multiplicative group preserves each component, and its action
extends to zero. Such a constant jet lifts to $B$. Above $T$,
the ambient coefficient space has $N(\ell(B)-\ell(A))$ additional
coordinates, subject to $c(\ell(B)-\ell(A))$ further equations.
The intersection is nonempty, so Krull's height inequality gives
the displayed bound. This is the closed-centre form of the usual
source-quotient argument \cite[Proposition~4.14]{MustataSurvey}.

Every graded source on $s$ generators is a quotient of a sufficiently
large rectangular source. Apply the bound to $Z=X$ and to
$Z=X_{\rm sing}$. The open over $X_{\rm sm}$ is smooth and integral
of dimension $n\ell(A)$, while every component of the coefficient
scheme has at least that dimension. A strict dimension bound on
its complement gives integrality and the expected complete-intersection
height. At a coefficient point, the Jacobian is the underlying
$k$-linear map of the source-linear differential
$df:A^N\to A^c$. By Nakayama's lemma it is surjective exactly
when its residual differential is surjective. Thus
\begin{equation}\label{eq:sing-support}
                    (J_A(X))_{\rm sing}=\pi_A^{-1}(X_{\rm sing})
\end{equation}
as reduced subsets. Codimension at least two gives normality by
Serre's criterion. Lemma~\ref{lem:gr-source} transfers the same
bounds from graded to arbitrary sources.
\end{proof}

We will use the classical characteristic-zero criteria
\begin{equation}\label{eq:jet-criteria}
 \begin{array}{rcl}
 Y\text{ rational lci}&\Longleftrightarrow&J_m(Y)\text{ integral for every }m,\\
 Y\text{ terminal lci}&\Longleftrightarrow&J_m(Y)\text{ normal for every }m.
 \end{array}
\end{equation}
The first is Musta\c{t}\u{a}'s theorem \cite{MustataCanonical};
the second follows from the jet formula for minimal log discrepancies
\cite[Theorem~1.3]{EinMustataAdjunction}. Canonical and rational singularities coincide
for normal local complete intersections.

\section{A squarefree coefficient system over every finite source}\label{sec:squarefree}

Fix $d\ge2$ and $r\ge1$. Index $d^r$ blocks by
$b\in\{0,\ldots,d-1\}^r$ and set
\begin{equation}\label{eq:model}
                P_{d,r}=\sum_b\prod_{i=0}^{d-1}x_{b,i}.
\end{equation}
There are $d^{r+1}$ original variables. First let
$A=k[t_1,\ldots,t_r]/I$ be a finite monomial algebra, with finite
lower set $\Lambda\subset\N^r$ of standard exponents. Write
$X_{b,i}=\sum_{\beta\in\Lambda}X_{b,i,\beta}t^\beta$ and
$P_{d,r}(X)=\sum_{\alpha\in\Lambda}G_\alpha t^\alpha$.
Define $\delta_i(b)_j=1$ if $i<b_j$, and $0$ otherwise.

\begin{proposition}\label{prop:residue}
There is a positive integral weight for which the full coefficient
system is a Gr\"obner basis with pairwise relatively prime squarefree
leading monomials
\begin{equation}\label{eq:leading}
 M_\alpha=\prod_{i=0}^{d-1}X_{b,i,q+\delta_i(b)},
 \qquad \alpha=dq+b,
 \quad 0\le b_j<d.
\end{equation}
Each selected coefficient is one. The quotient is a geometrically
integral complete intersection of dimension $(d^{r+1}-1)\ell(A)$.
\end{proposition}

\begin{proof}
Begin with weights
\begin{equation}\label{eq:residue-weight}
 w(X_{b,i,\beta})=-\sum_{j=1}^r
                     (d\beta_j-d\delta_i(b)_j+b_j)^2.
\end{equation}
For a term in the $b$-block of $G_\alpha$, let its factor exponents
be $\beta_i$ and put $y_i=d\beta_i-d\delta_i(b)+b$.
Then $\sum_i y_i=d\alpha$, and
\[
                    \sum_i\|y_i\|^2\ge d\|\alpha\|^2.
\]
Equality holds exactly when every $y_i=\alpha$. This forces
$b\equiv\alpha\pmod d$ and the unique allocation
$\beta_i=q+\delta_i(b)$. These exponents lie in $\Lambda$ because
they are coordinatewise at most $\alpha$. Independently labelled
factor variables make its coefficient one. Adding a large common
integer to the weights makes them positive, without changing any
comparison among the degree-$d$ monomials.

For each fixed $(b,i)$ the map $q\mapsto q+\delta_i(b)$ is
injective. Hence the displayed leading monomials are squarefree
and pairwise relatively prime. Buchberger's relatively-prime
criterion proves the Gr\"obner-basis assertion, and their
regularity proves the height and dimension statements.

In the block $b_*=(d-1,\ldots,d-1)$ the first $d-1$ factors
in every selected monomial have positive source order. Their
original constants do not occur. Their product $c$ is therefore
a nonzerodivisor on the initial quotient, and hence on the
coefficient quotient. After inverting $c$, the first $d-1$
source-valued factors of this block are units. The equation
$P_{d,r}(X)=0$ solves uniquely for its last source-valued factor.
The localized quotient is a polynomial localization, so is a
domain. Injectivity of localization proves the original domain
assertion, also after any field extension.
\end{proof}

\subsection{All permanently unused constant coordinates}

The same leading monomials provide a larger splitting factor.
A constant variable $X_{b,i,0}$ can occur in \eqref{eq:leading}
only if $q=0$ and $\delta_i(b)=0$, or equivalently if
$i\ge\max_j b_j$. Put
\begin{equation}\label{eq:K}
 K_{d,r}=\prod_b\prod_{0\le i<\max_jb_j}X_{b,i,0},\qquad
 k_{d,r}=\deg K_{d,r}=d^{r+1}-\sum_{j=1}^d j^r.
\end{equation}
The count follows from
$\sum_b(d-\max b)=\sum_{j=1}^d j^r$.
This $K_{d,r}$ is independent of the lower set $\Lambda$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.96cm,y=1.31cm,font=\small]
 \foreach \a in {0,1,2}{
  \node at (\a+.5,-.35) {$b_1=\a$};
  \node[anchor=east] at (-.12,\a+.5) {$b_2=\a$};
  \foreach \b in {0,1,2}{
   \draw[gray!45,fill=blue!2] (\a,\b) rectangle +(1,1);
   \pgfmathtruncatemacro{\mx}{max(\a,\b)}
   \node[font=\footnotesize] at (\a+.5,\b+.76) {$\max b=\mx$};
   \foreach \i in {0,1,2}{
    \ifnum\i<\mx
     \fill[orange!80!black] (\a+.23+.27*\i,\b+.38) circle (.055);
    \else
     \draw[blue!65!black,fill=white] (\a+.23+.27*\i,\b+.38) circle (.055);
    \fi
    \node[font=\scriptsize] at (\a+.23+.27*\i,\b+.15) {$\i$};
   }
  }
 }
 \node[anchor=west,text width=5.4cm,align=left] at (3.45,2.1)
  {$d=3$, $r=2$: each block has three original constant coordinates.};
 \fill[orange!80!black] (3.5,1.42) circle (.055);
 \node[anchor=west] at (3.64,1.42) {factor of $K_{3,2}$};
 \draw[blue!65!black,fill=white] (3.5,.94) circle (.055);
 \node[anchor=west] at (3.64,.94) {potentially used by $M_\alpha$};
 \node[anchor=west] at (3.45,.35) {$\deg K_{3,2}=27-(1+4+9)=13$.};
\end{tikzpicture}
\caption{The omitted original constants in the cubic two-source
residue construction. The filled points mark constants omitted by every selected
monomial for every finite lower set of source exponents.
The product of these constants supplies the discrepancy exponent in Theorem~\ref{main:discrepancies}.}
\label{fig:omitted}
\end{figure}

\begin{proposition}\label{prop:splitting-model}
In every prime characteristic, the coefficient ring of
$P_{d,r}$ over every finite local source of embedding dimension
at most $r$ is geometrically strongly $F$-regular. For monomial
sources, with $\Delta=\prod_\alpha G_\alpha$, the exact witness is
\begin{equation}\label{eq:one-Frobenius}
              (K_{d,r}\Delta)^{p-1}\notin(X_{b,i,\beta}^{p}).
\end{equation}
The pair with the original constant ideal to exponent $k_{d,r}$
is globally sharply $F$-pure. The same witness holds for arbitrary
sources in an adapted standard basis.
\end{proposition}

\begin{proof}
The leading monomial of $K_{d,r}\Delta$ is squarefree, since
all the $M_\alpha$ are disjoint and omit $K_{d,r}$. This proves
\eqref{eq:one-Frobenius} in every characteristic. Complement that
monomial to the product of all coefficient variables to exponent
$p-1$. Polynomial Cartier trace, followed by rescaling, takes
$K_{d,r}^{p-1}$ to $1$ on the quotient by \eqref{eq:colon}.
Homogeneity rules out nonconstant trace output. Precomposing
with multiplication by $K_{d,r}^{p-2}$ gives a map taking
$K_{d,r}$ to $1$. The localization at $K_{d,r}$ is regular by
the elimination in Proposition~\ref{prop:residue}, so
Glassbrenner's criterion proves strong $F$-regularity
\cite{Glassbrenner}. Iterating the first splitting gives a
splitting of $K_{d,r}^{p^e-1}\in I_0^{k_{d,r}(p^e-1)}$,
which is the asserted ideal-pair statement.

For an arbitrary source, present $A=k[t_1,\ldots,t_r]/I$ and
choose a positive integral Gr\"obner weight $v$ for $I$.
Its monomial initial algebra has the same standard basis
$\{t^\beta:\beta\in\Lambda\}$. In a normal-form reduction of
$t^\gamma$, every occurring standard monomial $t^\beta$ has
$v\cdot\beta<v\cdot\gamma$, unless $\gamma=\beta$ was already
standard. Give $X_{b,i,\beta}$ weight $C-v\cdot\beta$, with
$C$ large. The prescribed highest parts of the complete coefficient
system are exactly those of the monomial algebra. Their regularity
makes them the full initial ideal by Lemma~\ref{lem:regular-initial}.
Refining by \eqref{eq:residue-weight} lifts the same surviving
coefficient. The constant coordinates, and hence $K_{d,r}$, are
preserved. Unit-factor elimination works in every local algebra,
so the preceding trace argument applies unchanged.
\end{proof}

For degrees $d_1,\ldots,d_c$, use the $c$ models $P_{d_i,r}$
in disjoint sets of coordinates. Add $N-D_{r+1}$ free original
coordinates if needed. Multiply the $K_{d_i,r}$ and all the
surplus original constants to obtain $K$. Its degree is
$\kappa_r$ in \eqref{eq:kappa}. All coefficient leading
monomials remain disjoint, and each of the $c$ equations can
be solved on $D(K)$. Propositions~\ref{prop:residue} and
\ref{prop:splitting-model}, including their exact one-Frobenius
certificate, therefore hold for this complete-intersection model.

\section{One leading tuple for every source}

It remains to justify the order of the quantifiers: the leading
tuple must work for all finite source algebras, even when their
multiplication tables depend on its coefficients.

\begin{proposition}\label{prop:uniform-open}
Assume $r\ge1$ and $N\ge D_{r+1}$. In characteristic $p>0$,
for every $\ell$ there is a nonempty open $U_{\ell,p}\subset\cP$
such that, for every geometric tuple in this open and every
length-$\ell$ local source with embedding dimension at most $r$,
its homogeneous coefficient scheme is a geometrically integral
complete intersection, is strongly $F$-regular, and its pair with
$I_0^{\kappa_r}$ is sharply $F$-pure.
\end{proposition}

\begin{proof}
Every such source is a quotient of
$B_{\ell,r}=k[t_1,\ldots,t_r]/(t_1,\ldots,t_r)^\ell$.
Let $H$ be the reduced closed subscheme of the Grassmannian of
rank-$\ell$ quotients of $B_{\ell,r}$ on which the kernel is an
ideal. It is projective and has a tautological locally free algebra
$\mathcal A$ of rank $\ell$. All geometric source algebras occur.
Its augmentation to $\cO_H$ is well defined: the universal ideal
has zero constant term at every geometric point, so its map to
$\cO_H$ vanishes on the reduced base. The unit splits the
augmentation. We can therefore choose local bases $1,e_1,\ldots,e_{\ell-1}$
with every $e_a$ in the augmentation kernel, so the original constant
coordinates are preserved by changes of such a basis.

Over $\cP\times H$, evaluation in $\mathcal A$ gives the full
$c\ell$ homogeneous equations in the rank-$N\ell$ coefficient
bundle. The condition that their zero scheme has dimension
$(N-c)\ell$ is open, by upper semicontinuity for its projectivization.
Krull's height bound makes their sequence regular there. The model
of Section~\ref{sec:squarefree} satisfies this condition over every point of $H$.

On a basis chart put $q=p-1$ and consider the finite linear map
\begin{equation}\label{eq:certificate-map}
 k[X_{1,0},\ldots,X_{N,0}]_{\kappa_r q}
 \longrightarrow k[X_{j,a}]/(X_{j,a}^p),
 \qquad h\longmapsto h\Delta^q.
\end{equation}
Its matrix varies polynomially with the coefficients and the
source multiplication table. Nonvanishing is open. It is invariant
under a change of source basis: the original constants are
preserved, the Frobenius-power ideal is stable under invertible
linear coordinate changes, and the complete-intersection colon
generator changes by the $(p-1)$st power of the determinant of
the equation-basis change. That last equality holds modulo the
Frobenius powers of the coefficient equations, which themselves
lie in $(X_{j,a}^p)$. The model satisfies this open condition at
every point, with $h=K^q$.

Intersect these two opens on $\cP\times H$. Its complement has
closed image under the proper projection to $\cP$. Removing that
image gives a nonempty open in coefficient space containing the model.
Intersect further with the nonempty open of smooth projective
complete intersections. Irreducibility of $\cP$ preserves
nonemptiness, although the product model need not lie in this
second open.

For a tuple in the resulting open and any geometric source,
choose $h$ with nonzero image in \eqref{eq:certificate-map}.
Complementary-monomial trace gives an $R$-linear map with
$\phi(F_*h)=1$. Precomposition gives a Frobenius splitting,
so $R$ is reduced. If $ha=0$, then
$\phi(F_*(ha^p))=a=0$, so $h$ is a nonzerodivisor. Its positive
degree in original constants makes $D(h)$ lie above the punctured
smooth residual cone. The source-valued Jacobian and Nakayama's
lemma make $R_h$ regular. Glassbrenner's criterion gives strong
$F$-regularity. Normality and homogeneity give integrality, because
all irreducible components contain the vertex and normal components
are disjoint. The degree of $h$ gives the stated pair splitting.
\end{proof}

The geometric generic point belongs to every $U_{\ell,p}$, including
after arbitrary field extension. Over an uncountable algebraically
closed field, their countable intersection gives the corresponding
very general tuple. This proves the positive-characteristic homogeneous
assertions with their full source quantifier.

\subsection{Characteristic zero and normality one source dimension higher}

The explicit model of Section~\ref{sec:squarefree} has rational singularities in
characteristic zero for every fixed finite source. Indeed, spread
the source multiplication table to finite type over $\Z$; every
good positive-characteristic fibre is strongly $F$-regular by
Proposition~\ref{prop:splitting-model}. The rational-singularity
criterion applies \cite{Hara,MehtaSrinivas}. In particular the
model's coefficient schemes are normal. The projectivized coefficient
and singular schemes over $\cP\times H$ then give a nonempty
coefficient open on which all sources of each fixed length give
normal complete intersections. This supplies normality for generic
characteristic-zero coefficients before applying the ideal-pair
comparison below.

\begin{proposition}\label{prop:generic-pair}
For the geometric generic characteristic-zero leading tuple,
for every finite local source of embedding dimension at most $r$,
the pair $(J_A(X),I_0^{\kappa_r})$ is log canonical.
Every such scheme is canonical, and it is terminal when
$\kappa_r\ge2$.
\end{proposition}

\begin{proof}
The source may be defined over an extension of the coefficient
function field. Choose a model over an integral finite type
$\Z$-algebra $\Lambda$ whose spectrum dominates the coefficient
parameter space over $\Z$, and localize to retain the finite free
source, its residue map, its generator bound and the complete-intersection
coefficient equations. Every nonempty open in $\Spec\Lambda$
has constructible dominant image, hence contains an open in the
coefficient space after localization. In every sufficiently large
characteristic, that image meets the nonempty open $U_{\ell,p}$
of Proposition~\ref{prop:uniform-open}. The good reductions
therefore form a dense set of closed points of $\Spec\Lambda$.
They give sharp $F$-purity of the specified ideal pair, including
when the source depends on the generic coefficients.

Dense sharply $F$-pure type implies log canonicity
\cite[Remark~2.5(2)]{Takagi}. This gives
\eqref{eq:discrepancy-bound}. The projective complete intersection
is smooth, so \eqref{eq:sing-support} identifies the singular
support with $V(I_0)$. Every divisor centred there has
$\ord_E(I_0)\ge1$. At $N\ge D_{r+1}$, formula \eqref{eq:kappa}
gives $\kappa_r\ge1$, so these log discrepancies are at least
one. The complement is smooth; hence the scheme is canonical.
If $\kappa_r\ge2$, every exceptional divisor has log discrepancy
greater than one, which proves terminality.
\end{proof}

At the critical count the contribution of a degree-$d$ block is
$d^{r+1}-\sum_{j=1}^d j^r$. It equals one only for $d=2,r=1$;
it is at least two in every other case. The sum of two or more
block contributions is at least two. Thus the terminal bound
is $D_{r+1}$ except for one ordinary quadratic equation, where
adding a fifth variable gives $\kappa_1=2$.

By \eqref{eq:jet-criteria}, rationality of all rectangular
$r$-source schemes gives integrality of all rectangular
$(r+1)$-source schemes. Terminality gives their normality.
Lemma~\ref{lem:quotient} then treats every finite local source
of embedding dimension at most $r+1$. This proves the generic
sufficient bounds for integrality and normality in Theorem~\ref{main:integrality}.

The same method gives the quantitative singular bound in Theorem~\ref{main:discrepancies}.
For a normal local complete intersection $Y$ with canonical
singularities, the jet formula for minimal log discrepancies
\cite{EinMustata,EinMustataAdjunction} gives
\begin{equation}\label{eq:mld-jets}
 \mld(Y_{\rm sing};Y)=
 \inf_{m\ge0}\left((m+1)\dim Y
              -\dim\pi_m^{-1}(Y_{\rm sing})\right).
\end{equation}
Each parenthesis is the singular codimension of $J_m(Y)$,
by \eqref{eq:sing-support}. Proposition~\ref{prop:generic-pair}
therefore gives codimension at least $\kappa_r$ for every
rectangular $(r+1)$-source scheme. The closed-centre comparison
in Lemma~\ref{lem:quotient} gives the same bound for all sources.

For completeness, these assertions also have the claimed single
very general leading tuple. Fix a length $\ell$ and a source-generator
bound $s$. Over the proper source parameter $H_{\ell,s}$,
projectivize the homogeneous coefficient zero scheme and its
closed locus defined by the coefficient Jacobian minors. Upper
semicontinuity of their fibre dimensions makes expected dimension
and any prescribed singular-codimension bound an open condition.
For integrality alone, use the locus above the residual vertex
with the strict bound $\dim\pi_A^{-1}(0)<(N-c)\ell$.
The generic point satisfies these conditions for every geometric
source by the preceding proof. Properness removes the image of
the closed bad locus and gives a nonempty open in coefficient space for
this length. Their countable intersection gives one very general
tuple. Rationality and terminality for sources one dimension
lower follow again from \eqref{eq:jet-criteria}. This completes
the homogeneous sufficient parts of Theorems~\ref{main:integrality}--\ref{main:discrepancies}.

\section{All target values and source-valued coefficients}

\begin{proposition}\label{prop:coefficient-freedom}
Fix a leading tuple for which every homogeneous coefficient scheme
over sources in a specified embedding-dimension class is integral,
or normal integral, of the expected dimension. The same property
holds for every fibre in \eqref{eq:all-coefficients}. Strong
$F$-regularity transfers in positive characteristic. Normality
one source dimension higher gives terminality for the full fibres
in characteristic zero.
\end{proposition}

\begin{proof}
Choose a basis $e_a$ of $A$ adapted to powers of its maximal ideal,
with orders $\nu_a$ and $e_0=1$. Give the coefficient variables
positive weights $w(X_{ja})=C+\nu_a$. In the coefficient of $e_a$
in $F_i-\eta_i$, a residual term of degree $d_i$ has weight at
most $d_iC+\nu_a$, and the part of exactly that weight is the
coefficient of $f_i$ in $\gr_{\fm_A}A$.

Indeed a nilpotent degree-$d_i$ coefficient of order $v>0$ forces
the sum of the orders of its variable factors to be at most
$\nu_a-v$. A term of smaller polynomial degree has smaller
weight once $C$ is large. Every target term also lies below
the specified weight. Thus all nilpotent top-degree coefficients,
all lower terms and the target disappear in the same initial
system, whose equations are the full regular coefficient sequence
over $\gr_{\fm_A}A$. Lemma~\ref{lem:regular-initial} proves
the integral, normal and strong $F$-regular assertions.

A singular-codimension bound transfers as well. Each full Jacobian
minor has prescribed highest part equal to the corresponding minor
of the initial system whenever the latter is nonzero. Thus the
initial ideal of the singular scheme contains the initial coefficient
equations and their maximal Jacobian minors. Dimensions of the
coefficient fibres agree, so the singular codimension cannot decrease.

For a full coefficient fibre $Y$ over $A$, its ordinary jet $J_m(Y)$
is the same coefficient fibre over
$A\otimes_k k[u]/(u^{m+1})$, with coefficients and targets extended
constantly. Its source embedding dimension increases by at most
one. Integrality of all these jets proves rationality, and
normality of all of them proves terminality, by
\eqref{eq:jet-criteria}. This also handles nilpotent leading
coefficients without a separate deformation theorem for terminal
singularities.

Every fibre is nonempty because its initial complete-intersection
ideal is proper. Every fibre has dimension $(N-c)\ell(A)$.
The coefficient morphism is between affine spaces of dimensions
$N\ell(A)$ and $c\ell(A)$; miracle flatness gives flatness,
and nonemptiness of all geometric fibres gives faithful flatness.
\end{proof}

Finite nonlocal sources are included after geometric decomposition
into their local factors. The coefficient schemes and their
ordinary jets are products, so the asserted properties descend
from the local-factor statements. The source bound in this form
means the maximum geometric embedding dimension of a local factor.
For each fixed length the tautological algebra on
$\operatorname{Hilb}^{\ell}(\A^r)$ consequently gives one relative
coefficient morphism whose geometric fibres have the properties
above. The Hilbert scheme itself need not be smooth.

\section{Divisor classes and factoriality}

The next statement applies to local complete intersections beyond
those of the preceding theorems.

\begin{theorem}\label{thm:divisors}
Let $A$ be a finite local $k$-algebra with residue field $k$ and
length $\ell$. Let $X$ be a local complete intersection such that
$J_A(X)$ is geometrically integral and geometrically normal. Then
$X$ is geometrically normal and integral, the generalized jet
scheme has the expected dimension and is a local complete intersection,
and
\begin{equation}\label{eq:class-pic-canonical}
 \Cl(J_A(X))\simeq\Cl(X),\qquad
 \Pic(J_A(X))\simeq\Pic(X),\qquad
 \omega_{J_A(X)}\simeq\pi_A^*\omega_X^{\otimes\ell}.
\end{equation}
The class and Picard isomorphisms are compatible, and the Picard
isomorphism is pullback with inverse the constant section. Thus
local factoriality, $\Q$-factoriality and, in the affine case,
unique factorization are equivalent for $X$ and $J_A(X)$.

For source-valued equations, let $Y$ be the full coefficient fibre
and $X$ its residual fibre. If both are geometrically normal and
integral complete intersections of the expected dimensions, then
$\Cl(Y)\simeq\Cl(X)$, and their groups of global units agree.
This second statement requires no section.
\end{theorem}

\begin{proof}
For a smooth scheme $U$, the map $J_A(U)\to U$ is a tower of
vector-bundle torsors. Choose successive quotients of $A$ whose
kernels are one-dimensional socle ideals. Each lifting problem is
locally solvable by formal smoothness, and differences of lifts
are derivations into that kernel. Its translation bundle is the
pullback of $T_U$, up to tensoring with a one-dimensional constant
space. The same argument applies to lifting a smooth residual
scheme through a deformation over $A$.

Pullback by a vector-bundle torsor over a regular scheme preserves
Picard groups. Locally the torsor is affine space; its units are
the units of the base, and polynomial rings over regular local
rings are factorial. The low-degree Leray sequence for $\mathbb G_m$
therefore gives $\Pic(J_A(U))\simeq\Pic(U)$.

The constant section makes the local coordinate rings of $X$
retracts of the corresponding normal domains for $J_A(X)$.
A retract of a normal domain is a normal domain: if $a/b$ in
the smaller fraction field is integral, normality puts it in
the larger ring, and applying the retraction to $b(a/b)=a$
puts it in the smaller ring. The open above $U=X_{\rm sm}$
has dimension $\ell\dim X$, so integrality gives the expected
height of all coefficient equations. They form a regular sequence.
Equation \eqref{eq:sing-support} and normality show that the
complements of $U$ and $J_A(U)$ have codimension at least two.
Removing these complements preserves class groups, giving
\[
 \Cl(X)=\Pic(U)\simeq\Pic(J_A(U))=\Cl(J_A(X)).
\]
For a line bundle $L$ on $J_A(X)$, restriction to $J_A(U)$ identifies
it with the pullback of its restriction along the constant section.
Line bundles on a normal scheme extend uniquely across a subset
of codimension at least two, so this identification extends to
all of $J_A(X)$. This proves the compatible Picard isomorphism.
Equality of Picard and class groups characterizes local factoriality;
torsion of their quotient characterizes $\Q$-factoriality, while
vanishing of the affine class group characterizes unique factorization.

Taking determinants of cotangent bundles along the $\ell-1$
smooth lifting steps gives the canonical-bundle formula over $U$.
Both sides are line bundles, since both schemes are local complete
intersections; the same codimension-two extension gives the formula
everywhere. It generalizes the smooth ordinary-jet formula of
Ishii \cite{Ishii}.

For source-valued equations, the source-linear Jacobian shows again
that the full fibre is smooth exactly above the smooth locus of
its residual fibre. Over that locus, the lifting schemes are the
same vector-bundle torsors, and their complements have codimension
at least two. The class-group argument therefore remains valid.
A constant section is unnecessary for this part.
Units also pull back through a vector-bundle torsor and extend
across a codimension-two subset of a normal variety, proving the
units assertion.
\end{proof}

\begin{proposition}\label{prop:factorial}
Suppose the homogeneous leading complete-intersection cone is
geometrically integral, regular in codimension three, and has
dimension $N-c\ge4$. Then every residual affine fibre of every
lower-degree perturbation is geometrically factorial and has only
scalar units. The same holds for every geometrically normal integral
full coefficient fibre of expected dimension with those residual
highest forms, after every field extension.
\end{proposition}

\begin{proof}
Write $n=N-c$ and denote the leading cone by $X_0$.
Lemma~\ref{lem:regular-initial} gives geometric integrality of the
affine perturbation $X$. The prescribed highest parts of its
nonzero maximal Jacobian minors are those of $X_0$, so
$\dim\Sing X\le\dim\Sing X_0\le n-4$.

Homogenize in a new coordinate $t$. Modulo $t$, the equations
are the original regular sequence, so the homogenized equations
are a regular sequence and $t$ is a nonzerodivisor in their
quotient. Localizing at $t$ gives the integral ring
$\Gamma(X,\cO_X)[t,t^{-1}]$. Thus the projective closure
$\overline X$ is an integral complete intersection, with reduced
irreducible boundary $S=\Proj\Gamma(X_0,\cO_{X_0})$.
At infinity, a rank drop in its Jacobian implies a rank drop
in the leading Jacobian, so
$\Sing\overline X\cap S\subseteq\Sing S$ has dimension at most
$n-5$. Together with the affine estimate, this makes
$\overline X$ regular in codimension three.

Grothendieck's complete-intersection factoriality criterion and
the projective Grothendieck--Lefschetz theorem therefore give
\[
 \Cl(\overline X)=\Pic(\overline X)
                       =\Z[\cO_{\overline X}(1)]
\]
\cite[Expos\'e XI, Theorem 3.13 and Corollary 3.14;
Expos\'e XII, Corollary 3.7]{SGA2}. The Picard theorem does not
require smoothness. Removing the single hyperplane divisor $S$
kills the generator, so $\Cl(X)=0$. The divisor of a unit on
$X$ is supported on $S$; its class forces that divisor to be
zero, and proper geometric integrality makes the unit a scalar.
This proof works over the original field and every extension.
Theorem~\ref{thm:divisors} gives the full coefficient-fibre assertion.
\end{proof}

At $N\ge\nu_s$ and $s\ge2$, one has $N-c\ge4$ in every case.
Proposition~\ref{prop:factorial} proves the factorial assertions
of Theorem~\ref{main:integrality}. For the genuine homogeneous generalized jet, its
canonical line bundle is trivial by \eqref{eq:class-pic-canonical}.
A projective crepant resolution of a terminal fibre would be small.
A relatively ample Cartier divisor would push forward to a Cartier
divisor on the factorial target, and its pullback would have zero
degree on every contracted curve. This contradicts relative
ampleness unless the morphism is an isomorphism. Thus a singular
terminal fibre admits no projective crepant resolution.

\subsection{Divisors over a varying source and coefficient base}

\begin{theorem}\label{thm:relative-divisors}
Let $f:Y\to B$ be faithfully flat and of finite type, with $Y$ and
$B$ normal integral varieties and every geometric fibre integral.
If the generic fibre over $K=k(B)$ has zero class group and
$\Gamma(Y_K,\cO_{Y_K})^\times=K^\times$, then pullback gives
compatible isomorphisms
\begin{equation}\label{eq:relative-divisors}
 \Cl(B)\simeq\Cl(Y),\qquad \Pic(B)\simeq\Pic(Y),\qquad
 \Gamma(B,\cO_B)^\times\simeq\Gamma(Y,\cO_Y)^\times.
\end{equation}
\end{theorem}

\begin{proof}
Flatness and the dimension formula imply that every vertical
prime divisor lies over a prime divisor of $B$.
The inverse image of a base prime divisor is integral: locally,
flatness embeds its coordinate ring in its integral generic
fibre. Reducedness gives multiplicity one. Divisor localization
and generic factoriality therefore make all classes on $Y$
pullbacks of base divisors.

If $f^*D=\operatorname{div}(h)$, the divisor of $h$ on the
generic fibre is zero. Normality and the assumed generic units
give $h\in K^\times$. The multiplicity-one comparison then gives
$D=\operatorname{div}_B(h)$, proving injectivity on class groups.
The same reasoning proves the units assertion.

For Picard groups, ordinary flat pullback of a rank-one reflexive
sheaf is reflexive: duals of finite presentations commute with
flat base change, hence so do double duals
\cite[Tag 0EBF]{StacksFamilies}. This pullback agrees in
codimension one with the divisorial sheaf of the pulled-back
divisor, so they agree everywhere. If the pullback is a line
bundle, faithful flatness descends its invertibility. Thus the
class-group isomorphism identifies exactly the Cartier classes,
which proves the compatible Picard isomorphism.
\end{proof}

\begin{corollary}\label{cor:source-family}
Let $\mathcal A$ be a finite locally free algebra of rank $\ell$
on a normal integral parameter variety $B$. Let $Y$ be a coefficient
fibre of $c$ equations in the vector bundle $\mathcal A^{\oplus M}$,
with target in $\mathcal A^{\oplus c}$. Suppose every fibre, after
every extension of its residue field, is factorial and integral of
the expected dimension
$(M-c)\ell$, and has only scalar units. Then $Y\to B$ is faithfully
flat, satisfies \eqref{eq:relative-divisors}, and
\begin{equation}\label{eq:family-dualizing}
                \omega_{Y/B}\simeq
                       f^*(\det\mathcal A)^{c-M}.
\end{equation}
If $B$ is Gorenstein, then
$\omega_Y\simeq f^*(\omega_B\otimes(\det\mathcal A)^{c-M})$.
\end{corollary}

\begin{proof}
The coefficient equations are a fibrewise regular sequence in a
vector bundle. They give a flat relative complete intersection
\cite[Tag 00MG]{StacksFamilies}; nonempty fibres give faithful
flatness. A flat morphism with normal geometric fibres over a
normal base has normal total space. Integral fibres give an
integral total space, so Theorem~\ref{thm:relative-divisors} applies.
The ambient vector bundle has relative canonical line
$(\det\mathcal A)^{-M}$, and the equations are a regular section
of $\mathcal A^{\oplus c}$. Adjunction gives
\eqref{eq:family-dualizing}.
\end{proof}

The normality assumption concerns the chosen parameter base.
For Hilbert schemes of sources, one may apply the corollary after
pullback to any normal integral parameter variety. The centre
map of a singular coefficient fibre is generally not flat, so
Theorem~\ref{thm:relative-divisors} is a separate comparison from
Theorem~\ref{thm:divisors}.

\section{Arbitrary scalar polynomials}

\begin{proof}[Proof of Theorem~\ref{main:scalar}]
Section~\ref{app:fermat} proves the fixed Fermat input:
in characteristic zero, the generalized jets of
$\sum_{b=1}^q t_b^d=0$ over every source of embedding dimension
at most $s$ are normal integral complete intersections exactly
at $q\ge\nu(d,s)$, and are terminal one source dimension lower.

Work first geometrically with a local source. In each independent
block choose a direction $t_b$ on which the residual leading form
$h_b$ is nonzero. Giving all these directions the same large
positive weight and the other coordinates weight one gives
\[
             \inw_w\left(\sum_b h_b\right)
                           =\sum_b a_b t_b^d,\qquad a_b\ne0.
\]
Over an algebraic closure, rescaling the chosen directions gives
the Fermat polynomial. The same variable weights on every source
coefficient give the full Fermat coefficient system as prescribed
initial equations. Its regularity and
Lemma~\ref{lem:regular-initial} prove normal integrality of the
coefficient schemes with residual leading form $\sum_b h_b$.
Proposition~\ref{prop:coefficient-freedom} adds all lower terms,
nilpotent highest coefficients and targets.
Independent extra summands of arbitrary degree disappear after
increasing the selected-direction weight further. Combining these
weights with the source-order filtration proves the same assertion
in their presence. Normality in one extra source direction gives
the stated terminality.

For global factoriality of the residual fibre, its degree-$d$
leading form $H=\sum_b h_b$ is integral by the same diagonal
degeneration. Moreover,
\[
             \inw_w(\partial H/\partial t_b)
                              =d a_b t_b^{d-1}.
\]
These pairwise relatively prime initials form a regular sequence,
so the critical locus of $H$ has ambient codimension at least $q$.
Its hypersurface singular locus therefore has codimension at least
$q-1\ge4$. Proposition~\ref{prop:factorial} gives zero class group
and scalar units for every target and mixed lower perturbation.

If additional independent summands use variables $Z$, regard $Z$
as a parameter over $\A_Z$. The polynomial is monic of degree
$d$ in a selected direction, up to a constant unit, so its residual
fibre is flat over $\A_Z$. Every geometric fibre has the same
leading form $H$, hence is factorial with scalar units by the
preceding paragraph. Theorem~\ref{thm:relative-divisors} gives
zero class group and scalar units for the entire residual fibre.
Theorem~\ref{thm:divisors} now gives the same assertions for the
full coefficient fibre, including arbitrary nilpotent leading
coefficients.

For nonlocal sources the geometric coefficient schemes are
products of local-source fibres. Theorem~\ref{thm:relative-divisors}
applied to projection onto a factor preserves factoriality and
scalar units, so induction handles these products. Descent to a
nonclosed characteristic-zero field uses the units assertion:
a defining function for a divisor that becomes principal is
defined over a finite Galois extension, and its conjugates differ
by scalar units. Hilbert 90 rescales it to an invariant defining
function. Thus the original divisor is principal. This argument
also works after every field extension.

The coefficient equations have expected height by their regular
initial system; their dimension and faithful flatness follow as
in Proposition~\ref{prop:coefficient-freedom}. Finally the special
choice $f_b=t_b^d$ and the necessity in Section~\ref{app:fermat}
prove optimality. Corollary~\ref{cor:source-family} applies to
every finite locally free family satisfying these hypotheses,
giving its exact class, Picard and relative canonical invariants.
\end{proof}

\section{Necessity and the exceptional quadric}\label{sec:necessity}

\begin{proposition}\label{prop:dimension-obstruction}
Let $f_i$ be arbitrary homogeneous equations of degrees $d_i$.
If their coefficient zero schemes over all finite local sources
of embedding dimension at most $s$ have dimension
$(N-c)\ell(A)$, then $N\ge D_s$.
\end{proposition}

\begin{proof}
Choose $L\ge1$, $M\ge(\max_i d_i)L$ and
$A=k[t_1,\ldots,t_s]/(t_1,\ldots,t_s)^M$.
Restrict all $N$ coordinates to $\fm_A^L$. This removes
$N\binom{L+s-1}{s}$ scalar variables. Every coefficient of
$f_i$ in source degree below $d_iL$ now vanishes identically,
removing $\binom{d_iL+s-1}{s}$ equations. The closed locus
has dimension at least the expected dimension plus
\begin{equation}\label{eq:excess}
             \sum_i\binom{d_iL+s-1}{s}
                         -N\binom{L+s-1}{s}.
\end{equation}
Its leading coefficient as a polynomial in $L$ is
$(D_s-N)/s!$. If $N<D_s$, the excess is positive for large $L$.
\end{proof}

If every $r$-source scheme is rational, then all of its ordinary
jets are integral by \eqref{eq:jet-criteria}. This gives integral
rectangular $(r+1)$-source schemes, and Lemma~\ref{lem:quotient}
gives every source in that dimension. Proposition~\ref{prop:dimension-obstruction}
forces $N\ge D_{r+1}$. The same argument applies to terminality.
For a normal homogeneous coefficient scheme, all components contain
the vertex and therefore it is integral; its open over the smooth
residual cone then forces the expected dimension. Hence this
necessity needs no independent expected-dimension assumption once
normality or rationality is given.

\begin{proposition}\label{prop:frobenius-obstruction}
If $N<D_{r+1}$, some rectangular $r$-source coefficient zero fibre
of any homogeneous degree tuple is not $F$-pure in every positive
characteristic, whenever its displayed equations form a regular
sequence. The obstruction holds at every Frobenius exponent.
\end{proposition}

\begin{proof}
Let $D=\max_i d_i$. Choose a rectangular source whose cutoff in
each direction is at least $DL-1$, and give a coefficient variable
of multi-index $\alpha$ weight $w_\alpha=(L-|\alpha|)_+$.
Every term in the coefficient equation $G_{i,\alpha}$ has weight
at least $(d_iL-|\alpha|)_+$. For $Q=p^e$, every monomial of
$\Delta^{Q-1}$ therefore has weight at least
\[
               (Q-1)\sum_i\binom{d_iL+r}{r+1}.
\]
A monomial outside the ideal of all $Q$th powers has weight at
most $(Q-1)N\binom{L+r}{r+1}$. Since $N<D_{r+1}$, the first
quantity is larger for sufficiently large $L$. Thus
$\Delta^{Q-1}$ belongs to that Frobenius-power ideal for every
$e$, and Fedder's criterion excludes $F$-purity at the origin.
\end{proof}

If every coefficient fibre were strongly $F$-regular, each homogeneous
zero fibre would be normal and hence integral, with the expected
complete-intersection height as above. The proposition therefore
proves the necessary bound in Theorem~\ref{main:regularity}.

It remains to distinguish normality from integrality for a single
quadric at $N=4,s=2$, and terminality from rationality at $N=4,r=1$.
Write its first jet as $Q(x)=B(x,y)=0$, where $B$ is the polar
bilinear form. At $(x,y)=(0,y)$ with $Q(y)\ne0$, the second
equation eliminates one $x$ coordinate; the remaining quadratic
form on $y^\perp$ is nondegenerate of rank three. The transverse
germ is a surface ordinary double point, whose exceptional curve
has log discrepancy one. This first jet is not terminal. Hence
some ordinary jet of it is not normal by \eqref{eq:jet-criteria},
which also excludes normality for every source of embedding
dimension two. At five variables \eqref{eq:kappa} gives two,
and all the preceding sufficient assertions apply. This proves
the sole exception in \eqref{eq:counts} and completes the exact
thresholds.

\section{Extremal sources at fixed Hilbert function}\label{sec:graded}

For a finite local algebra $B$ with residue field $k$, put
$B_0=\operatorname{gr}_{\mathfrak m}B$. The closed-centre comparison
in Lemma~\ref{lem:gr-source} can be iterated at fixed Hilbert function.

\begin{theorem}\label{thm:ungraded}
Over any field, for every finite type $k$-scheme $X$ and every closed subscheme $S\subseteq X$,
\[
 \dim \pi_B^{-1}(S)\ \le\ \dim \pi_{B_0}^{-1}(S).
\]
For fixed length and embedding dimension bound, the largest possible dimension on the left
is attained by a quotient of a polynomial ring by a monomial ideal. One may also fix the
Hilbert function, provided it occurs.
\end{theorem}

\begin{proof}
The inequality is Lemma~\ref{lem:gr-source}. Use a finite affine
cover of $X$ to fix the coefficient equations and the equations of $S$.

For the monomial assertion write $B_0=k[t_1,\ldots,t_e]/I$ with $I$ homogeneous and choose
a monomial order. Its standard monomials $t^a$ form a basis. Let
$B_1=k[t_1,\ldots,t_e]/\operatorname{in}(I)$. In reducing a product of standard monomials
for $B_0$, every new standard term $t^b$ has the same total degree and is smaller than the
input product. For the finitely many comparisons occurring in the coefficient equations on
our affine charts, choose an integral monomial weight $w$ making these comparisons strict,
as one can do for any finite set of monomial-order comparisons.

Give the scalar coordinates for the basis element $t^a$ weight $M|a|-w\cdot a$, choosing
$M$ so that these weights are nonnegative. At a strict reduction the input weight is
smaller than the output weight. Hence the top component at the prescribed output weight is
the coefficient equation over $B_1$, whose multiplication discards nonstandard products.
The initial-ideal argument above proves $\dim\pi_{B_0}^{-1}(S)\le\dim\pi_{B_1}^{-1}(S)$.
Both graded algebras have the same Hilbert function. For fixed length and bounded $e$ only
finitely many monomial staircases occur, so the stated maximum is attained.
\end{proof}

\begin{corollary}\label{cor:gamma}
Musta\c t\u a's invariant $\gamma(X)$ is unchanged if its supremum is taken over all
finite local coefficient algebras of embedding dimension at most two. It can equally be
computed using just the monomial quotients $k[u,v]/I$ of finite length. The same assertion
holds in every embedding dimension.
\end{corollary}
\begin{proof}
In \cite[\S5, footnote~4]{MustataSurvey} the invariant is the supremum of $\dim J_B(X)/\dim_k B$ over
graded $B$ of embedding dimension at most two, and the effect of removing the grading
hypothesis is asked explicitly. Apply Theorem~\ref{thm:ungraded} with $S=X$. Each
comparison preserves the denominator.
\end{proof}

\begin{corollary}\label{cor:all-algebras}
Let $X$ be an integral locally complete intersection variety of dimension $n$ over an
algebraically closed field of characteristic zero. For every $s\ge1$, the following are
equivalent:
\begin{enumerate}
\item all $s$-iterated ordinary jet schemes of $X$ are irreducible;
\item $J_B(X)$ is irreducible for every finite local $B$ with residue field $k$ and embedding dimension at most $s$.
\end{enumerate}
Both statements remain equivalent upon replacing irreducibility by pure-dimensionality. In
the irreducible case every $J_B(X)$ in the second assertion is a reduced complete
intersection locally.
\end{corollary}
\begin{proof}
Musta\c t\u a's Proposition~5.4 in \cite{MustataSurvey} gives the assertion with $B$ graded. For
irreducibility apply Theorem~\ref{thm:ungraded} to $S=X_{\rm sing}$. For $B_0$, the
inverse image of $S$ has dimension strictly less than $nL$, where $L=\dim_kB$, since the
jets over $X_{\rm sm}$ form a smooth irreducible open set of dimension $nL$. The same
strict bound holds for $B$. Every component of $J_B(X)$ has dimension at least $nL$ by the
local complete intersection equations.

Thus the smooth open set is dense, $J_B(X)$ is irreducible of dimension $nL$, and the
expected height makes it a local complete intersection. Cohen--Macaulayness and generic
smoothness imply reducedness. For pure-dimensionality, use $S=X$ in
Theorem~\ref{thm:ungraded} and the same lower bound. In the reverse direction the tensor
products of the ordinary truncation algebras have embedding dimension at most $s$.
\end{proof}
In particular, once a very general homogeneous $f$ has irreducible $s$-iterated ordinary
jets at all orders, that same $f$ has integral locally complete intersection $B$-jets
simultaneously for every finite local $B$ of embedding dimension at most $s$. This follows
after $f$ is fixed and requires no further intersection of parameter loci.

The same hypothesis gives rational singularities for $Y=J_B(X)$ when
$e=\operatorname{embdim} B\le s-1$, and terminal singularities when $e\le s-2$. Indeed,
every ordinary jet scheme of $Y$ is computed over $B\otimes_k k[t]/(t^{m+1})$, of
embedding dimension at most $e+1$. Under the first bound these schemes are integral, and
under the second bound they themselves have rational singularities, so are normal. The two
assertions follow from the jet criteria for locally complete intersection varieties
\cite[Thm.~4.13]{MustataSurvey}.

There is also a codimension bound by tangent dimension. Put $N=\dim Y$ and $l=s-e\ge1$.
The coefficient ring $C=k[v_1,\ldots,v_l]/(v_1,\ldots,v_l)^2$ computes $l$ tangent vectors
at the same point. Thus the fibre of $J_C(Y)\to Y$ at $y$ has dimension $l\dim T_yY$.
Since $J_C(Y)=J_{B\otimes C}(X)$ is integral of dimension $(l+1)N$, its part over the
proper closed locus where $\dim T_yY\ge N+j$ has dimension strictly smaller than $(l+1)N$.
It follows that
\[
 \operatorname{codim}_Y\{y:\dim T_yY\ge N+j\}\ge lj+1\qquad (j\ge1).
\]

\section{The sharp generic thresholds in prime characteristic}\label{sec:generic-jets}

The splittings in Theorems~\ref{main:regularity} and~\ref{main:discrepancies} control powers
of the ideal of the residual vertex uniformly in the source.
The following consequence of those splittings gives the birational and
factorial conclusions in prime characteristic.

\begin{corollary}\label{cor:all-p-generic}
Fix a prime $p$, degrees $d_1,\ldots,d_c\ge2$ and $s\ge2$. Set
\[
 D_s=\sum_i d_i^s,\qquad
 \nu_s=\begin{cases}5&(s,c,d_1)=(2,1,2),\\D_s&\text{otherwise}.\end{cases}
\]
Let $(f_1,\ldots,f_c)$ be a geometric generic tuple of homogeneous
forms of these degrees in $N$ variables in characteristic $p$.
The following bounds are necessary and sufficient for the indicated
property over every finite local source $A$ with residue field equal
to its coefficient field. Each entry gives a geometric property of an
integral complete-intersection coefficient fibre:
\[
\begin{array}{c|l|c}
 \operatorname{edim} A & \text{fibre property}
   & \text{bound}\\ \hline
 \le s & \text{integral} & N\ge D_s\\
 \le s & \text{normal and factorial} & N\ge\nu_s\\
 \le s-1 & \text{canonical} & N\ge D_s\\
 \le s-1 & \text{terminal and factorial} & N\ge\nu_s .
\end{array}
\]
Normality alone has threshold $\nu_s$ in the second row, and terminality
alone has threshold $\nu_s$ in the fourth. The dimension is
$(N-c)\ell(A)$, where $\ell(A)$ is the length of $A$.
The same leading tuple works after field extension, for every target
$\eta\in A^c$ and all $F_i\in A[x_1,\ldots,x_N]$ with
$\deg F_i\le d_i$ and $(\overline F_i)_{d_i}=f_i$.
All the coefficient maps in these ranges are faithfully flat.
For each length, the leading tuples giving the stated properties
contain a nonempty Zariski open; the simultaneous assertions hold
also for very general tuples over uncountable algebraically closed
fields. In particular the first row includes all $s$-fold iterated
ordinary jets, with arbitrary jet orders.
\end{corollary}

\begin{proof}
Work over an algebraically closed field, put $r=s-1$, and assume
$N\ge D_s$. For $\operatorname{edim} A\le r$, let $Y=J_A(V(f_1,\ldots,f_c))$,
let $I_0$ be the ideal generated by the constant coefficients of its
original coordinates, and set
\[
 \kappa=N-\sum_{i=1}^c\sum_{j=1}^{d_i}j^r .
\]
By Theorem~\ref{main:regularity} and Proposition~\ref{prop:uniform-open}, $Y$ is a normal
Gorenstein integral complete intersection; there are
$h\in I_0^{\kappa(p-1)}$ and an $\mathcal O_Y$-linear splitting map
$\varphi:F_*\mathcal O_Y\to\mathcal O_Y$ with $\varphi(F_*h)=1$.
Iteration splits the corresponding power
$h^{(p^e-1)/(p-1)}$ for every $e$. The principal pair
$(Y,(p-1)^{-1}\operatorname{div}(h))$ is therefore $F$-pure.
The discrepancy inequality for $F$-pure pairs
\cite[Theorem~3.3]{HW} gives, for every prime divisor $E$ over $Y$,
\begin{equation}\label{eq:generic-pos-mld}
 A_Y(E)\ \ge\ \frac{\operatorname{ord}_E(h)}{p-1}
 \ \ge\ \kappa\,\operatorname{ord}_E(I_0).
\end{equation}
The residual projective complete intersection is smooth. Its cone is
smooth off the vertex, hence $Y$ is smooth off $V(I_0)$.
At $N\ge D_s$ one has $\kappa\ge1$; at $N\ge\nu_s$ one has
$\kappa\ge2$, since $d^{r+1}-\sum_{j=1}^d j^r\ge1$ with equality only for $(d,r)=(2,1)$.
Formula~\eqref{eq:generic-pos-mld} therefore gives canonicity in the
first range and terminality in the second.

For a normal local complete intersection in any characteristic,
canonicity is equivalent to irreducibility of all ordinary jets, and
terminality is equivalent to their normality
\cite[Corollary~3.5.38]{ISh}. Apply this to the rectangular sources of
embedding dimension $r$ and take one more ordinary jet. The jets have
the expected height and are generically smooth, hence integral complete
intersections. The closed-centre dimension comparison of
Lemma~\ref{lem:quotient} gives the same integrality or normality for all
sources of embedding dimension at most $s$. More precisely, the
minimal-log-discrepancy formula \cite[Corollary~3.5.37]{ISh} applied
to~\eqref{eq:generic-pos-mld} gives singular codimension at least
$\kappa$ for the rectangular sources in dimension $s$, and the same
closed-centre comparison preserves this bound for every source.

The weighted degeneration of Proposition~\ref{prop:coefficient-freedom} transfers
integrality, normality and the singular-codimension bound to the
arbitrary coefficients and targets stated above. Taking ordinary jets
of those full fibres corresponds to extending their coefficients
constantly to $A\otimes k[u]/(u^{m+1})$; the same jet criterion
therefore gives the asserted canonicity and terminality for full fibres.
Faithful flatness follows from the common expected dimension and
nonemptiness. The proper parameter spaces of sources of fixed length
and the open dimension bounds of the proof of Proposition~\ref{prop:uniform-open} give the
stated generic and very general quantifiers.

In the normal range $N-c\ge4$ and the leading cone is regular in
codimension three. The characteristic-independent residual
factoriality criterion and the comparison of class groups
(Proposition~\ref{prop:factorial} and Theorem~\ref{thm:divisors}) thus give geometric
factoriality and scalar units for each full fibre.
The dimension obstruction of Proposition~\ref{prop:dimension-obstruction} works in
every characteristic. For canonicity or terminality in embedding
dimension $s-1$, apply the ordinary jet criterion before using that
obstruction in embedding dimension $s$.

It remains to check the exceptional quadric in characteristic two as
well. In four variables the geometric generic quadric is split, with
equation $x_1y_1+x_2y_2=0$. Take $B=k[u,v]/(u^2,v^2)$ and write
$\mathfrak m=(u,v)$. The integral coefficient fibre has dimension $12$.
Those $x_1,x_2\in\mathfrak m$ whose residues span
$\mathfrak m/\mathfrak m^2$ form a six-dimensional open subset of
$\mathfrak m\times\mathfrak m$.
The map $B^2\to B$, $(y_1,y_2)\mapsto x_1y_1+x_2y_2$, has image
$\mathfrak m$ and kernel of dimension five. A solution has
$y_1,y_2\in\mathfrak m$, by independence modulo $\mathfrak m^2$.
The resulting eleven-dimensional locus is singular: the constant
coefficient equation has zero differential on it. This fibre is
therefore not normal, and, since it is the first ordinary jet of the
first jet of the quadric, the first jet is not terminal.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[One open for all finite sources]\label{q:alllengths}
Fix $r\ge2$ and a prime $p$, and take $N=D_{r+1}$. Is there a
nonempty Zariski open of coefficient tuples in characteristic $p$
on which every coefficient fibre in \eqref{eq:all-coefficients}
is geometrically strongly $F$-regular for every local source of
embedding dimension at most $r$, simultaneously in all lengths?
Proposition~\ref{prop:uniform-open} controls one length at a time.
Theorem~\ref{ci:uniform-open} gives a finite test in one source
direction. Corollary~\ref{hj:coefficient-open} treats all lengths
under a high-rank hypothesis. Can one dispense with that extra
rank at the sharp count?
\end{question}

\section{Fermat hypersurfaces and the ordinary jet problem}
We consider
\[
 X_{d,N}=\left\{x_1^d+\cdots+x_N^d=0\right\}\subset\A^N,
 \qquad d\ge2.
\]
Ishii, Sannai and Watanabe proved rationality of all ordinary jets
of a very general homogeneous degree-$d$ hypersurface when
$N\ge d^2$, and proposed the same conclusion for the Fermat
hypersurface \cite[Remark~3.4]{ISW}. The coefficient specialisation
is substantial: a coefficient used to separate terms for a general
form may disappear after all diagonal coefficients are set equal.
Theorem~\ref{main:orders} treats that specialisation at every
degree. For cubics the permutation formula also gives the sharp
positive-characteristic bound at every prime $3<p<10\,000$
(Corollary~\ref{cubic:prime-range}).

\begin{maintheorem}\label{main:orders}
In characteristic zero, every ordinary jet scheme of $X_{d,N}$
has geometrically rational singularities if and only if $N\ge d^2$.
For $N\ge d^2$ in characteristic zero or prime to $d$, and every $m\ge0$,
\begin{enumerate}
\item $J_m(X_{d,N})$ is a geometrically integral normal complete
intersection of dimension $(m+1)(N-1)$;
\item in every characteristic $p\equiv1\pmod d$ it is geometrically
strongly $F$-regular;
\item if $d\ge3$, it is terminal and locally factorial in
characteristic zero, and it has no projective crepant resolution.
\end{enumerate}
For quadrics, every ordinary jet is terminal in characteristic zero
if and only if $N\ge5$.
\end{maintheorem}

The factoriality assertion itself holds in every characteristic
not dividing $d$. In characteristic zero, rationality and
canonicity are equivalent for the complete intersections in the
theorem. All statements concern the whole jet scheme.

The proof also determines its singularities quantitatively.
Let $Y_m=J_m(X_{d,N})$, and let $I_0\subset\mathcal O_{Y_m}$
be generated by the constant jet coordinates. Thus $V(I_0)$ is
the fibre over the vertex of $X_{d,N}$. We use log discrepancies
$A_Y(E)$, so that a normal Gorenstein variety is canonical when
$A_Y(E)\ge1$ and terminal when $A_Y(E)>1$ for every exceptional
prime divisor $E$.

\begin{maintheorem}\label{main:thresholds}
Suppose $N\ge d^2$ and put
\[
 c_m=N-\sum_{j=0}^{\min(m,d-1)}(d-j).
\]
In characteristic zero,
\[
 \lct(Y_m,I_0)=\lct_o(Y_m,I_0)
 =\mld(\Sing Y_m;Y_m)=c_m,
\]
where $o$ is the homogeneous origin. The pair $(Y_m,I_0^{c_m})$
is log canonical everywhere. In characteristic
$p\equiv1\pmod d$, its global $F$-pure threshold and its threshold
at $o$ both equal $c_m$, and the pair at this exponent is globally
sharply $F$-pure.
\end{maintheorem}

For $m\ge d-1$, the value stabilises:
\[
                       c_m=N-\frac{d(d+1)}2.
\]
At the critical dimension $N=d^2$, this is $d(d-1)/2$.
It is at least three for $d\ge3$, which explains the terminality
in Theorem~\ref{main:orders}. The exceptional value for four-variable quadrics is
one.

The argument uses a finite-dimensional operator $T_f$ attached to
a homogeneous polynomial $f$ in $d^2$ variables. Its definition is
given in \eqref{eq:transfer}. It records all coefficient allocations
within a block of $d$ jet equations. Successive blocks compose
the same operator, and nonnilpotency is sufficient for all orders.

\begin{maintheorem}\label{main:families}
Fix $d\ge2$ and a prime $p\equiv1\pmod d$. In the affine space
of degree-$d$ forms in $d^2$ variables over $\F_p$, there is a
nonempty Zariski open $U_{d,p}$ containing the Fermat form such
that every ordinary jet of every geometric form in $U_{d,p}$ is
strongly $F$-regular. One can take
\[
 U_{d,p}=
 \{f:\Proj V(f)\text{ is smooth and }T_f^B\ne0\},
 \qquad B=\dim(Q_L),
\]
where $Q_L$ is the fixed finite vector space in
\eqref{eq:transfer}. The same open controls every jet order.
\end{maintheorem}

\section{Coefficient equations and Frobenius splittings}

We work geometrically, and hence may assume the ground field is
algebraically closed. For a homogeneous polynomial $f$ of degree
$d$, write
\begin{equation}\label{eq:jet-equations}
 G_j=[t^j]f\!\left(\sum_{a=0}^mX_at^a\right),\quad
 S_m=k[X_{i,a}:1\le i\le N,\ 0\le a\le m],\quad
 R_m=S_m/(G_0,\ldots,G_m).
\end{equation}
Here $X_a=(X_{1,a},\ldots,X_{N,a})$ and $[t^j]$ denotes ordinary
coefficient extraction. Each $G_j$ is homogeneous of degree $d$.
We set $\Delta_m=G_0\cdots G_m$.

\begin{lemma}\label{lem:jet-ci}
Suppose $N>d$ and $\Proj V(f)$ is smooth. Every $J_m(V(f))$
is an integral complete intersection of dimension $(m+1)(N-1)$.
Its singular locus is the fibre over the vertex, and its codimension is
\begin{equation}\label{eq:sing-codim}
 \codim\Sing J_m(V(f))=
 \begin{cases}
 N-m-1,&m<d,\\
 N-d,&m\ge d.
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
The homogeneous cone is integral and smooth away from its vertex.
Jets over its punctured smooth locus form an integral smooth open
of dimension $(m+1)(N-1)$. Substitution of $x(t)=t\,y(t)$ identifies
the vertex fibre with
\[
 \A^{Nm}\quad(m<d),\qquad
 J_{m-d}(V(f))\times\A^{N(d-1)}\quad(m\ge d).
\]
Induction gives a dimension smaller than the expected dimension
by the positive numbers in \eqref{eq:sing-codim}. Every component
of the scheme cut out by the $m+1$ equations has at least the
expected dimension, so it meets the integral smooth open.
The scheme is therefore irreducible of that dimension, its
equations form a regular sequence, and its Cohen--Macaulay ring
is generically reduced with no embedded associated primes.
It is integral. This is the recurrence of
\cite[Lemma~2.6]{ISW}, with its scheme-theoretic conclusion.

The Jacobian is block triangular. Away from the vertex a nonzero
partial derivative of $f$ gives an $(m+1)$-row minor of full rank.
Over the vertex the row of $G_0$ is zero, so every such point is
singular. This proves the description and the codimension formula.
\end{proof}

We recall the Frobenius criterion in the form used below. For an
ideal $I$ in characteristic $p$, write $I^{[p]}=(u^p:u\in I)$.
If $S=k[z_1,\ldots,z_M]$ and $k$ is perfect, its polynomial
Cartier trace sends $F_*z^\alpha$ to zero unless every
$\alpha_i\equiv p-1\pmod p$; in the latter case it sends it to
the monomial of exponents $(\alpha_i-p+1)/p$, taking $p$th roots
of coefficients.

\begin{lemma}\label{lem:global-splitting}
Let $R=S/(g_1,\ldots,g_c)$ be a homogeneous complete-intersection
domain, and put $\Delta=\prod_i g_i$. Suppose $K\in S$ is
homogeneous and
\begin{equation}\label{eq:fedder-witness}
                   K\Delta^{p-1}\notin(z_1^p,\ldots,z_M^p).
\end{equation}
Then there is an $R$-linear map $\phi:F_*R\to R$ with
$\phi(F_*K)=1$.
If $R_K$ is regular, then $R$ is strongly $F$-regular.
If $K\in\fraka^{a(p-1)}$ for an ideal $\fraka\subset R$ and an
integer $a\ge0$, then $(\Spec R,\fraka^a)$ is globally sharply
$F$-pure.
\end{lemma}

\begin{proof}
Choose a nonzero-coefficient monomial in
$K\Delta^{p-1}$ with every exponent at most $p-1$, and multiply
by the monomial $U$ completing it to $\prod_i z_i^{p-1}$.
Homogeneity implies that $UK\Delta^{p-1}$ has degree $M(p-1)$.
At that degree its Cartier trace is the $p$th root of its nonzero
top coefficient. The complete-intersection colon identity
\[
 ((g_1,\ldots,g_c)^{[p]}:(g_1,\ldots,g_c))
 =(g_1,\ldots,g_c)^{[p]}+(\Delta^{p-1})
\]
shows that trace with multiplier $U\Delta^{p-1}$ descends to
$R$; rescale it to obtain $\phi$. This is the complete-intersection
case of Fedder's criterion \cite{Fedder}. It also shows that
$K$ is nonzero in $R$.

The strong $F$-regularity assertion is Glassbrenner's localisation
criterion \cite{Glassbrenner}: regularity after inverting $K$,
together with a Frobenius map taking $K$ to $1$, gives strong
$F$-regularity. One obtains arbitrarily high powers of $K$ by
iterating the map, which permits denominators in splittings of
$R_K$ to be cleared. For the pair assertion, the same iteration
splits
$K^{1+p+\cdots+p^{e-1}}\in\fraka^{a(p^e-1)}$ for every $e\ge1$.
\end{proof}

\section{A finite operator for all jet orders}\label{sec:jetop}

Fix $p>d$ and put
\[
 q=p-1,\qquad N_0=d^2,\qquad
 L=\frac{d(d-1)q}{2},\qquad
 Q=k[x_1,\ldots,x_{N_0}]/(x_1^p,\ldots,x_{N_0}^p).
\]
For a homogeneous degree-$d$ form $f$ in $N_0$ variables define
\begin{equation}\label{eq:transfer}
 \begin{split}
 P_b(x,y)&=[t^b]f(x+ty)\quad(0\le b<d),\\
 \Psi_f(x,y)&=\prod_{b=0}^{d-1}P_b(x,y)^q,\\
 T_f(H)(y)&=[x_1^q\cdots x_{N_0}^q]\,
                    H(x)\Psi_f(x,y)\pmod{(y_1^p,\ldots,y_{N_0}^p)}.
 \end{split}
\end{equation}
Coefficient extraction in this definition is $k$-linear and
does not take roots. Since
$\deg_x\Psi_f=d(d+1)q/2$ and $\deg_y\Psi_f=L$,
the operator acts on $Q_L$ after identifying $x$ and $y$.

\begin{theorem}[Finite nonnilpotency criterion]\label{thm:finite}
Suppose $\Proj V(f)$ is smooth. If $T_f^h\ne0$, then
$J_m(V(f))$ is geometrically strongly $F$-regular for every
$0\le m\le dh-1$. In particular, nonnilpotency of $T_f$
is sufficient for strong $F$-regularity at every order.
\end{theorem}

\begin{proof}
Use the equations \eqref{eq:jet-equations}, which form a regular
sequence and define a domain by Lemma~\ref{lem:jet-ci}.
Assign the positive weights
\[
                         w(X_{i,a})=C-a^2,\qquad C>m^2.
\]
For $j=ds+b$, with $0\le b<d$, a term of $G_j$ has maximum
weight precisely when its $d$ time indices consist of $d-b$
copies of $s$ and $b$ copies of $s+1$. Indeed bringing any two
indices differing by at least two one step closer decreases
their sum of squares. It follows that
\begin{equation}\label{eq:balanced-initial}
                     \ini_w G_{ds+b}=P_b(X_s,X_{s+1}).
\end{equation}
The coefficient formula includes every allocation of the original
variables. When $b=0$, the expression uses only $X_s$.

Write $m=ds+b$. Since $s+1\le h$, choose a monomial
$H\in Q_L$ with $T_f^{s+1}H\ne0$. Such a monomial exists
because monomials form a basis and $T_f^{s+1}$ is nonzero.
Work modulo the $p$th powers of all coefficient variables.
Let $C_a$ extract $\prod_i X_{i,a}^{q}$. For every $U\in Q_L$,
\eqref{eq:transfer} and \eqref{eq:balanced-initial} give
\[
 C_a\!\left(U(X_a)\prod_{r=0}^{d-1}
 (\ini_wG_{da+r})^q\right)=(T_fU)(X_{a+1}).
\]
All later blocks are independent of $X_a$. Since a discarded
$p$th power cannot contribute to an exponent $q=p-1$, induction
on the complete blocks gives
\begin{equation}\label{eq:prefix}
 C_{s-1}\cdots C_0\!\left(H(X_0)\prod_{j=0}^m(\ini_wG_j)^q\right)
 =(T_f^sH)(X_s)\prod_{r=0}^bP_r(X_s,X_{s+1})^q .
\end{equation}
For $s=0$ the extraction is the identity. Multiplying the right side
by $\prod_{r=b+1}^{d-1}P_r^q$ and applying $C_s$ gives
$T_f^{s+1}H\ne0$. Hence the original product survives truncation.
When $m=0$ we may adjoin $X_1$ for this test, since adjoining a
truncated block preserves the original ring as a subring.

Since $H$ is weight homogeneous, a surviving term in the
initial product has the same coefficient in $H(X_0)\Delta_m^q$.
Thus \eqref{eq:fedder-witness} holds for $K=H(X_0)$.
Its positive degree implies $D(K)$ lies over the punctured
smooth hypersurface, so $(R_m)_K$ is regular.
Lemma~\ref{lem:global-splitting} proves the assertion.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.03cm,y=.77cm,>=Latex,font=\small]
 \fill[blue!5] (-.45,-.43) rectangle (2.45,3.45);
 \fill[teal!6] (2.55,-.43) rectangle (5.45,3.45);
 \fill[orange!8] (5.55,-.43) rectangle (8.45,3.45);
 \foreach \a in {0,1,2,3}{
   \draw[gray!25] (-.45,\a)--(8.45,\a);
   \node[anchor=east] at (-.62,\a) {$X_{\a}$};
 }
 \foreach \j in {0,...,8}{
   \node[anchor=north] at (\j,-.48) {$G_{\j}$};
 }
 \foreach \j/\a/\n in {0/0/3,1/0/2,1/1/1,2/0/1,2/1/2,
                       3/1/3,4/1/2,4/2/1,5/1/1,5/2/2,
                       6/2/3,7/2/2,7/3/1,8/2/1,8/3/2}{
   \node[circle,draw=blue!55!black,fill=white,inner sep=2.5pt] at (\j,\a) {\n};
 }
 \node at (1,-1.35) {$\Psi_f(X_0,X_1)$};
 \node at (4,-1.35) {$\Psi_f(X_1,X_2)$};
 \node at (7,-1.35) {$\Psi_f(X_2,X_3)$};
 \node at (1,-2.05) {extract $X_0^q$};
 \node at (4,-2.05) {extract $X_1^q$};
 \node at (7,-2.05) {extract $X_2^q$};
 \draw[->,thick,blue!60!black] (2.15,-2.05)--(2.80,-2.05);
 \draw[->,thick,blue!60!black] (5.15,-2.05)--(5.80,-2.05);
\end{tikzpicture}
\caption{Balanced time indices for $d=3$. A circled number is the
number of factors drawn from that coefficient vector. The weights
$C-a^2$ select exactly these allocations. After each group of three
equations is raised to the power $q=p-1$, extraction of
$X_a^q=\prod_iX_{i,a}^q$ applies the same operator $T_f$.
The final group may stop after any of its columns.}
\label{fig:blocks}
\end{figure}

The criterion uses no common monomial divisor of a surviving
polynomial. If $T_f$ is nonnilpotent, the nonzero stable image
$\im T_f^B$, $B=\dim Q_L$, gives a homogeneous polynomial that
survives every iterate, over the original coefficient field.

\subsection{The Fourier trace}

Now let $f=\sum_i x_i^d$ and write $T=T_f$. Then
\[
                         P_b(x,y)=\binom db\sum_i x_i^{d-b}y_i^b.
\]
Suppose $p\equiv1\pmod d$ and write $q=kd$. Index the $d^2$
coordinates by $(a,c)$, where $0\le a<d$ and $1\le c\le d$.
For a primitive $d$th root $\zeta\in\F_p$, define
\[
                  D(x^\alpha)=\zeta^{\sum_{a,c}a\alpha_{a,c}}x^\alpha.
\]

\begin{lemma}\label{lem:socle}
If $A=(A_{ab})\in\operatorname{GL}_d(K)$ in characteristic $p$
and $\ell_a=\sum_bA_{ab}z_b$, then
\[
 [z_0^{p-1}\cdots z_{d-1}^{p-1}]
                 \prod_{a=0}^{d-1}\ell_a^{p-1}=\det(A)^{p-1}.
\]
\end{lemma}

\begin{proof}
The ideal $(z_0^p,\ldots,z_{d-1}^p)$ is invariant under linear
changes, and its quotient has a one-dimensional top graded piece
spanned by $\prod_bz_b^{p-1}$. A diagonal change acts on this line
by its determinant to the power $p-1$. An elementary shear acts
identically, since every other binomial term has an exponent at
least $p$; a permutation also has the required action. These
changes generate $\operatorname{GL}_d(K)$.
\end{proof}

\begin{theorem}\label{thm:fourier}
The operators $D$ and $T$ commute, and
\begin{equation}\label{eq:fourier-trace}
                  \boxed{\displaystyle
                  \Tr(DT\mid Q_L)=\frac{(-1)^d}{(k!)^{d^2}}\ne0.}
\end{equation}
In particular $T$ is nonnilpotent.
\end{theorem}

\begin{proof}
Put $c_b=\binom db$. For an input monomial $x^\alpha$ and an
output monomial $y^\beta$, let $n_{i,b}$ count the factors of
$P_b^q$ allocated to coordinate $i$. Every contribution satisfies
\begin{equation}\label{eq:allocation}
 q-\alpha_i=\sum_b(d-b)n_{i,b},\qquad
 \beta_i=\sum_b b n_{i,b},\qquad
 \sum_i n_{i,b}=q.
\end{equation}
Adding the first two equalities gives
$q-\alpha_i+\beta_i=d\sum_b n_{i,b}$.
Since $d\mid q$, one has $\alpha_i\equiv\beta_i\pmod d$;
this proves commutativity with $D$.

A diagonal entry has $\beta_i=\alpha_i$, so
\[
 \sum_b n_{i,b}=k,\qquad
 \alpha_i=\sum_b b n_{i,b}.
\]
These allocations automatically give
$0\le\alpha_i\le k(d-1)<p$, and the row totals in
\eqref{eq:allocation} give $\sum_i\alpha_i=L$.
Thus they impose exactly the exponent and degree conditions for
the trace on $Q_L$.

Use variables $z_b$ to record the row totals. At coordinate
$(a,c)$ the weighted local sum is
\[
 \sum_{n_0+\cdots+n_{d-1}=k}
       \prod_b\frac{(c_b\zeta^{ab}z_b)^{n_b}}{n_b!}
       =\frac1{k!}\left(\sum_b c_b\zeta^{ab}z_b\right)^k.
\]
All factorials are units because $k<p$. Multiplication over the
$d$ coordinates with each label $a$, including the row
multinomial numerators, gives
\[
 \Tr(DT\mid Q_L)=
 \frac{(q!)^d}{(k!)^{d^2}}
 [z_0^q\cdots z_{d-1}^q]
 \prod_{a=0}^{d-1}\left(\sum_b c_b\zeta^{ab}z_b\right)^{kd}.
\]
Here $kd=q$. The matrix $A_{ab}=c_b\zeta^{ab}$ is invertible
over $\F_p$: its Fourier factor is a Vandermonde matrix at
distinct roots of unity, and $c_b\ne0$ since $p>d$.
Lemma~\ref{lem:socle} makes the coefficient $\det(A)^q=1$.
Wilson's theorem gives $q!=-1$, proving \eqref{eq:fourier-trace}.
If $T$ were nilpotent, commutativity would make $DT$ nilpotent,
contradicting its nonzero trace.
\end{proof}

Theorems~\ref{thm:finite} and \ref{thm:fourier} prove strong
$F$-regularity of all jets at $N=d^2$. For $N>d^2$, give
coefficient variables in the first $d^2$ original coordinates
larger weight than those in the remaining coordinates. The
initial $G_j$ are the $d^2$-variable equations. Their surviving
product with $H(X_0)$ remains a surviving highest-weight term
of the full product. Lemma~\ref{lem:global-splitting} applies
again: $D(H)$ lies over the punctured smooth $N$-variable cone.
This proves the positive-characteristic assertion of Theorem~\ref{main:orders}.

\subsection{Every monomial symmetry at an arbitrary prime}

The diagonal calculation requires $d\mid q$. Permutations give
additional tests when $d\nmid q$. For any $p>d$ form the $p$ by $p$
matrix
\[
 K_{\beta,\alpha}(z)=
 \sum_{\substack{n_0,\ldots,n_{d-1}\ge0\\
          \sum_b(d-b)n_b=q-\alpha,\ \sum_b b n_b=\beta}}
       \prod_{b=0}^{d-1}\frac{(\binom db z_b)^{n_b}}{n_b!},
 \qquad 0\le\alpha,\beta\le q.
\]
Every factorial is a unit. Write $E(\eta)=\operatorname{diag}
(1,\eta,\ldots,\eta^q)$, $g=\gcd(d,q)$ and $a=d/g$. Over
$\overline{\F}_p$ let $D_\eta x_i=\eta_i x_i$ with $\eta_i^d=1$,
and $\sigma x_i=x_{\sigma(i)}$ for $\sigma\in\mathfrak S_{d^2}$.
For each cycle $C$ list its indices with $\sigma(i_j)=i_{j-1}$
cyclically. Put
\[
 \xi_C=\prod_j\eta_{i_j},\qquad
 c_C=\prod_j\eta_{i_j}^{(j-1)q},\qquad
 F(z)=\prod_C c_C\Tr\big(E(\xi_C)K(z)^{|C|}\big).
\]

\begin{theorem}[The full trace formula]\label{fermat:monomial-trace}
For the Fermat operator on $Q_L$ one has
\[
 \Tr(D_\eta\sigma T)
  =(q!)^d[z_0^q\cdots z_{d-1}^q]F(z)
  =-\sum_{[z]\in\PP^{d-1}(\F_p)}F(z).
\]
A nonzero trace requires $a\mid |C|$ and $\xi_C^g=1$ for every
cycle. It implies nonnilpotency of $T$.
\end{theorem}
\begin{proof}
In \eqref{eq:allocation} the local equations give exactly $K$,
and extracting the coefficient imposes the row sums with
multinomial numerators $(q!)^d$. The output degree is then $L$,
as is the input degree on a closed cycle decomposition. At each
coordinate $\beta\equiv\alpha-q\bmod d$, so
\[
 KE(\eta)=\eta^q E(\eta)K,\qquad
 D_\eta T=(\textstyle\prod_i\eta_i)^{-q}TD_\eta,\qquad
 \sigma T=T\sigma.
\]
Cyclic identification of exponents gives
$\Tr(E(\eta_{i_1})K\cdots E(\eta_{i_\ell})K)$.
Moving the diagonal matrices to the left yields the stated factor.
A diagonal entry of $K^\ell$ requires $d\mid\ell q$.
Cycling one $K$ past $E(\xi_C)$ multiplies the trace by
$\xi_C^q$, giving the second restriction. The commutation relations
imply that $(D_\eta\sigma T)^h$ is a nonzero scalar multiple of
$(D_\eta\sigma)^h T^h$, proving the nonnilpotency test.

Summing $d\sum n_b=q-\alpha+\beta$ around each cycle gives
homogeneity of $F$ of degree $dq$. In its sum over $\F_p^d$ only
the monomial with every exponent $q$ survives, with factor
$(-1)^d=(q!)^d$. The same sum is $-\sum_{[z]}F(z)$ by homogeneity.
\end{proof}

\begin{corollary}\label{fermat:residue-sectors}
The diagonal factors distinguish precisely the $g$ cycles of
the translation $r\mapsto r-q$ on $\Z/d\Z$. In particular if
$g=1$ every nonzero monomial trace is a nonzero multiple of the
corresponding permutation trace.
\end{corollary}
\begin{proof}
Let $V_r$ span the indices congruent to $r$ modulo $d$.
The matrix $K$ takes $V_r$ into $V_{r-q}$. For $\xi^g=1$,
cyclic invariance of trace for rectangular factors gives
\[
 \Tr(E(\xi)K^{am})=
 a\sum_{r=0}^{g-1}\xi^r\Tr\big((K^a|_{V_r})^m\big).
\]
Fourier inversion applies since $p>d$.
\end{proof}

\subsection{The projective trace and the cubic test}

For $b<d$ and indices $i$ modulo $d$ put
\[
 \Phi(z,x)=\sum_{b=0}^{d-1}\binom db z_b
       \sum_i x_i^{d-b}x_{i+1}^b,\qquad
 B(z)=[x_0^q\cdots x_{d-1}^q]\Phi(z,x)^q .
\]
In $(\PP^{d-1})^{d+1}$ let $Z_d$ have equations
$\Phi(z,x^{(j)})=0$ for $1\le j\le d$.

\begin{proposition}\label{fermat:anticanonical-family}
In characteristic zero or $p>d$, the scheme $Z_d$ is a singular
complete intersection of dimension $n=d^2-d-1$, flat over
$\PP^{d-1}_z$, with trivial dualizing sheaf. Its structure sheaf
has one-dimensional cohomology in degrees $0,n$ and no other
cohomology. It is geometrically integral for $d\ge3$.
For $d=2$ it consists of two projective lines crossing twice.
Over $\F_p$ the Frobenius scalar on $H^n(Z_d,\cO)$ equals
\[
 [z_0^q\cdots z_{d-1}^q]B(z)^d=\Tr(\sigma T)
 \qquad\text{for cycle type }(d,\ldots,d).
\]
\end{proposition}
\begin{proof}
Distinct monomial supports give a nonzero hypersurface at each
$z$, hence flatness of the family and its $d$-fold fibre product.
The dimension gives the regular sequence. For $d\ge3$ the fibre
at $e_0$ is a product of smooth integral Fermat hypersurfaces.
Flatness and geometric integrality of the generic fibre prove the
assertion. For $d=2$ elimination gives the diagonal and the graph
of coordinate interchange in $\PP^1\times\PP^1$. For $d\ge4$
take $z=e_2$ and all $x^{(j)}=e_0$. For $d=3$ take
$z=(0,1,-1)$ and all $x^{(j)}=(1,1,1)$. In both cases the
Jacobian has rank one.

Adjunction gives the dualizing sheaf. Every intermediate Koszul
term is acyclic on the $z$ factor, and the last term is the ambient
canonical bundle, giving the cohomology assertion. Frobenius on
the top \v{C}ech class raises the product of the coordinates in its
denominator to power $p$. The Koszul comparison multiplies the
numerator by $\prod_j\Phi(z,x^{(j)})^q$, giving the displayed
coefficient. Around a $d$-cycle the local exponent equations give
$B(z)=q!\Tr(K^d)$ by multinomial expansion. Apply
Theorem~\ref{fermat:monomial-trace}.
\end{proof}

\begin{corollary}[The cubic in small characteristic]\label{cubic:prime-range}
For every prime $3<p<10\,000$ and $r\ge1$ the sharp threshold
for strong $F$-regularity of the Fermat cubic over all sources of
embedding dimension at most $r$ is $N\ge3^{r+1}$, with the
coefficient and target freedom of Theorem~\ref{thm:fixed-ordinary}.
The ordinary vertex thresholds of Theorem~\ref{main:thresholds}
and the coefficient open of Theorem~\ref{main:families} hold in
the same range. At $p=23$ the variety $Z_3$ is not Frobenius split.
\end{corollary}
\begin{proof}
It suffices to prove $T$ nonnilpotent in nine variables. Indeed
Theorems~\ref{thm:finite} and~\ref{thm:fixed-ordinary} then apply,
and the proofs of Proposition~\ref{prop:pair-splitting} and
Theorem~\ref{main:families} use the congruence only to obtain this
nonnilpotency. Theorem~\ref{thm:fourier} covers $p\equiv1\bmod3$.

Here is the finite calculation for $p\equiv2\bmod3$. Let
$h=\lfloor q/3\rfloor$. For a primitive cube root $\zeta$ put
\[
 M=\frac13\begin{pmatrix}1&1&1\\1&\zeta^2&\zeta\\1&\zeta&\zeta^2\end{pmatrix},
 \qquad L'=M\operatorname{diag}(1/3,1,1).
\]
With $x=M(u,v,w)^t$ and $(A,B,C)^t=L'z$, the form $\Phi$ becomes
$Au^3+Bv^3+Cw^3+2(A+B+C)uvw$. The net factor on the coefficient
is $(\det L'/(\det M)^3)^q=(-9)^q=1$ by Lemma~\ref{lem:socle}.
The pure cubes occur with equal multiplicity $j$ in the extraction
of $(uvw)^q$. Hence, with $b_i$ computed in $\F_p$,
\[
 \sum_i b_i t^i=
 \left(\sum_{j=0}^{h}\frac{q!\,2^{q-3j}}{j!^3(q-3j)!}t^j\right)^3,
 \qquad
 \Tr(\sigma_{(3,3,3)}T)=
 \sum_{i=q-h}^{3h} b_i\frac{(3(q-i))!}{(q-i)!^3}.
\]
Indeed terms with $q-i>h$ have numerator divisible by $p$.

For reproducibility, for each of the $616$ primes in this residue
class in the stated range, start with $f_0=1$, form
$f_i=i f_{i-1}\bmod p$ up to $i=q$, cube the displayed polynomial
and sum the indicated coefficients using $f_i$ for $i!$.
The zero set is $\{23\}$. At that prime sum the formula of
Theorem~\ref{fermat:monomial-trace} over $(1,u,v),(0,1,u),(0,0,1)$
with free entries in $\F_{23}$. The three cycle types
$(3,3,3),(6,3),(9)$ give $0,15,10$, respectively. The last two
prove nonnilpotency. The first excludes Frobenius splitting of
$Z_3$, since a splitting forces injectivity on cohomology.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[The Fermat threshold in every good characteristic]\label{q:fermat}
For every $d\ge3$ and prime $p>d$, are all ordinary jets of
$\sum_{i=1}^{d^2}x_i^d=0$ geometrically strongly $F$-regular?
By Theorem~\ref{thm:fixed-ordinary} this one assertion gives the
sharp bound in every source dimension. Already for cubics,
Corollary~\ref{cubic:prime-range} shows why a test requiring
Frobenius splitting of $Z_d$ would miss positive cases. Can the
shifted traces handle every residue class?
\end{question}

\section{Thresholds, discrepancies and terminality}

Retain $N\ge d^2$ and the Fermat equations. Put
\[
 I_0=(X_{1,0},\ldots,X_{N,0})R_m,\qquad
 c_m=N-\sum_{j=0}^{\min(m,d-1)}(d-j).
\]
By Lemma~\ref{lem:jet-ci}, the reduced singular locus is
$V(I_0)$. The same lemma shows that $Y_m$ is normal: its
singular locus has codimension at least $N-d\ge2$.

\subsection{A splitting with the prescribed vertex order}

\begin{proposition}\label{prop:pair-splitting}
In characteristic $p\equiv1\pmod d$, the pair
$(Y_m,I_0^{c_m})$ is globally sharply $F$-pure, and
\[
                  \fpt(Y_m,I_0)=\fpt_o(Y_m,I_0)=c_m.
\]
\end{proposition}

\begin{proof}
First take $N=d^2$ and $q=p-1$. If $m\ge d-1$, the proof of
Theorem~\ref{thm:finite} gives a monomial $H(X_0)$ of degree
$L=d(d-1)q/2=c_mq$ such that
$H(X_0)\Delta_m^q$ survives modulo all $p$th powers.
It therefore gives the required splitting by
Lemma~\ref{lem:global-splitting}.

If $m<d-1$, choose a monomial $H\in Q_L$ with $TH\ne0$
and set
\[
                  K'=H(x)\prod_{b=m+1}^{d-1}P_b(x,y)^q.
\]
Its product with the prefix $\prod_{b=0}^mP_b^q$ is
$H\Psi$, which survives modulo $(x_i^p,y_i^p)$.
Every monomial of $K'$ has constant-variable degree
\[
 L+q\sum_{b=m+1}^{d-1}(d-b)
 =q\left(d^2-\sum_{j=0}^m(d-j)\right)=qc_m.
\]
Choose a monomial $K$ of $K'$ whose product with the prefix
survives. For $m\ge1$ both vectors are actual jet variables.
For $m=0$, first extract a surviving $y$-coefficient; $P_0$
does not involve $y$, so this gives a monomial $K(x)$ with
the same constant degree. Highest-weight lifting as in
\eqref{eq:balanced-initial} yields
$K\Delta_m^q\notin(X_{i,a}^p)$ in the original equations.

For $N>d^2$, choose the highest-weight $d^2$-variable system
as above and multiply its certificate by
$\prod_{i=d^2+1}^NX_{i,0}^q$. This preserves nonvanishing and
raises the constant degree to $qc_m$ for the full $N$.
Lemma~\ref{lem:global-splitting} now proves global sharp
$F$-purity at exponent $c_m$.

For the reverse bound, every monomial of $G_j$ contains at
least $\max(d-j,0)$ constant factors. For $Q=p^e$,
every monomial in $I_0^s\Delta_m^{Q-1}$ therefore has
constant-variable degree at least
\[
                    s+(Q-1)(N-c_m).
\]
A monomial outside $(X_{i,a}^Q)$ has constant-variable
degree at most $N(Q-1)$. Hence
\[
 s>c_m(Q-1)\quad\Longrightarrow\quad
 I_0^s\Delta_m^{Q-1}\subseteq(X_{i,a}^Q).
\]
Fedder's criterion for the complete intersection excludes
$F$-purity of every larger exponent at the homogeneous origin.
Together with the global lower bound, this proves both threshold
equalities.
\end{proof}

\subsection{The divisor attaining the discrepancy}

The equations and the ideal $I_0$ are defined over $\Z$.
Proposition~\ref{prop:pair-splitting} applies at infinitely many
primes. For a normal $\Q$-Gorenstein variety with an ideal pair,
dense sharply $F$-pure type implies log canonicity
\cite[Remark~2.5(2)]{Takagi}. Consequently in characteristic zero
\begin{equation}\label{eq:lc-lower}
                   A_{Y_m}(E)\ge c_m\ord_E(I_0)
\end{equation}
for every prime divisor $E$ over $Y_m$.
Every divisor centred in $\Sing Y_m$ has $\ord_E(I_0)\ge1$.
Since $c_m\ge1$ and the complement is smooth, $Y_m$ is canonical,
and hence rational because it is Gorenstein
\cite{MustataCanonical}. This proves the characteristic-zero sufficiency
in Theorem~\ref{main:orders}.

\begin{proposition}\label{prop:exceptional}
There is a prime divisor $E$ over $Y_m$ with centre in
$\Sing Y_m$ such that
\[
                         \ord_E(I_0)=1,\qquad A_{Y_m}(E)=c_m.
\]
Its centre contains the homogeneous origin. In particular,
the log canonical thresholds and minimal log discrepancy in
Theorem~\ref{main:thresholds} equal $c_m$.
\end{proposition}

\begin{proof}
Blow up the smooth ambient affine space along
$C=V(X_{1,0},\ldots,X_{N,0})$. Locally write $X_0=\tau u$.
The orders of the equations along $C$ are
\[
                             w_j=\max(d-j,0).
\]
For $j<d$, the divided equation on $\tau=0$ is
\begin{equation}\label{eq:exceptional-polars}
               \binom dj\sum_i u_i^{d-j}y_i^j=0,\qquad y=X_1.
\end{equation}
For $j\ge d$, the equations there are those obtained from
$f(X_1+tX_2+\cdots)$, with the index shifted by $d$.
The case $m=0$ is the ordinary blowup of the vertex, with
smooth exceptional Fermat hypersurface and log discrepancy $N-d$.

For $m\ge1$, partition the $N$ coordinates into $d$ groups,
each containing at least two coordinates. In each group choose
nonzero numbers $v_i$ with sum zero and roots $y_i^d=v_i$.
Choose distinct nonzero numbers $z_1,\ldots,z_d$, one per group,
and set $u_i=z_g y_i$ in group $g$. Then
\[
             \sum_i y_i^d=0,\qquad
             \sum_i u_i^a y_i^{d-a}=0\quad(1\le a\le d).
\]
Take $X_1=y$ and $X_b=0$ for $b\ge2$.
This gives a point of the divided system on the exceptional
divisor. Its first $\min(m+1,d)$ rows have full rank in the
$u$ variables: after nonzero row and column scalings their
Jacobian is a consecutive-power Vandermonde matrix at the $z_g$.
The radial vector $u$ is in its kernel by homogeneity, so the
rank is unchanged on a projective blowup chart.

When $m\ge d$, the remaining rows have full triangular rank in
$X_1,\ldots,X_{m-d+1}$. The row of index $d+a$ has nonzero
diagonal derivative $d y_i^{d-1}$ on $X_{i,a+1}$, while its
$u$-derivatives vanish. Thus the divided equations, together
with $\tau=0$, have independent differentials at this point.
Their zero scheme is smooth there, and $\tau$ is a regular
parameter. Saturating by $\tau$ introduces no equation locally,
so this is the strict transform.

Let $E$ be the prime exceptional divisor through this point
on the normalisation of the strict transform. Its ideal order
is one, and complete-intersection adjunction gives
\[
                    A_{Y_m}(E)=N-\sum_{j=0}^m w_j=c_m.
\]
The scalar action on all jet coordinates lifts to this blowup
and preserves its finitely many exceptional components.
The centre of $E$ is therefore invariant and its closure
contains the homogeneous origin. Its discrepancy-to-ideal-order
ratio gives the upper bounds for both global and origin
thresholds. Inequality~\eqref{eq:lc-lower} gives the reverse
bounds and the lower bound for the minimal log discrepancy
along the singular locus.
\end{proof}

\subsection{Terminality and factoriality}

If $d\ge3$ and $N\ge d^2$, then
\[
                    c_m\ge N-\frac{d(d+1)}2\ge3.
\]
Equation~\eqref{eq:lc-lower} gives log discrepancy greater than
one for every exceptional divisor centred in the singular locus.
An exceptional divisor whose centre meets the smooth locus has
log discrepancy at least two. Every $Y_m$ is therefore terminal.
The same argument gives terminality for $d=2$ and $N\ge5$.

For a four-variable quadric $Q$, the first jet is defined by
$Q(x)=0$ and $B(x,y)=0$, where $B$ is the polar bilinear form.
At $(0,y)$ with $Q(y)\ne0$, the second equation eliminates one
$x$ coordinate and the restriction of $Q$ to $y^\perp$ is
nondegenerate of rank three. The germ is a surface ordinary
double point times a smooth factor. Its exceptional curve has
log discrepancy one, so this first jet is not terminal.
Together with sharpness below, this proves the quadratic
terminality assertion in Theorem~\ref{main:orders}.

For $d\ge3$, formula~\eqref{eq:sing-codim} gives
$\codim\Sing Y_m\ge N-d\ge6$ in every characteristic not
dividing $d$. A local complete intersection regular in
codimension three is locally factorial by Grothendieck's
parafactoriality theorem \cite[Expos\'e~XI, Corollaire~3.14]{SGA2}.
Thus these jets are locally factorial in all the stated
characteristics.

Finally let $Y_m$ be one of these singular characteristic-zero
jets. A crepant resolution of a terminal variety is small.
If it were projective, a relatively ample Cartier divisor
would push forward to a Weil divisor on $Y_m$, which is locally
Cartier. Since the morphism is small, its pullback equals the
original divisor locally. It therefore has degree zero on every
contracted curve, contradicting relative ampleness.
A nontrivial projective birational morphism has such a curve
unless it is finite, in which case normality makes it an
isomorphism. Hence no projective crepant resolution exists.

\section{Sharpness and coefficient families}

\subsection{An explicit finite-order obstruction}

The necessity of $N\ge d^2$ can be seen directly from the full
coefficient equations.

\begin{proposition}\label{prop:obstruction}
Let $f$ be homogeneous of degree $d$ in $N$ variables. Choose
$L\ge1$ with
\begin{equation}\label{eq:obstruction-bound}
                         (d^2-N)L>N-d,
\end{equation}
and put $m=dL-1$. If its order-$m$ coefficient equations form
a regular sequence in characteristic $p$, their quotient is
not $F$-pure at the homogeneous origin.
This holds in every prime characteristic and at every Frobenius
exponent.
\end{proposition}

\begin{proof}
Give $X_{i,a}$ the nonnegative weight
$w_a=\max(L-a,0)$. Each term of $G_j$ has weight at least
$dL-j$ for $0\le j\le m$. Therefore every monomial of
$\Delta_m^{Q-1}$, where $Q=p^e$, has weight at least
\[
                    (Q-1)\frac{dL(dL+1)}2.
\]
Every monomial outside $(X_{i,a}^Q)$ has weight at most
\[
                    (Q-1)N\sum_{a=0}^{L-1}(L-a)
                    =(Q-1)\frac{NL(L+1)}2.
\]
Inequality~\eqref{eq:obstruction-bound} makes the former
strictly larger. Hence
$\Delta_m^{Q-1}\in(X_{i,a}^Q)$ for every $e$, and Fedder's
criterion proves the assertion.
\end{proof}

For the Fermat hypersurface with $d<N<d^2$, choose any
integer
\[
                          L>\frac{N-d}{d^2-N}.
\]
Lemma~\ref{lem:jet-ci} makes all the relevant jet equations
a regular sequence in every characteristic not dividing $d$.
If the characteristic-zero $m$th jet were rational, it would
be Gorenstein canonical, hence klt. Klt pairs have strongly
$F$-regular type \cite[Theorem~2.3]{Takagi}, so its reductions
would be $F$-pure at all sufficiently large primes, contradicting
Proposition~\ref{prop:obstruction}.

If $3\le N\le d$, the vertex fibre in order $m=N-1$ has dimension
$Nm=N(N-1)$, equal to the dimension of the open over the
punctured cone. It consequently forms an additional component,
or the scheme has still larger dimension. Homogeneity makes
every component contain the origin, so the jet scheme is not
normal there and cannot have rational singularities.
For $N=2$ the original hypersurface is a union of $d$ lines
meeting at the origin, and for $N=1$ it is nonreduced.
Thus every Fermat jet can be rational only when $N\ge d^2$.
This completes the proof of Theorem~\ref{main:orders}.

\subsection{One open condition at every order}

For fixed $d$ and $p$, the matrix entries of $T_f$ in the
monomial basis of $Q_L$ are polynomial functions of the
coefficients of $f$. Indeed each $P_b$ is linear in those
coefficients, and their product to exponent $p-1$ has
coefficient degree $d(p-1)$.
An endomorphism of a $B$-dimensional space is nilpotent if
and only if its $B$th power is zero. Therefore
\[
                   \{f:T_f^B\ne0\}
\]
is Zariski open. Intersect it with the open of forms having
smooth projectivisation. The Fourier trace puts the Fermat
form in this intersection, and Theorem~\ref{thm:finite}
proves strong $F$-regularity of every ordinary jet at each
of its geometric points. This proves Theorem~\ref{main:families}.
\section{Fermat hypersurfaces over arbitrary finite sources}\label{app:fermat}

We give the fixed-form argument needed in Theorem~\ref{main:scalar}. It also proves
strong $F$-regularity at the congruence primes, which is distinct from
the all-prime generic statement of Theorem~\ref{main:regularity}. Put
\[
 F_{d,N}=\sum_{i=1}^N x_i^d,\qquad
 C_{r,N}=N-\frac{d^r(d+1)}2\quad(r\ge1).
\]
The ideal $I_0$ is generated by the original constant coordinates.

\begin{proposition}\label{prop:fermat-pair}
Let $d\ge2$, $r\ge1$ and $N\ge d^{r+1}$. In characteristic
$p\equiv1\pmod d$, for every finite local source of embedding dimension
at most $r$, the full coefficient ring of $F_{d,N}$ is a geometrically
strongly $F$-regular integral complete intersection. If $\Delta_A$
is the product of its coefficient equations, there is a monomial
$K_A$ in the original constants, of degree $C_{r,N}(p-1)$, such that
\begin{equation}\label{eq:fermat-certificate}
                 K_A\Delta_A^{p-1}\notin(X_{i\alpha}^p).
\end{equation}
Thus $(J_A(V(F_{d,N})),I_0^{C_{r,N}})$ is globally sharply
$F$-pure. In characteristic zero the same pair is log canonical,
the scheme is canonical, and it is terminal if $C_{r,N}\ge2$.
\end{proposition}

\begin{lemma}\label{lem:height-certificate}
Let $g_1,\ldots,g_h$ be homogeneous positive-degree polynomials
in $S=k[z_1,\ldots,z_v]$ over a perfect field of characteristic $p$.
Fix $Q=p^e$, $e\ge1$. If a homogeneous $c$ satisfies
$c(\prod_jg_j)^{Q-1}\notin(z_1^Q,\ldots,z_v^Q)$, then the $g_j$
form a regular sequence, $R=S/(g_j)$ is reduced, and $c$ is a
nonzerodivisor on $R$. If $R_c$ is regular, then $R$ is strongly
$F$-regular.
\end{lemma}

\begin{proof}
Complement a surviving monomial to $\prod_i z_i^{Q-1}$.
Homogeneity makes its polynomial Cartier trace a nonzero constant.
If a minimal equation prime $P$ had height $t<h$, then in the
regular local ring $S_P$ one would have
\[
 (\textstyle\prod_jg_j)^{Q-1}
       \in P^{h(Q-1)}S_P
       \subseteq P^{t(Q-1)+1}S_P
       \subseteq P^{[Q]}S_P.
\]
The resulting local Cartier map could not take $c(\prod_jg_j)^{Q-1}$
to one. Thus the height is $h$ and the equations are a regular
sequence. The colon identity \eqref{eq:colon} makes the complementary
trace descend to a map sending $c$ to one. Composing with
multiplication by $c$ splits the iterated Frobenius, so $R$ is reduced.
If $ca=0$, apply the original map to $ca^Q$ to obtain $a=0$.
Glassbrenner's regular-localization criterion proves strong
$F$-regularity.
\end{proof}

\subsection{The initial direction}
Write $q=p-1$. For $r=1$ and $N=d^2$, the transfer operator of
Theorem~\ref{thm:finite} is nonnilpotent by
Theorem~\ref{thm:fourier}. In every order its construction gives
a surviving monomial multiplier in the constants of degree
$d(d-1)q/2=C_{1,d^2}q$ before any incomplete last block is deleted.
This proves \eqref{eq:fermat-certificate} for the first direction.

\subsection{Adding source directions}

Assume the certificate has been proved for a rectangular
$(r-1)$-source $B$ of length $\ell$, at $M=d^r$ variables,
where $r\ge2$. Choose a basis $1,e_1,\ldots,e_{\ell-1}$
with the latter vectors in its augmentation ideal, and put
$N=dM$. Index the original coordinates by $(a,i)$,
$0\le a<d$, $1\le i\le M$. Expand over $B$:
\[
 \sum_i x_{ai}^d=\sum_\alpha E_{a\alpha}e_\alpha,\qquad
 \binom db\sum_{a,i}x_{ai}^{d-b}y_{ai}^b
                         =\sum_\alpha P_{b\alpha}e_\alpha.
\]
For each independent group $a$, the induction supplies a
constant-coordinate monomial $K_a$ of degree $C_{r-1,M}q$
such that $K_a(\prod_\alpha E_{a\alpha})^q$ survives.
Put $\Delta_E=\prod_{a,\alpha}E_{a\alpha}$ and $K=\prod_aK_a$.
Choose a nonzero-coefficient monomial $x^\mu$ of $\Delta_E^q$
such that $Kx^\mu$ survives, and set
\[
                         U=x^{\mathbf q-\mu}.
\]
Thus $K$ divides $U$ and $[x^{\mathbf q}]U\Delta_E^q\ne0$.
The degree of $U$ is $(N-d^2)\ell q$. In each original coordinate
family $(a,i)$, every monomial of $\Delta_E$ has degree divisible
by $d$. Since $d\mid q$, the same is true of $U$.

Define $\Psi_B=\prod_{b,\alpha}P_{b\alpha}^q$ and, on the
degree-$L_B$ part of $k[x_{ai\alpha}]/(x_{ai\alpha}^p)$, where
$L_B=d(d-1)\ell q/2$, define
\[
             T_U(H)(y)=[x^{\mathbf q}]H(x)U(x)\Psi_B(x,y).
\]
Reduce the output modulo $y_{ai\alpha}^p$. The degree identity
makes this an endomorphism. Take a primitive $d$th root $\zeta$. The scaling $D$ of group $a$ by
$\zeta^a$ commutes with $T_U$, including the multiplier $U$
by the divisibility just proved. As in the ordinary trace,
\[
 \Tr(DT_U)=[x^{\mathbf q}]U(x)\Psi_B(x,Dx)
                    =[x^{\mathbf q}]U\Delta_E^q\ne0.
\]
The middle equality applies the same Fourier matrix separately
to each coefficient index $\alpha$; each $E_{a\alpha}^p=0$
in the truncated polynomial algebra. Hence $T_U$ is nonnilpotent.

For a new source order $m$, put $h=\lceil(m+1)/d\rceil$ and
choose $H$ with $T_U^hH\ne0$. Repeated extraction shows that
\[
                   H(X_0)\prod_{v=0}^{h-1}
                       U(X_v)\Psi_B(X_v,X_{v+1})
\]
survives modulo all $p$th powers. Delete the unused polar factors, all multipliers
except the divisor $K(X_0)$ of $U(X_0)$, and $H(X_0)$.
Equation \eqref{eq:balanced-initial}, applied to every $B$-coefficient,
then gives
\[
                   K(X_0)\Delta_{B[t]/(t^{m+1})}^q
                                    \notin(X_{ai,v,\alpha}^p).
\]
The retained multiplier uses precisely the original constants
and has degree
$dC_{r-1,M}q=C_{r,d^{r+1}}q$.
Its localization is smooth, because a nonzero original
constant makes $d x_i^{d-1}$ an invertible source element.
Lemma~\ref{lem:height-certificate} proves the height,
strong $F$-regularity and integrality exactly as above.
This proves the induction for every tuple of rectangular orders.

\subsection{Arbitrary finite sources and characteristic zero}

For a monomial source with finite lower set $\Lambda$, place
$\Lambda$ inside a rectangle. The coefficient equation of an
index in $\Lambda$ uses only indices componentwise below it,
so it is the same equation in the smaller coefficient ring.
Delete all other equations from the rectangle certificate.
The multiplier uses only original constants, which remain in
the smaller ring; nonmembership is preserved. The height and
regular-localization argument again proves the full conclusion.
For an arbitrary source, use the monomial degeneration and the
positive weights $C-v\cdot\beta$ from the proof of Proposition
\ref{prop:splitting-model}. The full initial equations form a
regular sequence, and the augmented basis preserves all
original constants. Thus the same monomial witness lifts to
the original coefficient system.

For $N>d^{r+1}$, give the selected $d^{r+1}$ original coordinates
greater weight and use the multiplier
$K_A\prod_{i>d^{r+1}}X_{i,0}^{q}$. The surplus variables are free
in the initial system. The degree increases by
$(N-d^{r+1})q$, giving exactly $C_{r,N}q$.
The complementary-monomial trace and \eqref{eq:colon} give the
global ideal-pair splitting in Proposition~\ref{prop:fermat-pair}.

Now fix a finite local source in characteristic zero. Spread
its augmented basis, multiplication constants and at most $r$
nilpotent generators over a finitely generated integral
$\Z$-algebra $\Lambda$. After localization, every geometric
fibre is local of the same length and embedding dimension at
most $r$. Closed points of characteristics $p\equiv1\pmod d$
are dense: the image of every nonempty open contains an open
of $\Spec\Z$, which meets infinitely many such primes.
The proved positive-characteristic conclusions apply at all
these geometric points.

The characteristic-zero coefficient scheme is a normal
complete intersection. To see this without a singularity
comparison theorem, choose Gr\"obner bases over the fraction
field of $\Lambda$ for the coefficient ideal and for that
ideal with its maximal Jacobian minors. Invert the finitely many
denominators and coefficients needed to preserve these bases
and their $S$-polynomial reductions. Their dimensions are now constant
on a nonempty open of $\Spec\Lambda$. A congruence-prime point
in that open has the expected height and singular codimension
at least two. The characteristic-zero scheme has the same
properties, so the complete-intersection criterion and Serre's
criterion give normality. Its homogeneous coordinate ring has
degree-zero part a field, so connectedness makes it integral.
The same argument after base extension proves the geometric
assertion.

The dense sharply $F$-pure pair certificates imply log canonicity
in characteristic zero \cite{Takagi}, since this normal complete
intersection is Gorenstein. Thus
$A_Y(E)\ge C_{r,N}\ord_E(I_0)$.
The full singular locus is $V(I_0)$ by \eqref{eq:sing-support}.
Every exceptional divisor centred there has
$\ord_E(I_0)\ge1$, while exceptional divisors whose generic centre
lies in the smooth locus have log discrepancy at least two.
Since $C_{r,N}\ge1$, the
scheme is canonical, and it is terminal when $C_{r,N}\ge2$.
This finishes the proof of Proposition~\ref{prop:fermat-pair}.

\begin{corollary}\label{cor:fermat-normal}
In characteristic zero, for $s\ge2$, every finite local source
of embedding dimension at most $s$ gives a normal integral
complete intersection on $V(F_{d,N})$ if and only if
$N\ge\nu(d,s)$. At that count all sources of embedding dimension
at most $s-1$ give terminal schemes.
\end{corollary}

\begin{proof}
At $r=s-1$ and $N=d^s$, the number
$C_{s-1,N}=d^{s-1}(d-1)/2$ is at least two, except at
$(d,s,N)=(2,2,4)$, where it is one. Increasing $N$ to five in
that case makes it two. Proposition~\ref{prop:fermat-pair}
therefore makes every rectangular $(s-1)$-source scheme
terminal. The ordinary jets of each are normal by
\eqref{eq:jet-criteria}, so every rectangular $s$-source scheme
is normal. Lemma~\ref{lem:quotient} extends this to all finite
local sources of embedding dimension at most $s$.
The dimension obstruction of Proposition~\ref{prop:dimension-obstruction}
excludes $N<d^s$. The four-variable quadric calculation in
Section~\ref{sec:necessity} excludes the remaining exceptional endpoint.
\end{proof}
\section{Sharp generalized jets for intersections of quadrics}
\label{sec:quadratic-ci-sources}

The coefficient-algebra transfer applies to several equations of one
degree. For a finite algebra the geometric embedding dimension is
the maximum embedding dimension of a local factor after scalar
extension to an algebraic closure. For pairs of quadrics, simultaneous diagonalization makes its
closed systems cones over genus-one curves. For diagonal triples of
quadrics those closed systems are cones over K3 surfaces. Ordinary
reduction of these surfaces and curves therefore gives the critical
source bounds for every coefficient tuple in the stated classes.

\subsection{Several equations of one degree}

Work first over an algebraically closed field $K$ of characteristic
$p>d\ge2$. Fix a finite local $K$-algebra $B$ of length $\ell$, with a
basis $e_0=1,e_1,\ldots,e_{\ell-1}$ whose nonconstant elements belong
to its maximal ideal. All coefficient equations use this complete basis.

\begin{theorem}[Transfer for a tuple of homogeneous forms]
\label{qci:vector-transfer}
For $0\le a<d$, let
$\mathbf f_a=(f_{a1},\ldots,f_{ac})$ be a tuple of degree-$d$ forms
in its own group of $n_a>cd$ variables. Suppose that every
$J_B(V(\mathbf f_a))$ is a geometrically strongly $F$-regular
integral complete intersection of dimension $(n_a-c)\ell$.
Put $\mathbf f=\sum_a\mathbf f_a$ and $N=\sum_a n_a$.
Then, for every $m\ge0$,
\begin{equation}\label{eq:quad-1}
J_{B[t]/(t^{m+1})}(V(\mathbf f))
\end{equation}
is a geometrically strongly $F$-regular integral complete intersection
of dimension $(N-c)\ell(m+1)$.

There is also a first-step assertion. Suppose $B=K$, $n_a=cd$,
each closed cone $V(\mathbf f_a)$ is a geometrically $F$-pure
complete intersection, and $V(\sum_a\mathbf f_a)$ is a complete
intersection smooth away from its vertex. Then the same conclusion
holds for every ordinary jet of the sum.
\end{theorem}

\begin{proof}
Write $x_{aj}=\sum_\alpha x_{aj\alpha}e_\alpha$ and similarly for
$y$, and define
\begin{equation}\label{eq:quad-2}
\begin{aligned}
 F_{ai\alpha}&=[e_\alpha]f_{ai}(x_a),&
 \Delta_F&=\prod_{a,i,\alpha}F_{ai\alpha},\\
 P_{bi\alpha}(x,y)&=[e_\alpha t^b]f_i(x+ty),&&0\le b<d.
\end{aligned}
\end{equation}
For the first assertion, choose a $c\times c$ Jacobian minor $c_0$
of $\mathbf f_0$, evaluated on the original constant coordinates,
which is nonzero in its coefficient ring. Such a minor exists: the
assumed integral coefficient scheme is smooth on a nonempty open
over the perfect field $K$. At a smooth point its $c\ell$ equation
rows are independent, so its $c$ constant-equation rows are
independent. Those rows involve only original constant coordinates
and form the Jacobian of $\mathbf f_0$. Choose a nonzero minor at
that point. Its degree is $c(d-1)$.

The product of the closed coefficient schemes is strongly $F$-regular.
Consequently one may choose $Q=p^e$, with $d\mid Q-1$, such that,
writing $q=Q-1$,
\begin{equation}\label{eq:quad-3}
c_0\Delta_F^q\notin(x_{aj\alpha}^{Q}).
\end{equation}
Indeed, iterate a splitting of $c_0$ and then precompose by the
remaining power of $c_0$ to reach an exponent divisible by the order
of $p$ modulo $d$. Choose a surviving monomial $x^\nu$ in \eqref{eq:quad-3},
set $V=x^{\mathbf q-\nu}$ and $U=c_0V$. Every term of $U$ has
degree $(n_a-cd)\ell q$ in group $a$, and
\begin{equation}\label{eq:quad-4}
[x^{\mathbf q}]U\Delta_F^q\ne0,
 \qquad \deg U=(N-cd^2)\ell q.
\end{equation}
The argument retains $U$ as a polynomial; no coordinatewise
divisibility assertion about its monomials is needed.

Put $L=cd(d-1)\ell q/2$ and
$\mathcal Q=K[x_{aj\alpha}]/(x_{aj\alpha}^{Q})$. Define on
$\mathcal Q_L$ the complete coefficient operator
\begin{equation}\label{eq:quad-5}
T_U(H)(y)=[x^{\mathbf q}]H(x)U(x)
                   \prod_{b,i,\alpha}P_{bi\alpha}(x,y)^q
                       \pmod{(y_{aj\alpha}^{Q})}.
\end{equation}
The kernel has $x$-degree $N\ell q-L$ and $y$-degree $L$.
Choose a primitive $d$th root $\zeta\in\mathbb F_Q$ and let $D$
scale group $a$ by $\zeta^a$. Since every $f_{ai}$ has degree $d$
and the group degrees of $U$ are divisible by $d$, $D$ commutes
with $T_U$. Its complete trace is
\begin{equation}\label{eq:quad-6}
\operatorname{Tr}(DT_U)
 =[x^{\mathbf q}]U(x)
            \prod_{b,i,\alpha}P_{bi\alpha}(x,Dx)^q.
\end{equation}
All output degrees sum to $L$, so this is precisely the trace on
$\mathcal Q_L$. The homogeneous Fourier identity is, for each
equation $i$ and source coefficient $\alpha$,
\begin{equation}\label{eq:quad-7}
P_{bi\alpha}(x,Dx)
       =\binom db\sum_a\zeta^{ab}F_{ai\alpha}(x).
\end{equation}
The matrix $(\binom db\zeta^{ab})_{b,a}$ is invertible over
$\mathbb F_Q$. The top socle identity for a linear substitution
in $K[z_1,\ldots,z_d]/(z_1^Q,\ldots,z_d^Q)$ therefore implies
\begin{equation}\label{eq:quad-8}
\prod_{b,i,\alpha}P_{bi\alpha}(x,Dx)^q
                     =\Delta_F^q\quad\hbox{in }\mathcal Q.
\end{equation}
Here $F_{ai\alpha}^Q=0$ in $\mathcal Q$, and the determinant factor
is one because the matrix is defined over $\mathbb F_Q$.
Thus \eqref{eq:quad-4} makes the trace nonzero. Commutation proves that $T_U$
is not nilpotent. A nonzero vector in its stable image survives
every positive power.

The balanced weights $w(X_{ajv\alpha})=C-v^2$, $C>m^2$, make
the initial form of the full coefficient equation at order $dv+b$
equal to $P_{bi\alpha}(X_v,X_{v+1})$. This holds for every $i$:
the degree of each defining equation is the same $d$.
Iterating \eqref{eq:quad-5} and deleting unused factors gives
\begin{equation}\label{eq:quad-9}
c_0\prod_{j=0}^m\prod_{i,\alpha}
            \operatorname{in}(G_{ji\alpha})^q
                           \notin(X_{ajv\alpha}^{Q}).
\end{equation}
Nonmembership is preserved when factors are deleted. The homogeneous
constant-coordinate minor has a single weight, so \eqref{eq:quad-9} lifts to
the full coefficient equations. The height and localization
certificate, Lemma~\ref{lem:height-certificate}, applies to these
$c\ell(m+1)$ equations. It gives a reduced complete intersection
and a Cartier splitting of $c_0$. On $D(c_0)$ the corresponding
$B[t]/(t^{m+1})$-valued Jacobian minor is a unit, so the full
coefficient differential is surjective. The localization is smooth.
Glassbrenner's criterion gives strong $F$-regularity. Positive
homogeneous contraction makes the resulting normal affine scheme
connected; its normal components are disjoint, so it is integral.

For the first-step assertion, $F$-purity of the closed product gives
$\Delta_F^q\notin(x_{aj}^{Q})$ at every exponent. Its total degree
is $Nq$, so its only surviving monomial is $x^{\mathbf q}$ and
one may take $U=1$. The same trace calculation supplies a nonzero
stable-image vector $H$ of degree $cd(d-1)q/2>0$. The surviving
jet product may retain $H(X_0)$ and discard the other multipliers.
Its nonvanishing shows that $H$ is nonzero in the full coefficient
ring. Its nonvanishing locus lies over the punctured cone, which
is smooth by hypothesis. The same height and localization argument
with regularizer $H$ proves the assertion. All the constructions
persist over algebraically closed extensions.
\end{proof}

\subsection{Diagonal complete intersections and their closed fibres}

Let $M=(a_{ij})$ be a $c\times N$ matrix such that every $c$ columns
are linearly independent, and put
\begin{equation}\label{eq:quad-10}
f_i=\sum_{j=1}^N a_{ij}x_j^d
                  \quad(1\le i\le c),\qquad p\nmid d.
\end{equation}
For any subset of $n\ge c+1$ coordinates, the corresponding
projective complete intersection is smooth. Indeed, the coordinate
power map is finite, so the equations have codimension $c$.
At a point with support $S$, the Jacobian rank equals the rank of
the columns indexed by $S$. If $|S|\ge c$, this rank is $c$.
If $|S|<c$, those columns are independent and the equations force
all nonzero coordinates to vanish, which is impossible in projective
space. The same argument proves that this condition on the columns
is necessary for smoothness of the full projective intersection.

Partition $cd^{r+1}$ selected coordinates into $d^r$ blocks of
size $cd$, and write $\mathbf f_\lambda$ for the tuple restricted
to block $\lambda$. These closed projective complete intersections
have trivial canonical bundle. Their dimension is
\begin{equation}\label{eq:quad-11}
c(d-1)-1.
\end{equation}
For a block in characteristic $p$, define
\begin{equation}\label{eq:quad-12}
h_p(\mathbf f_\lambda)=
 [(\prod_{j\in\lambda}x_j)^{p-1}]
                  (\prod_{i=1}^c f_{\lambda i})^{p-1}.
\end{equation}
The closed cone is $F$-pure exactly when \eqref{eq:quad-12} is nonzero. This
follows directly from the complete-intersection Frobenius criterion:
the displayed product has total degree $cd(p-1)$ in $cd$ variables,
so the full top monomial is its only possible survivor modulo their
$p$th powers. When \eqref{eq:quad-11} is positive, the Koszul connecting map
identifies its one-dimensional top structure-sheaf cohomology with
the top projective Cech class. Frobenius acts there by multiplication
by $h_p$, up to the choice of generator. In particular ordinary
reduction of the closed projective fibre makes \eqref{eq:quad-12} nonzero.

\begin{theorem}[All sources from diagonal closed systems]
\label{qci:diagonal-positive}
Fix $c\ge1$, $d\ge2$, $r\ge1$ and $N\ge cd^{r+1}$. Let
the matrix in \eqref{eq:quad-10} have every $c$ columns independent. In
characteristic $p>d$, suppose a partition of $cd^{r+1}$ selected
coordinates into $d^r$ blocks of size $cd$ has
$h_p(\mathbf f_\lambda)\ne0$ for every block.

For every finite source algebra $A$ of geometric embedding dimension
at most $r$, the coefficient morphism of $\mathbf f$ is faithfully
flat, and every geometric target fibre is a strongly $F$-regular
integral complete intersection of dimension
\begin{equation}\label{eq:quad-13}
(N-c)\dim_K A.
\end{equation}
The same conclusion holds for every tuple $F_i\in A[x_1,\ldots,x_N]$
of degree at most $d$ whose residual degree-$d$ tuple is of the stated
form at each geometric local factor. Thus arbitrary source-valued
lower-degree terms and arbitrary nilpotent top-degree terms are allowed.
\end{theorem}

\begin{proof}
At $r=1$, apply the first-step assertion of
Theorem~\ref{qci:vector-transfer} to the $d$ closed blocks.
Every sum of a collection of these blocks has smooth projectivization
by the column argument, so its isolated-vertex hypothesis holds.
At the induction step, group the $d^r$ blocks into $d$ sets of
$d^{r-1}$ blocks. Over any rectangular source with $r-1$ parameters,
the closed systems are strongly $F$-regular integral complete
intersections by induction. The first assertion of the transfer
theorem adjoins the final parameter at arbitrary order.

For a monomial source, place its finite lower set in a rectangle.
Strong $F$-regularity of the rectangular system gives a splitting
of a nonzero constant-coordinate Jacobian minor. Delete the equations
outside the lower set. The retained equations involve only retained
variables, so nonmembership in the power ideal remains true in the
smaller polynomial ring. Lemma~\ref{lem:height-certificate} gives the monomial
source assertion. The degeneration of the complete multiplication
table then gives every finite local source, by
the multiplication-table degeneration in the proof of
Proposition~\ref{prop:splitting-model} and
Lemma~\ref{lem:regular-initial}.

Extra coordinates have lower positive weight than the selected
critical coordinates. Their coefficient variables are free in the
initial system. The maximal-ideal filtration of the source gives,
for each equation, its residual leading tuple over the associated
graded source, exactly as in Proposition~\ref{prop:coefficient-freedom}.
This handles every target and all the stated coefficient freedoms.
Products over geometric local factors give the general finite source.
Every fibre is nonempty of dimension \eqref{eq:quad-13}; miracle flatness proves
faithful flatness of the coefficient morphism.
\end{proof}

\begin{theorem}[Unconditional quadratic classes in characteristic zero]
\label{qci:charzero}
Let $c\in\{2,3\}$, let $r\ge1$, and work in characteristic zero.
Suppose the degree-two tuple is simultaneously diagonal and its
coefficient matrix has every $c$ columns linearly independent.
If
\begin{equation}\label{eq:quad-14}
N\ge c2^{r+1},
\end{equation}
then every coefficient fibre over every finite source of geometric
embedding dimension at most $r$ is a geometrically rational integral
complete intersection of dimension $(N-c)\dim A$.
Every target and all the source-valued coefficient freedoms of
Theorem~\ref{qci:diagonal-positive} are included. The coefficient
morphisms are faithfully flat.

For $c=2$, simultaneous diagonalization is automatic for every
smooth projective intersection of two quadrics. Consequently
\eqref{eq:quad-14}, with $c=2$, holds for every such smooth intersection,
with no restriction on its moduli.
\end{theorem}

\begin{proof}
For $c=2$, each four-coordinate closed fibre is a smooth intersection
of two quadrics in $\mathbb P^3$. Adjunction and the Koszul sequence
make it a geometrically connected genus-one curve. For $c=3$, each
six-coordinate closed fibre is a smooth $(2,2,2)$ complete
intersection in $\mathbb P^5$, hence a K3 surface.

Suppose first the matrix is defined over a number field. A finite
extension gives every genus-one curve a point. Serre's ordinary
reduction theorem for its elliptic Jacobian gives density-one ordinary
reduction after a finite extension. For the K3 closed fibres,
Bogomolov--Zarhin \cite[Theorem~0.1]{BZ} gives density-one ordinary reduction
after a finite extension. Choose one common extension for the finitely
many blocks. Pullback of a density-zero set of places remains density
zero under a finite extension: residue-degree-one contributions are
bounded by the extension degree, while higher residue degrees have a
convergent norm sum. Hence the closed fibres are simultaneously
ordinary at a density-one set of places. Excluding bad reduction,
denominators and characteristic two, \eqref{eq:quad-12} and
Theorem~\ref{qci:diagonal-positive} apply at every such place.

For each fixed rectangular source, the full coefficient equations
therefore have strongly $F$-regular reductions at these places.
The regular sequence lifts over the local discrete valuation ring.
Rationality follows by the dense $F$-rational type criterion
\cite{Hara,MehtaSrinivas}.
Positive homogeneous contraction propagates the property from the
vertex to the entire coefficient scheme.

For arbitrary characteristic-zero coefficients, spread the finitely
many matrix entries over an integral finitely generated
$\mathbb Q$-algebra. Localize so that the base is smooth and the
finitely many maximal minors remain nonzero. A closed point has
number-field residue, so its rectangular coefficient scheme is
rational by the preceding argument. The coefficient family is flat
at its homogeneous vertex because the fibre equations form a regular
sequence. Elkik's deformation theorem \cite{Elkik} carries rationality to the
generic vertex; positive contraction again gives the whole generic
fibre. The original coefficient field is an extension of this generic
field, so this proves the assertion for the original tuple.

Rationality of every rectangular $r$-source scheme gives integrality
after one further ordinary jet. The all-source comparison theorem
gives integrality over every source of embedding dimension at most
$r+1$. Applying the ordinary rational-jet criterion to a fixed
$r$-source then proves its rationality. The residual-leading-form
filtration proves the target and coefficient variants, and the usual
dimension argument proves faithful flatness.

It remains to justify the last assertion. Over an algebraic closure,
a smooth pencil of quadrics contains a nonsingular member. Here is
an elementary argument. The radical of any singular member has
dimension at most one: if it had dimension at least two, the other
quadric would have a projective zero on that radical, giving a
singular base point. If the determinant of the pencil vanished
identically, its generic radical would have dimension one, with
vector $v(t)$ satisfying $(Q_0+tQ_1)v(t)=0$. Differentiating
$v(t)^{\mathsf T}(Q_0+tQ_1)v(t)=0$ gives
$v(t)^{\mathsf T}Q_1v(t)=0$, and then also
$v(t)^{\mathsf T}Q_0v(t)=0$, again a singular base point.

Take $Q_0$ nonsingular. The operator $Q_0^{-1}Q_1$ is self-adjoint
for $Q_0$. A repeated eigenvalue with a multidimensional eigenspace
gives an isotropic eigenvector, hence a singular base point. A
nontrivial Jordan block gives an eigenvector in the image of
$Q_0^{-1}Q_1-\lambda$, whose self-pairing is zero by self-adjointness,
with the same consequence. Thus all eigenvalues are distinct.
Normalize its orthogonal eigenvectors to obtain
\begin{equation}\label{eq:quad-15}
q_0=\sum_jx_j^2,
             \qquad q_1=\sum_j\lambda_jx_j^2,
                   \qquad\lambda_i\ne\lambda_j\ (i\ne j).
\end{equation}
Every two columns $(1,\lambda_j)$ are independent. These are exactly
the required hypotheses. This is also Reid's classical
diagonalization criterion, \cite[Proposition~2.1]{Reid}.
\end{proof}

\subsection{Ideal pairs, terminality and exact thresholds}

For the diagonal tuple \eqref{eq:quad-10} at the critical count $N=cd^{r+1}$,
put
\begin{equation}\label{eq:quad-16}
C_{c,d,r}=\frac{cd^r(d-1)}2.
\end{equation}
For a local source $A$, let $\mathfrak a_A$ be the ideal of its
original constant coordinates in $J_A(V(\mathbf f))$.

\begin{proposition}[A constant-coordinate certificate for the tuple]
\label{qci:pair}
Under the positive-characteristic hypotheses of
Theorem~\ref{qci:diagonal-positive}, for every local source of
embedding dimension at most $r$ there are $Q=p^e$ and a monomial
$K_A$ in its original constants, of degree
$C_{c,d,r}(Q-1)$, such that
\begin{equation}\label{eq:quad-17}
K_A\Delta_A^{Q-1}\notin(X_{j\alpha}^{Q}).
\end{equation}
Here $\Delta_A$ is the product of all coefficient equations of the
tuple. Thus $(J_A(V(\mathbf f)),\mathfrak a_A^{C_{c,d,r}})$ is
globally sharply $F$-pure. For the characteristic-zero quadratic
classes of Theorem~\ref{qci:charzero}, the corresponding pair is
log canonical. At $N>cd^{r+1}$, the exponent may be increased to
\begin{equation}\label{eq:quad-18}
C_{c,d,r,N}=C_{c,d,r}+N-cd^{r+1}.
\end{equation}
\end{proposition}

\begin{proof}
At the first source direction the transfer has $U=1$, and its stable
image vector has original-constant degree $cd(d-1)(Q-1)/2$.
One monomial of that vector still gives nonmembership, proving
\eqref{eq:quad-17}. At a subsequent direction choose pure-constant certificates
for all $d$ closed groups, at one common Frobenius exponent with
$d\mid Q-1$. Their product has degree
$dC_{c,d,r-1}(Q-1)=C_{c,d,r}(Q-1)$. Use that product in place of
$c_0$ in \eqref{eq:quad-3}--\eqref{eq:quad-4}. Its group homogeneity gives the same nonzero
Fourier trace. The iterated product contains this monomial at source
level zero; deleting other factors proves \eqref{eq:quad-17}. This use of a
monomial does not require that its nonvanishing locus be smooth:
strong $F$-regularity is already established by the separate minor
argument.

Lower-set deletion and the multiplication-table degeneration preserve
the basis vector $1$ and therefore preserve the original constants.
They give \eqref{eq:quad-17} for every finite local source. At extra coordinates,
multiply the certificate by the $(Q-1)$st power of each unused
original constant. Those coordinates are free in the initial system,
which proves \eqref{eq:quad-18}.

For characteristic zero spread the matrix, source multiplication,
nilpotent algebra generators and original-constant ideal over one
integral finitely generated base. The simultaneous ordinary reductions
used above are dense in this base: every nonempty open has a
characteristic-zero point with number-field residue, and its finite
collection of closed genus-one or K3 fibres has the required ordinary
places after a finite extension. The coefficients of the source can
be spread along with this construction. The dense sharply
$F$-pure-type implication for ideal pairs then gives log canonicity,
using the already proved rational Gorenstein coefficient variety.
Equivalently every divisor over that variety satisfies
\begin{equation}\label{eq:quad-19}
A_{J_A(V(\mathbf f))}(E)
          \ge C_{c,d,r,N}\operatorname{ord}_E(\mathfrak a_A).
\end{equation}
\end{proof}

\begin{theorem}[Exact quadratic thresholds]
\label{qci:sharp}
Work in characteristic zero, and suppose either that $c=2$ and
$X\subset\mathbb A^N$ is the cone over any smooth projective
intersection of two quadrics, or that $c=3$ and $X$ is the cone over
a smooth simultaneously diagonal intersection of three quadrics.
Then the following hold.
\begin{enumerate}
\item For $s\ge2$, every finite-source scheme $J_A(X)$ of geometric
embedding dimension at most $s$ is a geometrically integral
complete intersection of the expected dimension if and only if
\begin{equation}\label{eq:quad-20}
N\ge c2^s.
\end{equation}
The same bound is necessary and sufficient for every such scheme
to be geometrically normal.
\item For $r\ge1$, every finite-source scheme $J_A(X)$ of geometric
embedding dimension at most $r$ has rational singularities if and
only if $N\ge c2^{r+1}$. At that bound every such scheme is
geometrically locally factorial and terminal.
\item At $N\ge c2^{r+1}$, every local source of embedding dimension
at most $r+1$ gives a singular locus of codimension at least
\begin{equation}\label{eq:quad-21}
c2^{r-1}+N-c2^{r+1}.
\end{equation}
These schemes are locally factorial whenever the displayed bound
is at least four.
\end{enumerate}
All positive conclusions hold for every target fibre and all tuples
of degree at most two over the source whose residual leading tuple
is the stated one. Their coefficient morphisms are faithfully flat.
A singular coefficient fibre in assertion~\textup{(2)} has no
projective crepant resolution.
\end{theorem}

\begin{proof}
Theorem~\ref{qci:charzero} proves rationality at the bound in (2).
For $d=2$, the exponent \eqref{eq:quad-18} is at least $c2^{r-1}\ge2$.
The singular locus of every expected source complete intersection
is the inverse image of the vertex: away from the vertex formal
smoothness gives a smooth coefficient scheme, while over the vertex
the $c$ constant equations have zero Jacobian rows. Therefore
\eqref{eq:quad-19} gives log discrepancy at least two at every exceptional
divisor centred in the singular locus. The varieties are terminal.

Every ordinary jet of a terminal rectangular $r$-source is normal,
by the Ein--Musta\c{t}\u{a} criterion. The full normal-source comparison
theorem transfers this to every source of embedding dimension at
most $r+1$. The ideal-pair discrepancy bound, the local complete
intersection jet formula, and the codimension clause of that same
comparison give \eqref{eq:quad-21}, exactly as in
Lemma~\ref{lem:quotient} and the proof of Corollary~\ref{cor:all-p-generic}. Taking $r=s-1$ proves the
sufficient direction of (1), including normality.

For local factoriality in (2), if $r\ge2$ then
$c2^{r-1}\ge4$ and complete-intersection parafactoriality applies.
If $r=1$, every local source is curvilinear. For an ordinary jet of
positive order $m$, the vertex fibre is $\mathbb A^N$ at $m=1$,
and is $J_{m-2}(X)\times\mathbb A^N$ at $m\ge2$, by homogeneity.
Its codimension in the expected jet scheme is exactly $N-2c\ge4$.
The order-zero cone has still larger singular codimension.
Parafactoriality therefore proves this remaining case too.

The full initial coefficient ideals carry normality and integrality
to every target and every stated coefficient tuple. Their Jacobian
minors retain the singular-codimension lower bounds, proving the
factoriality assertions after perturbation. The ordinary jets of
an $r$-source coefficient fibre are coefficient fibres over the
source with one additional truncated parameter. Their proved normality
gives terminality after perturbation. Products handle geometric
local factors. A projective crepant resolution of a terminal
singularity is small, and local factoriality excludes a projective
small resolution by the relatively ample divisor argument.

For necessity in (1), take
$A_M=k[t_1,\ldots,t_s]/(t_1,\ldots,t_s)^M$ and
$I=(t_1,\ldots,t_s)^{\lceil M/2\rceil}A_M$.
Since $I^2=0$, the linear space $I^N$ lies in the zero coefficient
fibre of every homogeneous quadratic tuple. Its excess over expected
dimension is
\begin{equation}\label{eq:quad-22}
c\binom{M+s-1}{s}
       -N\binom{\lceil M/2\rceil+s-1}{s}.
\end{equation}
This is positive for all sufficiently large $M$ if $N<c2^s$.
The open part over the smooth cone has the expected dimension,
so such a fibre cannot be irreducible of the expected dimension.
Every homogeneous irreducible component contains the origin; hence
normality would force the coefficient scheme to be integral, since
normal components are disjoint. Thus this example also rules out
the simultaneous normality assertion.

If all sources of embedding dimension at most $r$ had rational
singularities, the ordinary rational-jet criterion and the all-source
comparison would make every source of embedding dimension at most
$r+1$ integral of expected dimension. Applying \eqref{eq:quad-22} with $s=r+1$
forces $N\ge c2^{r+1}$. This proves the necessary direction in (2)
and completes the sharp statements.
\end{proof}

\subsection{Calabi--Yau cones as transverse singularities}

Let
\begin{equation}\label{eq:quad-23}
B_s=k[\epsilon_1,\ldots,\epsilon_s]/(\epsilon_a\epsilon_b:a,b),
                         \qquad s\ge1.
\end{equation}
This source has length $s+1$ and square-zero maximal ideal.

\begin{proposition}[The transverse cone for a square-zero source]
\label{qci:transverse}
Let $k$ have characteristic zero, let $c\ge1$, and let
$q_i=\sum_j a_{ij}x_j^2$ be a diagonal tuple with every $c$ columns
of $(a_{ij})$ independent. Suppose $N\ge(s+1)c+2$.
Along a nonempty open of the fibre over the vertex in $J_{B_s}(X)$,
the generic transverse singularity is the affine cone over a smooth
complete intersection of $c$ quadrics in
\begin{equation}\label{eq:quad-24}
\mathbb P^{N-sc-1}.
\end{equation}
The vertex fibre has codimension $N-(s+1)c$ on this open. Blowing
up the transverse vertex resolves it and gives an exceptional divisor
of log discrepancy
\begin{equation}\label{eq:quad-25}
N-(s+2)c.
\end{equation}
In particular the transverse singularity is non-log-canonical when
$N<(s+2)c$, strictly log canonical when $N=(s+2)c$, canonical but
nonterminal when $N=(s+2)c+1$, and terminal when $N\ge(s+2)c+2$.

For $c=2$ the statement applies to every smooth intersection of
two quadrics after simultaneous diagonalization.
\end{proposition}

\begin{proof}
Write a $B_s$-valued coordinate vector as
$x+\sum_{a=1}^s\epsilon_a v_a$. Its complete coefficient equations
are exactly
\begin{equation}\label{eq:quad-26}
q_i(x)=0,\qquad
       \sum_j a_{ij}x_jv_{aj}=0
          \quad(1\le i\le c,\ 1\le a\le s),
\end{equation}
where the invertible scalar two has been removed from the linear
equations. Over the open on which the $sc$ linear forms in $x$ are
independent, solve for $sc$ coordinates of $x$. This is an invertible
linear change depending regularly on the $v_a$. The remaining
equations are $c$ quadratic forms on a vector bundle of rank $N-sc$.

The open where their projectivization is smooth is nonempty. Choose
$sc$ coordinate indices, partitioned into $s$ sets of size $c$, and
let $v_a$ be one on its set and zero elsewhere. The maximal-minor
condition makes the linear forms for $v_a$ span exactly those $c$
coordinate functionals. Thus their common kernel is the remaining
coordinate subspace. The restricted tuple has smooth projectivization
by the same maximal-minor condition. Independence and projective
smoothness are open, proving the claim for a nonempty open of all
the $v_a$. Restricting to its geometric generic point gives exactly
the cone in \eqref{eq:quad-24}; this is a statement about the actual coefficient
equations, with no replacement of the target.

The cone has dimension $(N-sc)-c=N-(s+1)c\ge2$. Its smooth
positive-dimensional projectivization is connected, so the cone is
normal and integral. The vertex fibre has the asserted codimension.
Blowing up the origin of the ambient $N-sc$ variables has discrepancy
$N-sc-1$. Each of the $c$ equations vanishes to order two. Adjunction
therefore gives discrepancy $N-sc-1-2c$ for the cone, which is
log discrepancy \eqref{eq:quad-25}. The strict transform is the total space of
$\mathcal O(-1)$ over the smooth projective complete intersection,
so this is a resolution with one smooth exceptional divisor.
The four assertions follow from this resolution and its further
smooth blowups.
\end{proof}

\begin{corollary}[Sharp singular codimension and the elliptic and K3 boundary]
\label{qci:boundary}
For either class in Theorem~\ref{qci:sharp}, with $N\ge4c$, the
minimum singular codimension among all finite local sources of
embedding dimension at most two is exactly
\begin{equation}\label{eq:quad-27}
N-3c.
\end{equation}
It is attained by the source $B_2$ of length three.
At the critical count $N=4c$, its generic transverse singularity is
the strictly log canonical cone over a smooth $(2,\ldots,2)$
Calabi--Yau complete intersection in $\mathbb P^{2c-1}$.
For $c=2$, this is a degree-four simple elliptic surface singularity.
For $c=3$, it is the three-dimensional cone over a degree-eight K3
surface.
\end{corollary}

\begin{proof}
The lower bound in \eqref{eq:quad-21}, with $r=1$, is $N-3c$ for every source
of embedding dimension at most two. Proposition~\ref{qci:transverse}
with $s=2$ attains exactly that codimension on $B_2$. At $N=4c$,
adjunction makes the projective transverse intersection Calabi--Yau,
and its single exceptional divisor has log discrepancy zero. For
$c=2$ the exceptional curve is elliptic and has self-intersection
$-4$, giving the stated simple elliptic singularity. For $c=3$ the
exceptional surface is the smooth $(2,2,2)$ K3 surface.
\end{proof}

\subsection{Nets of quadrics and their discriminant sextics}

The closed K3 systems need not be diagonal. Choose $b$ groups of
six variables, and in group $a$ choose symmetric matrices
$Q_{a1},Q_{a2},Q_{a3}$. Put
\begin{equation}\label{eq:quad-28}
q_i=\sum_{a=1}^b x_a^{\mathsf T}Q_{ai}x_a,\qquad
 D_a=\left\{\det\left(\sum_{i=1}^3\lambda_iQ_{ai}\right)=0\right\}
                                  \subset\mathbb P^2_\lambda.
\end{equation}
Thus $D_a$ is the discriminant sextic of the corresponding net.

\begin{theorem}[Nets with transverse discriminant sextics]
\label{qci:nets}
Suppose every $D_a$ is smooth, any two meet transversely, and no
three have a common point. Work in characteristic zero and put
$N=6b$. Then $V(q_1,q_2,q_3)$ is the cone over a smooth projective
complete intersection. All three conclusions of
Theorem~\ref{qci:sharp}, with $c=3$, hold for this cone, including
their exact thresholds, target fibres, source-valued coefficient
freedoms and singular-codimension bounds.

These hypotheses define a nonempty open family. More precisely,
given any finite collection of six-variable nets with smooth
discriminant sextics, independent generic changes of basis in the
three equations put their discriminants in the required position.
The individual K3 surfaces are unchanged by these basis changes.
The full tuple is not simultaneously diagonal: its determinant is
the product of the smooth irreducible sextics $D_a$, whereas a
simultaneously diagonal tuple has a product of linear forms as its
determinant.
\end{theorem}

\begin{proof}
For a net with smooth discriminant, each singular member has
corank one: at a matrix of corank at least two, all first derivatives
of its determinant vanish. Write $v_a$ for a nonzero kernel vector
at $\lambda\in D_a$. The adjugate matrix is a nonzero scalar
multiple of $v_av_a^{\mathsf T}$, so
\begin{equation}\label{eq:quad-29}
\left( v_a^{\mathsf T}Q_{a1}v_a,
        v_a^{\mathsf T}Q_{a2}v_a,
        v_a^{\mathsf T}Q_{a3}v_a\right)
                         =\kappa_a\,\nabla D_a(\lambda),
                         \qquad\kappa_a\ne0.
\end{equation}
Here $\nabla D_a$ denotes the gradient of the displayed determinant
equation. Its nonvanishing also proves smoothness of the base
intersection of the net: a singular base point would be such a
kernel vector with all three entries on the left equal to zero.
The complete intersection in $\mathbb P^5$ is consequently a
smooth K3 surface.

If the summed projective intersection had a singular point, some
$\lambda\in\mathbb P^2$ would satisfy
$\bigl(\sum_i\lambda_iQ_{ai}\bigr)x_a=0$ for every group $a$.
Every active group $x_a\ne0$ then has $\lambda\in D_a$ and
$x_a=t_av_a$ with $t_a\ne0$. The three defining equations give
\begin{equation}\label{eq:quad-30}
\sum_{a:\,x_a\ne0}
                         t_a^2\kappa_a\nabla D_a(\lambda)=0.
\end{equation}
At most two groups can be active. If there is one, smoothness of
its discriminant contradicts \eqref{eq:quad-30}. If there are two, transverse
intersection makes their two normal covectors independent, again
a contradiction. These projective covectors are represented by
the displayed gradients: Euler's relation makes each gradient
annihilate $\lambda$. The same argument applies to every partial
sum of the groups. The equations have codimension three, since
Krull's bound gives nonzero common zeros and the Jacobian there has
rank three. Their smooth positive-dimensional projective complete
intersections are connected and hence integral.

At the critical count for a source of embedding dimension $r$,
select $2^r$ of the K3 groups. Over a number field they have
simultaneous ordinary reductions at density-one places after a
finite extension. Their closed cones are therefore $F$-pure.
The first-step assertion of Theorem~\ref{qci:vector-transfer}
applies to each pair of groups, because the corresponding partial
sum has a smooth projectivization. Its full assertion then adjoins
each further source direction. The same ordinary-reduction,
spreading and source-comparison proof as in
Theorem~\ref{qci:charzero} gives all finite sources in characteristic
zero. The certificate of Proposition~\ref{qci:pair} uses only common
degree, homogeneity of each group and the closed $F$-pure systems,
so its proof applies unchanged. The full cone is smooth away from
its vertex, which supplies the remaining hypothesis for terminality
and the $r=1$ factoriality argument. Extra groups, target values and
source-valued perturbations are handled by the same initial systems.
The universal obstruction \eqref{eq:quad-22} proves necessity of the stated
thresholds.

A general plane in the space of symmetric $6\times6$ matrices
avoids the corank-at-least-two locus, which has codimension three,
and meets the smooth determinant hypersurface transversely. Thus
smooth discriminant sextics exist. For fixed smooth plane curves,
generic projective translates meet transversely by generic
smoothness of the incidence correspondence for the transitive
$\operatorname{PGL}_3$ action. They also avoid the finitely many
pairwise intersections already chosen. Induction on the number
of curves gives the required arrangement. Changes of basis of the
three defining quadrics induce exactly these projective changes in
the common $\lambda$ plane and preserve each closed K3 surface.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[Does projective smoothness suffice?]\label{q:smooth}
Over an algebraically closed field of characteristic zero, let $X$
be the affine cone over any smooth projective complete intersection
of multidegree $(d_i)$ in $\mathbf P^{N-1}$. For $s\ge2$, does
$N\ge D_s$ force $J_A(X)$ to be an integral complete intersection
of the expected dimension for every local source of embedding
dimension at most $s$? A test case is an arbitrary smooth intersection
of three quadrics in $\mathbf P^{11}$, with $s=2$, allowing the
discriminant of the net to degenerate.
\end{question}

\section{Fixed hypersurfaces and affine factoriality}

\begin{theorem}[A test in one source direction]\label{thm:fixed-ordinary}
Fix $p>d$ and suppose that at $N=d^2$ all ordinary jets of
$F_{d,N}=0$ are geometrically strongly $F$-regular complete
intersections of the expected dimension. For every $r\ge1$ the
sharp bound for this conclusion over all sources of geometric
embedding dimension at most $r$ is $N\ge d^{r+1}$. This includes
all targets and arbitrary source coefficients with residual leading
form $F_{d,N}$. The coefficient maps are faithfully flat.
In particular the result holds for every $p\equiv1\bmod d$.
\end{theorem}

\begin{proof}
Use Theorem~\ref{qci:vector-transfer} with $c=1$ and $d$ copies
of the Fermat form in $d^r$ variables to pass from $r-1$ to $r$
directions for $r\ge2$. The ordinary base case is integral by
normality and homogeneous contraction. As in the proof of
Theorem~\ref{qci:diagonal-positive}, retain the Jacobian multiplier
in the original constants and delete the unwanted equations of a
rectangle to obtain every monomial source. For the ordinary base
case such a multiplier exists by strong $F$-regularity applied to
a nonzero derivative on the punctured cone. Degeneration, extra
coordinates and changes of coefficients are exactly the operations
in that proof. Proposition~\ref{prop:frobenius-obstruction} gives
necessity. Theorem~\ref{main:orders} supplies the congruence primes.
\end{proof}

\begin{theorem}[Sums of fixed forms]\label{thm:blocks}
Take $r\ge1$, $d\ge3$, $N=d^{r+1}$ and
\[
                  f=\sum_{\lambda=1}^{d^r}g_\lambda ,
\]
where the $g_\lambda$ define arbitrary smooth degree-$d$ hypersurfaces
in disjoint copies of $\PP^{d-1}$. At $p>d$ suppose
\[
 h_p(g_\lambda)=[(z_1\cdots z_d)^{p-1}]g_\lambda^{p-1}\ne0
 \quad\text{for every }\lambda .
\]
Every coefficient fibre of geometric source embedding dimension
at most $r$ is a geometrically strongly $F$-regular integral complete
intersection of dimension $(N-1)\dim_k A$. For a local source
the vertex pair of the homogeneous system is sharply $F$-pure at
exponent $C=d^r(d-1)/2$.

In characteristic zero, take $d=3$ or $4$. The same dimension and
integrality conclusions hold, the fibres are rational and terminal,
and the homogeneous vertex pair is log canonical at $C$. Up to
embedding dimension $r+1$ all fibres are geometrically normal and
factorial with singular codimension at least $C$. In particular
every $(r+1)$-fold iterated jet is integral at the necessary variable
count in Musta\c{t}\u{a}'s Question~5.10. These characteristic-zero
assertions hold in any degree $d\ge3$ assuming weak ordinarity for
the product of the given projective hypersurfaces.

All fibre assertions include every target and every source-valued
polynomial with the indicated residual highest form. The coefficient
maps are faithfully flat.
\end{theorem}

\begin{proof}
The only possible survivor of $g_\lambda^{p-1}$ modulo the $p$th
powers is the socle monomial. Thus the hypotheses make all block
cones $F$-pure. Every partial sum is smooth off its vertex by the
Jacobian criterion. Group the forms $d$ at a time and apply both
parts of Theorem~\ref{qci:vector-transfer} successively. The
proof of Proposition~\ref{qci:pair} retains constant monomials
of degrees $d(d-1)(Q-1)/2$ in the first direction and multiplies
the degree by $d$ at every subsequent step. Its proof and that
of Theorem~\ref{qci:diagonal-positive} use only block homogeneity
and smoothness away from the vertex once the closed systems are
$F$-pure. This proves the first assertion, including the passage
from rectangles to arbitrary sources.

For $S=V(g_\lambda)\subset\PP^{d-1}$ the hypersurface sequence
identifies $H^{d-2}(S,\mathcal O_S)$ with the line spanned by
$1/(z_1\cdots z_d)$ in top cohomology of $\mathcal O(-d)$.
Frobenius sends its generator to
$g_\lambda^{p-1}/(z_1\cdots z_d)^p$, so its scalar is $h_p(g_\lambda)$.
For smooth plane cubics and quartic K3 surfaces the simultaneous
ordinary reductions used in Theorem~\ref{qci:charzero} apply.
In general the top cohomology of the product is the tensor product
of these lines, so weak ordinarity of this one variety supplies the
required simultaneous reductions. The argument of
Proposition~\ref{qci:pair} gives the log discrepancy bound
$A(E)\ge C\ord_E(I_0)$.

Since $C\ge3$, the homogeneous fibres are terminal. Apply the jet
criterion \eqref{eq:jet-criteria}, its discrepancy formula and
Lemma~\ref{lem:quotient} to get normality and singular codimension
at least $C$ in the extra direction. Proposition~\ref{prop:coefficient-freedom}
carries these bounds to all coefficients and targets. Taking
ordinary jets recovers terminality in the lower range. The residual
cone has dimension at least eight and an isolated singularity, so
Proposition~\ref{prop:factorial} gives affine factoriality throughout.
Products over geometric local factors follow by applying the same
proposition to the residual product cone and the divisor comparison
factor by factor. Equal fibre dimensions give faithful flatness.
\end{proof}

\subsection{Invertible forms in every degree}
Let $g=\sum_{j=1}^d c_j z^{v_j}$ have degree $d\ge3$ in $d$ variables,
with all $c_j\ne0$ and $V=(v_1,\ldots,v_d)$ invertible over $\Q$.
The Berglund--H\"ubsch transpose weights \cite{BHtrans} are
$w=V^{-1}{\bf1}$. They sum to one.

\begin{theorem}[Sharp Delsarte sums]\label{sc:delsarte-sums}
The conclusions of Theorem~\ref{thm:blocks} hold in characteristic
zero for arbitrary sums of $d^r$ such forms in disjoint variables
with smooth projective zero sets. At $p>d$ with the same smoothness
assumption, the Hasse test for each block holds exactly when $p\equiv1$
modulo the least common denominator of its transpose weights.
\end{theorem}
\begin{proof}
Each coordinate point requires a monomial $z_i^d$ or
$z_i^{d-1}z_j$ by smoothness. They account for all $d$ terms.
Draw an arrow $i\to j$ for each mixed term. Two arrows from
different vertices cannot end at the same third vertex. Otherwise
on the line spanned by their sources, the only possibly nonzero
derivative is the sum of two nonzero multiples of $(d-1)$st powers,
which vanishes somewhere over the algebraic closure. The form
itself vanishes on this line. Hence the components are loops,
chains ending in a pure power, and single pure powers.

A loop and a single pure power have weights $1/d$. On a chain
of length $a\ge2$ they satisfy
\[
 w_1=\frac1{d-1},\qquad
 w_j=\frac{1-w_{j-1}}{d-1}\quad(1<j<a),\qquad
 w_a=\frac{1-w_{a-1}}d .
\]
In particular all are positive. With $q=p-1$, a contribution to
the socle coefficient requires $Vn=q{\bf1}$, so $n=qw$.
It contributes exactly when integral, in which case
\[
         h_p(g)=\frac{q!}{\prod_j(qw_j)!}\prod_j c_j^{qw_j}\ne0 .
\]
For characteristic zero rescale each block over the algebraic
closure to coefficients one, using the torus isogeny defined by $V$.
These normalized blocks have good reduction away from finitely many
primes. Dirichlet's theorem supplies infinitely many primes in the
common congruence class. The simultaneous reductions in the proof
of Theorem~\ref{thm:blocks} thus apply in every degree.
\end{proof}

\begin{corollary}[Factoriality up to the normality threshold]\label{cor:fixed-ufd}
In characteristic zero let $s\ge2$. For Fermat forms take
$N\ge\nu(d,s)$, and for the quadrics of Theorems~\ref{qci:sharp}
and~\ref{qci:nets} take $N\ge c2^s$. Over every finite source of
geometric embedding dimension at most $s$, all coefficient fibres
are geometrically factorial integral complete intersections with
only scalar units. In the Fermat case their singular codimension
is at least $C_{s-1,N}$ in the notation of Section~\ref{app:fermat}.
The fibres are terminal up to embedding dimension $s-1$.
All these statements allow every target and all changes of
coefficients preserving the residual highest forms. Singular
terminal fibres here and in Theorem~\ref{thm:blocks} admit no
projective crepant resolution.
\end{corollary}

\begin{proof}
For Fermat forms apply the discrepancy bound in
Proposition~\ref{prop:fermat-pair} to rectangular sources and use
the closed-centre comparison as in Theorem~\ref{qci:sharp}.
Proposition~\ref{prop:coefficient-freedom} gives the same bounds
for every full fibre. Normality follows from
Corollary~\ref{cor:fermat-normal} and the quadratic theorems.
Now $N-c\ge4$ and the leading cone is smooth away from its vertex.
Proposition~\ref{prop:factorial} applies even when the full
fibre has singular codimension two or three. For products, the
residual product is a complete intersection regular in codimension
three. The product of the affine bundles over its smooth locus
gives the same class group comparison as in Theorem~\ref{thm:divisors}.
Terminality follows by taking ordinary jets. The relatively ample
divisor argument after Proposition~\ref{prop:factorial} excludes
projective crepant resolutions.
\end{proof}
\section{A finite coefficient criterion for complete intersections}
\label{sec:complete-intersection-transfer}

Let $d_1,\ldots,d_c\ge2$ and write
\[
 N_0=\sum_{i=1}^c d_i^2,\qquad
 S=\sum_{i=1}^c\frac{d_i(d_i+1)}2,\qquad
 R=\sum_{i=1}^c\frac{d_i(d_i-1)}2,
 \qquad N_0=S+R.
\]
Fix any prime $p$ and put $q=p-1$. There is no degree or
congruence restriction on $p$ in this section.

\subsection{The joint finite transfer}

Let $f_i$ be homogeneous forms of degrees $d_i$ in $N_0$
variables. Define
\[
 P_{i,b}(x,y)=[t^b]f_i(x+ty),\qquad
 \Psi_f(x,y)=\prod_{i=1}^c\prod_{b=0}^{d_i-1}
                         P_{i,b}(x,y)^q,
\]
and
\[
 W=(k[x_1,\ldots,x_{N_0}]/(x_a^p))_{Rq},\qquad
 T_f(H)(y)=[x_1^q\cdots x_{N_0}^q]H(x)\Psi_f(x,y)
                                   \pmod{(y_a^p)}.
\]
The bidegree of $\Psi_f$ is $(Sq,Rq)$, so $N_0=S+R$
makes $T_f$ an endomorphism of the one finite-dimensional
space $W$.

\begin{theorem}[One coefficient open for a complete intersection]
\label{ci:uniform-open}
In the space of tuples of homogeneous forms of degrees
$(d_1,\ldots,d_c)$ in $N_0$ variables there is a nonempty
Zariski open, defined over $\mathbb F_p$, on which every
ordinary jet of the affine complete intersection is
geometrically strongly $F$-regular, integral and a complete
intersection of dimension $(m+1)(N_0-c)$, simultaneously
for every $m\ge0$.

If $B=\dim W$, one such open is the intersection of
$T_f^B\ne0$ with the locus of smooth projective complete
intersections of dimension $N_0-c-1$. On this open every
ordinary jet also has a global ideal-pair splitting with
exponent
\[
 c_m=N_0-\sum_{i=1}^c\sum_{j=0}^{\min(m,d_i-1)}(d_i-j)
\]
for the ideal of all original constant coordinates.
Its global $F$-pure threshold and its threshold at the
homogeneous origin both equal $c_m$.
\end{theorem}

\begin{proof}
Use the disjoint tuple $f_i=P_{d_i,1}$ of
Proposition~\ref{prop:residue}. In each block of degree $d$, write
its variables as $x_{b,j}$ with $0\le b,j<d$ and put
\[
 H(x)=\prod_{i}\prod_{0\le j<b<d_i}x_{i,b,j}^q\in W .
\]
For every $h\ge1$, consider
$H(X_0)\prod_{s=0}^{h-1}\Psi_f(X_s,X_{s+1})$.
In the polar of index $b$ the weight \eqref{eq:residue-weight}
selects precisely the factors at level $s+1$ with $j<b$ and at
level $s$ with $j\ge b$ in block $b$. Indeed this is
\eqref{eq:leading} for index $ds+b$, and that selected monomial
already lies in the polar. The product has unique leading monomial
\[
             \left(\prod_{s=0}^{h-1}\prod_{a=1}^{N_0} X_{a,s}^q\right)
                    H(X_h)
\]
with coefficient one. Thus $[H]T_f^h(H)=1$. Truncation between
steps cannot affect this coefficient, since exponents only increase.
This proves nonnilpotency in every characteristic. The smooth
complete-intersection open is nonempty by Bertini for the full
very ample systems. Irreducibility of the parameter space makes
the two opens intersect.

Fix a tuple in this intersection and an ordinary jet
order $m$. Write $G_{i,j}$ for its full coefficient
equations, $1\le i\le c$, $0\le j\le m$.
Write $I_0=(X_{1,0},\ldots,X_{N_0,0})$ for the ideal of
the constant coordinates in its coefficient ring.
For positive weights $w(X_{a,s})=C-s^2$ with $C>m^2$,
\[
 \operatorname{in}G_{i,d_i s+b}
       =P_{i,b}(X_s,X_{s+1}),\qquad 0\le b<d_i.
\]
Set
\[
 h=\max_i\left\lceil\frac{m+1}{d_i}\right\rceil
\]
and choose a degree-$Rq$ monomial $H$ with $T_f^hH\ne0$.
The product over all $h$ complete joint blocks survives
modulo all coordinate $p$th powers, because successive
top-coefficient extraction gives $T_f^hH$.

The requested coefficient product is a subproduct of
that complete product: for each $i$, its indices
$0\le j\le m$ lie among $0\le j<d_i h$.
If $H$ times this requested subproduct vanished in the
Frobenius quotient, multiplying the omitted factors
would make the complete product vanish as well. This
contradiction proves survival of the requested product.
For $m\ge1$, $d_i\ge2$ implies $h\le m$, so every
coordinate level $0,\ldots,h$ in the comparison is an
actual jet coordinate. For $m=0$, the requested product
uses only $X_0$; the auxiliary $X_1$ in the complete
comparison does not affect membership in $(X_{a,0}^p)$.
This addresses the different block endpoints for
different degrees without equating their numbers of
complete blocks.

Since $H$ is weight homogeneous, survival of the initial
product implies
\[
        H(X_0)\prod_{i,j}G_{i,j}^{p-1}
                                 \notin(X_{a,s}^p).
\]
Lemma~\ref{lem:height-certificate} proves that the original
coefficient equations form a regular sequence, and
provides a quotient Cartier map sending $H$ to $1$.
The resulting ring is reduced, and $H$ avoids all its
minimal primes. Since $Rq>0$, $D(H)$ lies over the
punctured cone. That cone is smooth, so its jets are
smooth and the localized coefficient ring is regular.
The smooth projective complete intersection is connected
and irreducible, since its dimension is positive; the
smooth jet open is therefore irreducible. As every
component meets $D(H)$, the whole coefficient ring is
integral. Glassbrenner's criterion now gives strong
$F$-regularity.

To obtain the full ideal order at a short jet order,
multiply $H$ only by the omitted factors of the first
joint block:
\[
 K=H\prod_{i:m<d_i-1}\prod_{b=m+1}^{d_i-1}
                    P_{i,b}(X_0,X_1)^q.
\]
This times the requested polarized product is still
a subproduct of the surviving full $h$-block product,
so it survives. Every monomial of $K$ has constant-variable
degree $c_mq$. Select one monomial of $K$ whose product
with the requested system survives, and use it in the
ambient Cartier certificate. For $m=0$, first extract
an auxiliary $X_1$ coefficient, since the requested
system is independent of $X_1$. This gives a splitting
element in $I_0^{c_m(p-1)}$. Iterating its splitting
proves $F$-purity of the ideal pair at every Frobenius
power, in the same coefficient open for every order.

For the opposite threshold inequality, every monomial
of $G_{i,j}$ contains at least $\max(d_i-j,0)$ constant
factors. The product of all coefficient equations to
power $Q-1$ therefore has constant order at least
$(N_0-c_m)(Q-1)$. A surviving monomial modulo all
coefficient $Q$th powers can have constant degree at
most $N_0(Q-1)$. Thus any ideal exponent greater than
$c_m$ fails the complete-intersection Fedder test at
the homogeneous origin for all large $Q=p^e$.
This proves both exact threshold assertions.
\end{proof}

For any fixed tuple in this open, arbitrary lower-degree
perturbations of its defining forms and every target jet
are allowed. The original homogeneous zero-fibre coefficient
system is their full positive initial system. Its regular
sequence and strong $F$-regularity therefore transfer by
the filtration argument in Proposition~\ref{prop:coefficient-freedom}. Consequently
every coefficient map over every finite curvilinear source
is faithfully flat with geometrically strongly $F$-regular
fibres. All fibres are nonempty complete intersections of
the same expected dimension, which supplies faithful
flatness over the regular target coefficient space.

For $N>N_0$, impose the displayed open condition on
the restriction to a designated set of $N_0$ variables.
The positive restricted-variable initial degeneration
gives strong $F$-regularity of every jet of the full
system, allowing arbitrary terms involving the other
variables and arbitrary lower-degree terms. Filling
each extra constant coordinate to exponent $p-1$
also gives the exact ideal-pair exponent
$N-\sum_i\sum_{j=0}^{\min(m,d_i-1)}(d_i-j)$ for the
homogeneous zero-fibre system, bounded below by $N-S$.
When terminality is
inferred from this pair, retain the additional hypothesis
that the full projective complete intersection is smooth,
so its full singular locus lies over the original vertex.

\begin{theorem}[Exact generic discrepancies in every characteristic]
\label{thm:joint-exact}
Let $N\ge N_0$, let $X$ be the affine cone of a geometric generic
tuple, and set $Y_m=J_m(X)$. Write
\[
 c_m=N-\sum_{i=1}^c\sum_{j=0}^{\min(m,d_i-1)}(d_i-j),
 \qquad c_\infty=N-S .
\]
For every $m\ge0$ one has
\[
 \lct(Y_m,I_0)=\lct_o(Y_m,I_0)=\mld(\Sing Y_m;Y_m)=c_m.
\]
Here the log canonical threshold is defined by divisorial
discrepancies. In positive characteristic the global and local
$F$-pure thresholds are also $c_m$. The minimum singular codimension
among all local sources of embedding dimension at most two is
$c_\infty$, attained by a rectangle. These conclusions hold for
very general coefficients over uncountable algebraically closed fields.
\end{theorem}
\begin{proof}
The splitting just proved and \eqref{eq:generic-pos-mld} give
$A(E)\ge c_m\ord_E(I_0)$ in positive characteristic. In
characteristic zero the same bound follows by dense reduction
of the generic pair \cite{Takagi}. Indeed the coefficients
are independent parameters and the splitting holds on a nonempty
open in each prime characteristic, so the union of good closed
points meets every nonempty open of the integral parameter space.

For the reverse inequality we give a witness valid in all
characteristics. Blow up the ambient constant-coordinate ideal,
write $X_0=\tau u$ and divide the equation of index $j$ for $f_i$
by $\tau^{\max(d_i-j,0)}$. At $\tau=0$, set $X_1=y$ and all
higher coordinates to zero. For $j<d_i$ the divided equation is
$[t^j]f_i(u+ty)$, for $j=d_i$ it is $f_i(y)$, and for $j>d_i$
it vanishes. At the disjoint product tuple above set, in block $b$
of equation $i$, one factor of $u+ty$ equal to zero identically,
$b$ other factors equal to $t$ and the remaining $d_i-1-b$ equal
to one. Both $u$ and $y$ are nonzero. The derivatives in the
chosen zero factors of $u$ give the identity matrix on all low
rows, since the corresponding products are $t^b$. For $j\ge d_i$
the derivative in $X_{j-d_i+1}$ is $df_i(y)$, nonzero on the
zero factor of block $d_i-1$. Higher levels do not occur there
on $\tau=0$. This gives triangular pivots for all remaining rows.
For $m=0$ only the rows in $u$ are needed. The radial direction
in $u$ is in the kernel, so taking a projective chart preserves
the ranks.

The divided equations together with $\tau=0$ are thus smooth over
the coefficient space at this point. Their image contains an open,
and on the generic fibre the divided scheme is smooth with a
smooth exceptional divisor there. Since $\tau$ is a nonzerodivisor,
this is the strict transform locally. The resulting divisor has
order one on $I_0$ and log discrepancy
\[
                 N-\sum_i\sum_{j=0}^m\max(d_i-j,0)=c_m
\]
by adjunction. Its centre lies in $V(I_0)=\Sing Y_m$ and contains
$o$ by homogeneous contraction.

Finally the jet formula for minimal log discrepancy
\cite{EinMustataAdjunction,ISh} expresses $c_m$ as the infimum of
the codimensions above this singular locus in ordinary jets of $Y_m$.
These preimages are exactly the singular supports by the Jacobian
criterion. The infimum of the nonnegative integers is attained.
Take $m\ge\max_i(d_i-1)$ and apply Lemma~\ref{lem:quotient} to
obtain the claimed minimum over all sources. Intersect the opens
for the countably many orders for the very general assertion.
\end{proof}
\begin{corollary}[Integral congruence families of complete intersections]
\label{ci:congruence-families}
Let $p$ be any prime and
$N\ge\sum_i d_i^2$. Let $f_i$ be homogeneous degree-$d_i$
forms over $\mathbb Z_{(p)}$ whose reduction belongs to the
joint coefficient open of Theorem~\ref{ci:uniform-open}.
Every ordinary jet of their characteristic-zero complete
intersection has geometrically rational, hence canonical,
singularities. All targets and lower-degree perturbations
over every characteristic-zero field extension are allowed.

The same conclusion holds for $p\equiv1\bmod\operatorname{lcm}(d_1,\ldots,d_c)$ in the explicit congruence family
\[
 f_i=\sum_{a\in B_i}x_a^{d_i}+p g_i,
 \qquad |B_i|=d_i^2,
 \qquad g_i\in\mathbb Z_{(p)}[x_1,\ldots,x_N]_{d_i},
\]
where the $B_i$ are pairwise disjoint. This second family does
not require the special projective complete intersection to
be smooth.
\end{corollary}

\begin{proof}
At each fixed jet order, the first hypothesis gives a strongly
$F$-regular complete-intersection special fibre. In the displayed
congruence family the special fibre is the product of the
corresponding strongly $F$-regular Fermat jets and an affine
space, and has the same properties. The coefficient equations
modulo $p$ form a regular sequence. Hence the full coefficient
model is flat over $\mathbb Z_{(p)}$ and its generic fibre is a
complete intersection. At the homogeneous closed point the special fibre is
$F$-rational. Ma--Schwede \cite[Theorem~3.8 and proof of
Theorem~7.5]{MS} give pseudo-rationality of the total local ring
and rationality of its localization at the generic vertex.
The rational locus is open and the grading contracts to the vertex.
Thus the whole generic fibre is rational. Positive filtered
deformation gives all the stated targets and perturbations.
\end{proof}

\section{Intrinsic transfer and a Tian--Yau coefficient for a quadric--cubic cone}
\label{sec:mixed-degree-tian-yau}

The finite operator of Section~\ref{sec:complete-intersection-transfer}
already treats different equation degrees. We first show that its
nonnilpotency is independent of the homogeneous presentation of the
complete intersection. A cyclic symmetry then identifies one of its
traces with the product of two geometric Frobenius coefficients. This
gives a fixed smooth quadric--cubic intersection at the critical count
of thirteen variables.

\subsection{Changing the homogeneous equations}

Let $f=(f_1,\ldots,f_c)$ be a homogeneous regular sequence of degrees
$d_i\ge2$ over a field of characteristic $p>\max d_i$. Put
\begin{equation}\label{eq:mixed-1}
N=\sum_i d_i^2,\qquad R=\sum_i d_i(d_i-1)/2,
 \qquad Q=p^e,\quad q=Q-1.
\end{equation}
The formulas for the transfer make sense with $Q$ in place
of $p$. Thus
\begin{equation}\label{eq:mixed-2}
\begin{split}
 P_{i,b}(x,y)&=[t^b]f_i(x+ty),\\
 \Psi_f(x,y)&=\prod_i\prod_{b=0}^{d_i-1}P_{i,b}(x,y)^q,\\
 W_Q&=(k[x]/(x_1^Q,\ldots,x_N^Q))_{Rq},\\
 T_f(H)(y)&=[x_1^q\cdots x_N^q]H(x)\Psi_f(x,y)
                       \pmod{(y_1^Q,\ldots,y_N^Q)}.
 \end{split}
\end{equation}
We use ordinary coefficients of powers of $t$, so no divided-factorial
convention enters these definitions.

\begin{proposition}[Presentation invariance of the finite criterion]
\label{mt:presentation-invariance}
Let $I_f=(f_1,\ldots,f_c)$ in $k[x]/(x_1^Q,\ldots,x_N^Q)$ and set
$\overline W_f=(k[x]/(x_1^Q,\ldots,x_N^Q,f_1,\ldots,f_c))_{Rq}$.
The operator $T_f$ kills $(I_f)_{Rq}$ and induces an endomorphism
$\overline T_f$ of $\overline W_f$. It is nonnilpotent if and only
if $\overline T_f$ is nonnilpotent.

Replacing $f_j$ by $f_j+h f_i$, where $i\ne j$ and
$\deg h=d_j-d_i\ge0$, leaves $\overline T_f$ unchanged under
the identical quotient presentation. Rescaling $f_j$ by $a\ne0$
multiplies the operator by $a^{d_jq}$. A linear coordinate change
$M\in\mathrm{GL}_N(k)$ conjugates $T_f$ and multiplies it by
$\det(M)^q$. Consequently nonnilpotency is independent of both
homogeneous generators and linear coordinates.
\end{proposition}

\begin{proof}
The factor $P_{i,0}^q=f_i(x)^q$ shows that $T_f(f_iH)=0$:
$f_i(x)^Q$ belongs to $(x_1^Q,\ldots,x_N^Q)$. Hence the induced
endomorphism exists. If $\overline T_f^a=0$, then $T_f^a(W_Q)$
is contained in $(I_f)_{Rq}$, and $T_f^{a+1}=0$. The converse is
immediate.

Write $H_b(x,y)=[t^b]h(x+ty)$. The changed polar of row $j$ is
\begin{equation}\label{eq:mixed-3}
P'_{j,b}-P_{j,b}=\sum_{a=0}^{d_i}P_{i,a}H_{b-a},
 \qquad P_{i,d_i}=f_i(y),
\end{equation}
where nonexistent coefficients are zero. The unchanged kernel
contains $\prod_{a<d_i}P_{i,a}^{Q-1}$. Any expansion term in the
kernel difference involving a factor $P_{i,a}$ with $a<d_i$
therefore vanishes modulo $(x^Q,y^Q)$: every monomial of
$P_{i,a}$ has positive $x$-degree, so $P_{i,a}^Q\in(x^Q)$.
Every remaining difference term is divisible by $f_i(y)$.
It follows that $(T_{f'}-T_f)(W_Q)\subseteq (I_f)_{Rq}$.
Since the ideal of the equations has not changed, the induced
operators on the quotient agree.

Rescaling follows directly from the $d_j$ factors in row $j$.
For the coordinate assertion, substitution by $M$ preserves the
Frobenius-power ideal and acts on its one-dimensional top degree
by $\det(M)^{Q-1}$. If $\rho_M H(x)=H(Mx)$, coefficient
extraction gives
\begin{equation}\label{eq:mixed-4}
T_{f\circ M}
       =\det(M)^q\rho_M T_f\rho_M^{-1}.
\end{equation}
Finally, two minimal homogeneous generating systems of the same
complete-intersection ideal are related by invertible constant
changes among generators of equal degree and by additions of
lower-degree generators with homogeneous polynomial coefficients.
Gaussian elimination on each degree block expresses these changes
using the operations already checked. This proves the assertion.
\end{proof}

In particular, altering the cubic
by a linear multiple of the quadric cannot turn a nilpotent transfer
into a nonnilpotent one.

\subsection{A trace controlled by a K3 surface and a threefold}

Use coordinates $x=(x_1,\ldots,x_5)$, $y=(y_1,\ldots,y_4)$ and
$z=(z_1,\ldots,z_4)$. Let $q_0(x)$ be quadratic, let
$c_0(x),g(y),h(z)$ be cubic, and let $b(y,z)$ be bilinear. Set
\begin{equation}\label{eq:mixed-5}
F_2=q_0(x)+b(y,z),\qquad
             F_3=c_0(x)+g(y)+h(z).
\end{equation}
Suppose that the projective intersection of these two equations
in $\mathbb P^{12}$ is smooth. Choose $Q=p^e\equiv1\pmod3$,
with $p>3$, and a primitive cube root $\zeta\in\mathbb F_Q$.
The linear automorphism $D(x,y,z)=(x,\zeta y,\zeta^2z)$ fixes
both equations and has determinant one. Define
\begin{equation}\label{eq:mixed-6}
\begin{split}
 h_K(Q)&=[(x_1\cdots x_5)^q](q_0c_0)^q,\\
 h_T(Q)&=[(y_1\cdots y_4z_1\cdots z_4)^q](bgh)^q.
 \end{split}
\end{equation}

\begin{theorem}[Geometric trace certificate]
\label{mt:tian-yau-transfer}
For the complete transfer of $(F_2,F_3)$,
\begin{equation}\label{eq:mixed-7}
\operatorname{Tr}(DT_f)=h_K(Q)h_T(Q).
\end{equation}
If this product is nonzero, every ordinary jet of the affine
intersection is geometrically strongly $F$-regular and integral,
and is a complete intersection of dimension $11(m+1)$.
The conclusion includes every target and arbitrary lower-degree
perturbations, with coefficients in every finite curvilinear source.

When the varieties
\begin{equation}\label{eq:mixed-8}
K=V(q_0,c_0)\subset\mathbb P^4,
 \qquad T=V(g,h,b)\subset\mathbb P^3\times\mathbb P^3
\end{equation}
are smooth, $K$ is a K3 surface and $T$ is a Tian--Yau
Calabi--Yau threefold. The two coefficients in \eqref{eq:mixed-6} are their
Frobenius actions on $H^2(K,\mathcal O_K)$ and
$H^3(T,\mathcal O_T)$, in the Koszul--Cech generators.
Thus nonvanishing only requires the respective top
structure-sheaf cohomology actions to be nonzero.
\end{theorem}

\begin{proof}
Equation \eqref{eq:mixed-4} shows that $D$ commutes with $T_f$. The same
diagonal coefficient extraction as in \eqref{eq:quad-6} expresses the trace
as the top coefficient of the five polars evaluated on $(v,Dv)$.
The two quadratic polars are
\begin{equation}\label{eq:mixed-9}
q_0+b,\qquad 2q_0-b,
\end{equation}
and the three cubic polars are
\begin{equation}\label{eq:mixed-10}
c_0+g+h,\quad 3(c_0+\zeta g+\zeta^2h),\quad
                         3(c_0+\zeta^2g+\zeta h).
\end{equation}
The two coefficient matrices are invertible over $\mathbb F_Q$.
In a truncated polynomial algebra the product of a full set of
linear coordinates to exponent $Q-1$ transforms by the
$(Q-1)$st power of the determinant. That scalar is one here.
Substituting $q_0,b,c_0,g,h$, whose $Q$th powers vanish in the
original coordinate quotient, makes the kernel in the trace
equal to $(q_0bc_0gh)^q$. The disjoint $x$ and $(y,z)$
variables give \eqref{eq:mixed-7}.

A commuting product $DT_f$ would be nilpotent if $T_f$ were
nilpotent. Its nonzero trace therefore proves nonnilpotency of
$T_f$. The proof of Theorem~\ref{ci:uniform-open}, with $Q$
in place of $p$, gives all the stated jet conclusions. Its
height certificate and regularizer use the complete coefficient
equations; the smooth-projectivization hypothesis in the
present statement supplies the required regular localization.
Filtered lifting supplies targets and lower-degree terms.

Adjunction gives trivial canonical bundle for both varieties
in \eqref{eq:mixed-8}. The Koszul resolution gives one-dimensional top
structure-sheaf cohomology and no intermediate $H^i(\mathcal O)$.
For $T$ one may equivalently view $b=0$ as an anticanonical
divisor in the product of the two smooth cubic surfaces.
The top Cech classes have denominators $x_1\cdots x_5$ and
$y_1\cdots y_4z_1\cdots z_4$, respectively. Raising those
classes to the $Q$th power and using the Koszul connecting
maps gives precisely \eqref{eq:mixed-6}. This is nonvanishing of the
top Hasse--Witt action, also called $1$-ordinarity; no assertion
of full crystalline ordinarity of a threefold is required.
The name Tian--Yau complete intersection and the special
member used below agree with \cite{SommervollTianYau}.
\end{proof}

\subsection{A fixed critical example}

\begin{theorem}[A smooth thirteen-variable example at the sharp count]
\label{mt:fixed-example}
Over a characteristic-zero field, let $X\subset\mathbb A^{13}$ be
defined by
\begin{equation}\label{eq:mixed-11}
\begin{split}
 F_2&=\sum_{i=1}^5x_i^2+\sum_{j=1}^4y_jz_j,\\
 F_3&=\sum_{i=1}^5x_i^3+\sum_{j=1}^4(y_j^3+z_j^3).
 \end{split}
\end{equation}
Its projectivization is smooth. Every ordinary jet of $X$ has
geometrically rational, hence canonical, singularities. For
every finite local source $A$ of geometric embedding dimension
at most two, $J_A(X)$ is geometrically integral and is a complete
intersection of dimension $11\dim A$.

For every such $A$, the complete coefficient morphism for
$(F_2,F_3)$ is faithfully flat with geometrically integral
complete-intersection fibres of that dimension. All these
integrality assertions allow arbitrary source-valued terms
of degree less than the respective equation degrees and
arbitrary nilpotent top-degree coefficients. Rationality holds
for all those fibres when the source has embedding dimension
at most one.

In characteristic $31$, every ordinary jet of \eqref{eq:mixed-11} is
geometrically strongly $F$-regular. The characteristic-zero
conclusions hold for every homogeneous tuple of degrees $(2,3)$
over $\mathbb Z_{(31)}$ congruent to \eqref{eq:mixed-11} modulo $31$, and after extension of its
generic field.
\end{theorem}

\begin{proof}
We first check smoothness in characteristic zero and every
characteristic $p>24$. The quadratic form is nondegenerate.
A singular projective point would satisfy
$dF_3=\lambda\,dF_2$. The case $\lambda=0$ forces every
coordinate to vanish. Otherwise every nonzero $x_i$ equals
$2\lambda/3$. For a pair $(y_j,z_j)$, either both vanish or
the derivative equations give $y_jz_j=\lambda^2/9$.
Consequently
\begin{equation}\label{eq:mixed-12}
F_2=\lambda^2(4a+b)/9,
 \qquad 0\le a\le5,\quad0\le b\le4,\quad a+b>0.
\end{equation}
The integer $4a+b$ lies between one and twenty-four, so it
cannot vanish in the stated characteristics. This proves
smoothness and, by connectedness, geometric integrality of
the projective complete intersection.

The closed K3 is smooth for $p>5$ by the same derivative
argument with only the $x$ variables. The special Tian--Yau
threefold
\begin{equation}\label{eq:mixed-13}
\sum y_j^3=\sum z_j^3=\sum y_jz_j=0
                      \quad\text{in }\mathbb P^3\times\mathbb P^3
\end{equation}
is smooth for $p>3$. Indeed, a dependent differential of its
bilinear equation on the product of cubic surfaces gives
$z_j=3\alpha y_j^2$ and $y_j=3\beta z_j^2$, with
$\alpha\beta\ne0$. All nonzero $y_j^3$ are then equal.
Their sum cannot vanish because the nonempty support has at
most four elements. In characteristic zero this is the
special Tian--Yau threefold of \cite{SommervollTianYau}; its
Hodge numbers are $(h^{1,1},h^{2,1})=(14,23)$. Indeed it is an
ample smooth divisor in the product of two cubic surfaces.
Lefschetz gives $h^{1,1}=7+7=14$, while the tangent and normal
sequences give Euler number $-18$, and hence $h^{2,1}=23$.

At $p=31$, put $q=30$. The two finite coefficients are
\begin{equation}\label{eq:mixed-14}
\begin{split}
 h_K(31)&=(30!)^2
       \sum_{\substack{0\le j_i\le5\\\sum_{i=1}^5j_i=15}}
       \prod_{i=1}^5\frac1{(15-3j_i)!(2j_i)!}=21,\\
 h_T(31)&=(30!)^3
       \sum_{\substack{a_1,\ldots,a_4\ge0\\\sum a_j=10}}
       \prod_{j=1}^4\frac1{(3a_j)!(10-a_j)!^2}=29
                                  \qquad\text{in }\mathbb F_{31}.
 \end{split}
\end{equation}
For the first sum take the coefficient of $t^{15}$ in
$\bigl(\sum_{j=0}^5 t^j/((15-3j)!(2j)!)\bigr)^5$ and multiply
by $(30!)^2$. For the second take the coefficient of $t^{10}$ in
$\bigl(\sum_{a=0}^{10}t^a/((3a)!(10-a)!^2)\bigr)^4$ and multiply
by $(30!)^3$. With $\zeta=5$
in $\mathbb F_{31}$, \eqref{eq:mixed-7} is therefore $21\cdot29=20\ne0$.
Theorem~\ref{mt:tian-yau-transfer} proves the entire ordinary
tower in that characteristic.

At each fixed ordinary order, the original integral coefficient
equations are flat over $\mathbb Z_{(31)}$: their reductions
form the regular sequence just proved. The one-good-reduction
argument of Corollary~\ref{ci:congruence-families} gives
rational singularities of the characteristic-zero fibre.
It applies at every order with this same prime and also to
all the displayed congruence lifts.

For characteristic zero, Musta\c{t}\u{a}'s ordinary-jet
criterion now makes every twice iterated ordinary jet integral.
Lemma~\ref{lem:quotient} then gives every
finite local source of embedding dimension at most two,
including nongraded and non-Gorenstein sources, with arbitrary
length. Products cover finite nonlocal sources with the same
bound on their geometric local factors. Positive filtered
lifting of the full regular coefficient sequence gives every
target and source-valued lower-degree terms. For nilpotent
top-degree coefficients use the complete multiplication-table
filtration of Proposition~\ref{prop:coefficient-freedom}; its
homogeneous initial system is the residual coefficient
system already established. The same argument preserves
rationality for curvilinear sources. The fibres have the
same expected dimension and are nonempty, so miracle
flatness over the affine target gives faithful flatness.
\end{proof}

Corollary~\ref{ep:quadric-cubic-terminal} below strengthens this conclusion
to factorial normality at embedding dimension two and factorial
terminality of every ordinary jet of \eqref{eq:mixed-11}, with exact discrepancies.
\section{Exact discrepancies and terminality from a single good reduction}
\label{sec:eleventh-single-prime}

The transfer splits a specified power of the ideal of the original constant
coordinates. Sato--Takagi's arithmetic deformation theorem applies
to this ideal pair at a single prime. For the thirteen-variable
quadric--cubic intersection the resulting discrepancies are $8,5,4$
at orders zero, one and all higher orders, respectively.

\subsection{Arithmetic deformation of the complete ideal pair}

\begin{lemma}\label{ep:single-prime-pair}
Let $\mathcal R$ be a finitely generated positively graded flat
$\mathbb Z_{(p)}$-algebra with $\mathcal R_0=\mathbb Z_{(p)}$,
and let $\mathfrak a$ be a homogeneous ideal whose image in
$R_p=\mathcal R/p\mathcal R$ is nonzero. Suppose that $R_p$ is
geometrically normal and integral, that $\mathcal R$ is a local
complete intersection near its homogeneous closed point, and
that $(\operatorname{Spec}R_p,\mathfrak a_p^\lambda)$ is sharply
$F$-pure there, for a positive rational $\lambda$. Then
\begin{equation}\label{eq:deform-1}
(\operatorname{Spec}\mathcal R_{\mathbb Q},
                         \mathfrak a_{\mathbb Q}^{\lambda})
                  \quad\text{is geometrically log canonical.}
\end{equation}
\end{lemma}

\begin{proof}
Normality lifts from the normal Cartier divisor defined by $p$,
after restricting to a neighbourhood of the homogeneous closed
point. Flatness makes $p$ a nonzerodivisor. The local
complete-intersection hypothesis makes the total space
Gorenstein there, so its canonical class is Cartier. The total
space is excellent and has a dualizing complex because it is
essentially of finite type over $\mathbb Z$. Its residue field
is $\mathbb F_p$, which is $F$-finite.

Apply \cite[Corollary~3.10]{SatoTakagiArithmetic} to the total
space, with divisor $D=0$, ideal $\mathfrak a$, exponent
$\lambda$, and the section defined by all positive-degree
elements. Every hypothesis concerns the actual total space or
the specified normal special fibre. The conclusion is log
canonicity at the homogeneous origin of the generic fibre.
For comparison, the same result is Corollary~3.9 in the second
arXiv version of that paper.

Over a characteristic-zero field the log-canonical locus of a
fixed ideal pair on a normal $\mathbb Q$-Gorenstein variety is
open, as follows from a log resolution. The positive grading
contracts every geometric point to the origin and preserves
both the variety and the ideal. Any invariant open containing
the origin therefore contains every point. This globalizes
the local conclusion. The discrepancy criterion is preserved
by characteristic-zero field extension, proving the geometric
assertion.
\end{proof}

\subsection{A coefficient certificate constructs a divisor attaining the bound}

Let $f_1,\ldots,f_c$ be homogeneous forms of degrees $d_i\ge2$
over $\mathbb Z_{(p)}$, in $N$ variables. At order $m$, write
\begin{equation}\label{eq:deform-2}
G_{i,j}=[t^j]f_i\left(\sum_{a=0}^m X_a t^a\right),
 \quad 0\le j\le m,\qquad
 I_0=(X_{1,0},\ldots,X_{N,0}),
\end{equation}
and put
\begin{equation}\label{eq:deform-3}
w_{i,j}=\max(d_i-j,0),\qquad
 s_m=\sum_i\sum_{j=0}^m w_{i,j},\qquad c_m=N-s_m.
\end{equation}
Every $G_{i,j}$ has $I_0$-order at least $w_{i,j}$. Its
part of that constant-coordinate degree is denoted $L_{i,j}$.

\begin{proposition}\label{ep:certificate-divisor}
Assume $c_m>0$. Suppose the special fibre of the complete
coefficient system is a geometrically normal integral complete
intersection of the expected dimension, and that for some
$Q=p^e$ there is a monomial $K_m$ in the actual coefficient
variables such that
\begin{equation}\label{eq:deform-4}
\deg_{X_0}K_m=c_m(Q-1),\qquad
 K_m\prod_{i,j}\overline G_{i,j}^{\,Q-1}
                    \notin(X_{a,b}^{Q}:a,b).
\end{equation}
Suppose also that the characteristic-zero projective complete
intersection defined by the $f_i$ is smooth. Then, for
$Y_m=J_m(V(f_1,\ldots,f_c))_{\mathbb Q}$,
\begin{equation}\label{eq:deform-5}
\operatorname{lct}(Y_m;I_0)
 =\operatorname{lct}_{o}(Y_m;I_0)
 =\operatorname{mld}(\operatorname{Sing}Y_m;Y_m)=c_m.
\end{equation}
Here the minimal log discrepancy is taken over the entire
singular support. In addition, there is a divisorial valuation
$E$ satisfying
\begin{equation}\label{eq:deform-6}
\operatorname{ord}_E(I_0)=1,
             \qquad A_{Y_m}(E)=c_m.
\end{equation}
\end{proposition}

\begin{proof}
The regular sequence modulo $p$ lifts at the homogeneous
closed point. Thus the actual coefficient model is flat and
a local complete intersection there. The coefficient in
\eqref{eq:deform-4}, completed to the top monomial as in
Lemma~\ref{lem:height-certificate}, gives a global splitting
of $(Y_{m,p},I_0^{c_m})$. Lemma~\ref{ep:single-prime-pair}
therefore proves that $(Y_m,I_0^{c_m})$ is geometrically log
canonical. The generic fibre is normal, by the same normality argument. The smooth projective leading intersection has only
its vertex as a singularity on the affine cone. Consequently
Equation~\eqref{eq:sing-support} gives
$\operatorname{Sing}Y_m=V(I_0)$ as reduced closed subsets.
The log-canonical pair supplies all lower bounds in \eqref{eq:deform-5}.

The same monomial constructs the required exceptional divisor.
Any monomial of the product in \eqref{eq:deform-4} has constant-coordinate
degree at least
\[
     (c_m+s_m)(Q-1)=N(Q-1).
\]
A monomial surviving modulo all $Q$th powers has constant
degree at most $N(Q-1)$. Equality therefore holds, and every
surviving term comes from the lowest constant-coordinate part
of every factor. In particular
\begin{equation}\label{eq:deform-7}
K_m\prod_{i,j}\overline L_{i,j}^{\,Q-1}
                    \notin(X_{a,b}^{Q}:a,b).
\end{equation}
The ambient Cartier lemma works unchanged with $Q$ in place
of $p$. It shows that the complete system
$\overline L_{i,j}$ is a regular sequence, that its zero
scheme is reduced, and that $K_m$ avoids every minimal prime.
Since $\deg_{X_0}K_m>0$, every component has a nonempty open
where $X_0\ne0$. A reduced scheme of finite type over the
perfect field $\overline{\mathbb F}_p$ is generically smooth.
We can therefore choose a smooth geometric point of this
initial system with a nonzero constant coordinate.

Blow up the constant-coordinate subspace of the smooth
ambient coefficient affine space, and on a chart write
$X_0=\tau u$ with one coordinate of $u$ equal to one.
Divide each $G_{i,j}$ by $\tau^{w_{i,j}}$. At $\tau=0$
the equations are exactly $L_{i,j}(u,X_1,\ldots,X_m)$.
These forms are homogeneous in $u$, with respective degrees
$w_{i,j}$. The radial vector lies in the kernel of their
Jacobian at a zero, so passing to the indicated projective
chart preserves its full row rank. At the chosen special
point the divided equations, together with $\tau$, have
independent differentials. The Jacobian criterion makes this
exceptional incidence smooth over the base near that point.
Its open image contains the closed point of the discrete
valuation base and hence also the generic point. If the chosen
smooth point is defined over a finite residue-field extension,
first make the corresponding finite unramified extension of
the discrete valuation base. This supplies a characteristic-zero
point with the same rank properties.

At that generic-fibre point the divided system is smooth,
and $\tau$ cuts a smooth divisor. Thus $\tau$ is a
nonzerodivisor and saturation by $\tau$ adds no equation
locally. This is the strict transform of $Y_m$. A prime
exceptional divisor through this point gives a divisorial
valuation of the original integral variety. Ambient blowup
discrepancy and complete-intersection adjunction give
\[
       \operatorname{ord}_E(I_0)=1,\qquad
       A_{Y_m}(E)=N-\sum_{i,j}w_{i,j}=c_m.
\]
The closed centre is in $V(I_0)$. The ordinary scalar action
on every coefficient variable preserves the blowup, its
strict transform and each exceptional component, because the
acting group is connected. It contracts the centre to $o$.
The same divisor therefore supplies the upper threshold bound
at $o$, as well as the global and singular-support upper
bounds. This proves \eqref{eq:deform-5}--\eqref{eq:deform-6}.
\end{proof}

\subsection{One finite operator controls terminal congruence families}

\begin{theorem}\label{ep:terminal-congruence}
Let $d_i\ge2$, let $p$ be any prime, let $N\ge\sum_i d_i^2$,
and let a homogeneous
tuple $f$ over $\mathbb Z_{(p)}$ have a reduction in the
complete transfer open of Theorem~\ref{ci:uniform-open},
using the same formula also for $Q=p^e$ as in \eqref{eq:mixed-2}. For $N>\sum_i d_i^2$
it suffices that a designated restriction belongs to that open.
Assume that the full characteristic-zero projective intersection
is smooth. Set
\begin{equation}\label{eq:deform-8}
C=N-\sum_i\frac{d_i(d_i+1)}2.
\end{equation}
Then every ordinary jet has the exact thresholds and minimal
log discrepancy \eqref{eq:deform-5}. If $C\ge2$, every ordinary jet is
geometrically terminal, and every finite local source of
embedding dimension at most two has a geometrically normal
integral complete-intersection coefficient scheme. More
precisely,
\begin{equation}\label{eq:deform-9}
\operatorname{codim}\operatorname{Sing}J_A(V(f))\ge C
                 \qquad(\operatorname{edim}A\le2),
\end{equation}
and the minimum over all such sources is exactly $C$.

Every geometric target and every source-valued lower-degree
perturbation is allowed in the terminal conclusions for
curvilinear sources and the normal conclusions for sources
of embedding dimension at most two. Arbitrary nilpotent
top-degree coefficients are allowed. These coefficient maps
are faithfully flat. If $N-c\ge4$, all these normal coefficient
fibres are geometrically factorial. No singular terminal fibre
in this factorial range admits a projective crepant resolution.
\end{theorem}

\begin{proof}
The complete transfer supplies \eqref{eq:deform-4} at every order,
using the same nonnilpotent finite operator and the same prime.
Its monomial has exactly the constant-coordinate degree shown
there; omitted polars at short orders give the stated value of
$c_m$. Extra original variables contribute their exponent
$Q-1$ constant factors. The special fibres are geometrically
strongly $F$-regular integral complete intersections. Thus
Proposition~\ref{ep:certificate-divisor} applies at every order.

Every exceptional divisor centred in the singular locus has
log discrepancy at least $c_m\ge C$. Every exceptional
divisor centred generically in the smooth locus has log
discrepancy at least two. Consequently $C\ge2$ gives
terminality. Lemma~\ref{lem:quotient} then gives normal
integral coefficient schemes for every finite source of
embedding dimension at most two, including nongraded and
non-Gorenstein sources.

For the quantitative statement, the jet formula for minimal
log discrepancy applied to $Y_m$ and its singular support
expresses $c_m$ as the infimum of the singular codimensions
in all $J_b(Y_m)$. These are rectangular-source schemes for
$V(f)$. Thus every rectangular source has singular codimension
at least $C$, and the closed-centre source-quotient and
associated-graded inequalities transfer that bound to every
source of embedding dimension at most two. Choose
$m\ge\max_i(d_i-1)$, so $c_m=C$. The infimum is over
integers and equals the finite integer $C$; hence one of
these rectangular sources attains it. This proves exactness
of the uniform bound.

The complete coefficient equations for an arbitrary target,
source-valued lower terms and nilpotent leading perturbations
have the homogeneous coefficient system as their
full positive initial regular sequence. The source filtration
and positive degeneration theorems therefore give all the
normal and terminal assertions with these freedoms. Expected
dimensions and nonemptiness give faithful flatness. The
class-group comparison in Proposition~\ref{prop:factorial} gives geometric factoriality
when the smooth projective leading intersection has affine
dimension at least four. Finally a crepant resolution of a
terminal variety would have to be small; a projective small
resolution of a factorial affine variety is impossible by
the divisor argument following Proposition~\ref{prop:factorial}.
\end{proof}

\begin{corollary}\label{ep:quadric-cubic-terminal}
For the fixed thirteen-variable tuple \eqref{eq:mixed-11}, and for every
homogeneous $\mathbb Z_{(31)}$-tuple congruent to it modulo
$31$, all characteristic-zero ordinary jets are geometrically
factorial and terminal. With $I_0$ the vertex-fibre ideal,
\begin{equation}\label{eq:deform-10}
\operatorname{lct}(Y_m;I_0)
 =\operatorname{lct}_o(Y_m;I_0)
 =\operatorname{mld}(\operatorname{Sing}Y_m;Y_m)
 =\begin{cases}
 8,&m=0,\\
 5,&m=1,\\
 4,&m\ge2.
 \end{cases}
\end{equation}
Every finite source $A$ of geometric embedding dimension at
most two gives geometrically factorial normal integral
complete-intersection fibres of dimension $11\dim A$.
For local sources their singular codimension is at least
four, and four is attained by some finite rectangular source.
All target and coefficient freedoms in
Theorem~\ref{ep:terminal-congruence} remain available.
\end{corollary}

\begin{proof}
The two Hasse coefficients at $31$ are $21$ and $29$,
and the twisted trace is $20$. Their nonvanishing supplies
the complete transfer certificate. The special projective
intersection is smooth, and properness of the projective
singular locus gives smoothness for every characteristic-zero
congruence lift. Here $N-c=11$ and
$C=13-(3+6)=4$. Formula \eqref{eq:deform-3} gives the three values in \eqref{eq:deform-10}.
\end{proof}

\section{An explicit bound for every smooth intersection of quadrics}
\label{sec:eleventh-all-quadrics}

Orthogonal sections let us dispense with all restrictions on the
moduli of the quadratic intersection. Fano sections work in arbitrary
codimension. For three equations we improve the bound using K3 sections.

\subsection{Common orthogonal sections for a quadratic tuple}

Let $V$ have dimension $N$ over a field of characteristic zero.  Let
$q_i(v)=v^{\mathsf T}Q_i v$, $1\le i\le c$, and suppose that
$S=V(q_1,\ldots,q_c)\subset\mathbb P(V)$ is a smooth complete
intersection.  Write $B_i(v,w)=v^{\mathsf T}Q_iw$ and
$U^\perp=\{w:B_i(U,w)=0\text{ for every }i\}$.

\begin{proposition}\label{eq:orthogonal-sections}
Let $k\ge2c$ and $N\ge(c+1)k$.  For a general $k$-dimensional
subspace $U\subset V$, the following assertions hold:
\begin{equation}\label{eq:orthogonal-1}
\dim U^\perp=N-ck,\qquad U\cap U^\perp=0,
\end{equation}
and the restrictions of the quadratic tuple to $U$, to $U^\perp$,
and to $U\oplus U^\perp$ all have smooth projective complete
intersections. For a general $k$-plane $U'$ in $U^\perp$ the same holds on $U\oplus U'$. Consequently, if $b\ge2$ and
\begin{equation}\label{eq:orthogonal-2}
N\ge k\bigl(c(b-1)+1\bigr),
\end{equation}
there are $b$ mutually orthogonal, linearly independent $k$-dimensional
subspaces whose restricted projective complete intersections are smooth.
\end{proposition}

\begin{proof}
Every nonzero $Q_\lambda=\sum_i\lambda_iQ_i$ has corank at most
$c-1$.  A kernel of dimension at least $c$ would contain a nonzero
common zero of the remaining $c-1$ homogeneous equations, which would
be a singular point of $S$.  Thus the projective incidence of pairs
$([\lambda],[w])$ with $Q_\lambda w=0$ has dimension at most
$2c-3$.  Its image
\begin{equation}\label{eq:orthogonal-3}
D=\{[w]:\operatorname{rank}(Q_1w,\ldots,Q_cw)<c\}
\end{equation}
has the same upper bound.  For $c=1$ this locus is empty.  At every
projective point the displayed rank is at least one, since a common
radical vector is a singular base point.

For a general $U$, the map $U^{\oplus c}\to V^*$ which sends
$(u_i)$ to $\sum_iQ_i u_i$ is injective.  Indeed, after choosing $j$
basis vectors whose $cj$ images are independent, the bad choices for
the next vector lie in the union, over $[\lambda]\in\mathbb P^{c-1}$,
of the inverse images of their span under $Q_\lambda$.  This union
has dimension at most
\begin{equation}\label{eq:orthogonal-4}
cj+2c-2.
\end{equation}
For $j\le k-1$ this is at most $ck+c-2<N$, proving the claim by
induction and openness.  It proves the dimension assertion in \eqref{eq:orthogonal-1}.

For a fixed $[w]\in D$ of rank $\rho\ge1$, the condition
$w\in U^\perp$ has codimension $k\rho\ge k>2c-3$ on
$\operatorname{Gr}(k,V)$.  The incidence over the projective locus
$D$ therefore has proper closed image.  A general $U$ satisfies
$\mathbb P(U^\perp)\cap D=\varnothing$.  Bertini independently gives
smoothness of $S\cap\mathbb P(U)$.  This also proves
$U\cap U^\perp=0$, since a nonzero vector in that intersection would
have all its restricted quadratic derivatives zero.  These are
simultaneous nonempty open conditions.

We give the remaining incidence argument explicitly.  Work on the
resulting Grassmannian open and use a frame $v_1,\ldots,v_k$ for $U$.
Write $u=\sum_a a_a v_a$ and $W=U^\perp$.  The nonzero cone of the
universal restriction to $U\oplus W$ has equations
\begin{equation}\label{eq:orthogonal-5}
B_i(v_a,w)=0\quad(1\le i\le c,\ 1\le a\le k),\qquad
 q_i(u)+q_i(w)=0\quad(1\le i\le c).
\end{equation}
The first $ck$ rows are independent in the $w$ variables.  Suppose
there is a Jacobian relation with coefficients $\mu_{ia}$ and
$\lambda_i$.  If $u,w\ne0$, change the frame so that $u=v_1$.
Derivatives in $v_a$, $a>1$, give $Q_{\mu_a}w=0$, so $\mu_a=0$
because $w\notin D$.  The remaining derivatives give
\begin{equation}\label{eq:orthogonal-6}
2Q_\lambda u+Q_{\mu_1}w=0,
 \qquad 2Q_\lambda w+Q_{\mu_1}u=0.
\end{equation}
Both $u+w$ and $u-w$ are nonzero common zeros of the original
quadrics.  Adding and subtracting \eqref{eq:orthogonal-6}, and using smoothness at
these two points, gives $2\lambda+\mu_1=2\lambda-\mu_1=0$.
Thus every coefficient is zero.  If $u=0$, the same conclusion
first follows for $\mu_a$ from $w\notin D$, and then for $\lambda$
from smoothness at $w$.  If $w=0$, smoothness at $u$ first gives
$\lambda=0$, and injectivity of $U^{\oplus c}\to V^*$ gives all
$\mu_a=0$.  The total space is therefore smooth.

The restricted equations form a regular sequence on every
$U\oplus W$: giving the $U$ coordinates greater weight gives their
regular restricted tuple as initial forms.  Their projective family
is consequently flat of the expected dimension.  Characteristic-zero
generic smoothness and properness now give a nonempty open with
smooth fibres.  At a point in $\mathbb P(W)$ all $U$ derivatives
vanish, so smoothness of the fibre implies smoothness of its
restriction to $W$ as well.  To cut $W$ to a general $k$-plane $U'$, apply Bertini successively
to hyperplanes using the $W$ coordinates. Off $\mathbb P(U)$ the
system has no base point. On $\mathbb P(U)$ the quadratic Jacobian
has full rank in the $U$ directions and the new linear constraints
are independent in $W$. This proves the first assertion.

For \eqref{eq:orthogonal-2}, choose $U_1$ and replace $V$ by $U_1^\perp$.  Repeat
$b-1$ times.  At the last such step the available dimension is at
least $(c+1)k$, so the preceding assertion applies throughout.
The final common orthogonal space has dimension at least $k$;
choose a general $k$-plane in it using Bertini.  The sum is direct:
a relation among these mutually orthogonal spaces places each
component in the common radical of its restricted tuple, which
is zero by smoothness.  For even $b$ we may require smoothness on each sum
$U_{2j-1}\oplus U_{2j}$ by imposing the extra nonempty open
condition at each even step. This completes the construction.
\end{proof}

\subsection{Fano sections and the entire finite-source system}

For $c,r\ge1$ put
\begin{equation}\label{eq:orthogonal-7}
B_{c,r}=(2c+1)\bigl(c2^r-c+1\bigr),\qquad
 C_{c,r,N}=N-3c\,2^{r-1}.
\end{equation}

\begin{theorem}\label{eq:all-smooth-quadrics}
Let $N\ge B_{c,r}$ and let $\mathbf q=(q_1,\ldots,q_c)$ be any
quadratic tuple whose projective zero scheme is a smooth complete
intersection in characteristic zero.  Then every coefficient fibre
over every finite source algebra of geometric embedding dimension at
most $r$ is a geometrically factorial terminal integral complete
intersection.  Every coefficient fibre over every finite source of
geometric embedding dimension at most $r+1$ is a geometrically
factorial normal integral complete intersection.  Their dimension is
\begin{equation}\label{eq:orthogonal-8}
(N-c)\ell(A),
\end{equation}
and their coefficient morphisms are faithfully flat.  For local
sources in the latter range the singular locus has codimension at
least $C_{c,r,N}$ whenever it is nonempty.

These conclusions include every target and all tuples
$F_i\in A[x_1,\ldots,x_N]$ of degree at most two with residual
degree-two tuple $\mathbf q$ at every geometric local factor.
They therefore allow all source-valued lower terms and all nilpotent
quadratic coefficients.  Singular terminal fibres have no projective
crepant resolution.

The proof also supplies an arithmetic model with a Zariski dense
set of good reductions at which all the coefficient fibres through
source embedding dimension $r$ are geometrically strongly
$F$-regular.  A good reduction works simultaneously for all source
lengths, multiplication laws, and targets.
\end{theorem}

\begin{proof}
Apply Proposition~\ref{eq:orthogonal-sections} with $k=2c+1$
and $b=2^r$.  The restriction to the selected $b k$ variables is
the sum of $b$ quadratic tuples in independent variable groups.
Each closed projective complete intersection $S_a$ is smooth of
dimension $c$, with
\begin{equation}\label{eq:orthogonal-9}
-K_{S_a}=\mathcal O_{S_a}(1).
\end{equation}
Thus it is Fano.  Its affine cone is normal and Gorenstein; blowing
up its vertex gives the total space of $\mathcal O_{S_a}(-1)$,
with exceptional log discrepancy $k-2c=1$.  In particular the cone
is klt.  Schwede--Smith's log Fano theorem and its section-ring
criterion give geometrically strongly $F$-regular reductions of
these cones on a dense arithmetic set
\cite[Theorem~5.1 and Proposition~5.3]{SchwedeSmithFano}.
The finite collection may be treated simultaneously by applying
the same theorem to $\prod_a S_a$, and then using its projections
and the section-ring criterion.  Discard characteristic two and
bad reductions of the identities and smoothness conditions.

At any one of these good reductions, the first assertion of
Theorem~\ref{qci:vector-transfer} applies to every pair of closed
groups, since $k>2c$.  It gives geometric strong $F$-regularity
for all ordinary jet orders of their sum.  Group the resulting
pairs into pairs and apply the same full coefficient-algebra
transfer at every subsequent source direction.  After $r$ steps,
every rectangular $r$-source coefficient system of the sum is a
strongly $F$-regular integral complete intersection.  No smoothness
assumption on the intermediate sums is needed for this assertion
of the transfer theorem.

The lower-set deletion and multiplication-table degeneration used
in Theorem~\ref{qci:diagonal-positive} give every finite local
source of embedding dimension at most $r$.  Give the selected
original variables greater positive weight than the complementary
variables.  The complete initial coefficient system is the selected
sum, with the complementary coefficient variables free, so the
restriction transports this conclusion to the original tuple.
The choice of subspaces and of a good reduction is independent
of the source.  Reduction to characteristic zero gives rational
singularities for every fixed coefficient scheme, by dense $F$-rational type \cite{Hara,MehtaSrinivas}. Spreading any particular finite collection of source
coefficients along with the quadratic tuple preserves this argument.

We record the additional constant-coordinate certificate; its degree
is essential for terminality.  At the first transfer step let
$Q=p^e$, $q=Q-1$, and use the notation of \eqref{eq:quad-2}--\eqref{eq:quad-5}, with two
closed groups of $k=2c+1$ variables and $B=K$.  Each term of the
multiplier $U$ has degree $q$ in each closed group, hence total
degree $2q$.  The stable-image vector $H$ has degree $cq$.
Both $H(X_0)$ and $U(X_0)$ use only original constants.  Retain
their product in the iterated nonzero coefficient expression and
delete all the other auxiliary multipliers.  Some monomial of
$H(X_0)U(X_0)$ consequently supplies
\begin{equation}\label{eq:orthogonal-10}
K\Delta_A^q\notin(X^Q),\qquad \deg K=(c+2)q.
\end{equation}
For order zero the auxiliary next level may be removed by taking
one of its coefficients, as in Proposition~\ref{prop:pair-splitting}.
At subsequent steps use the product of the two pure-constant
certificates in place of the regularizer in \eqref{eq:quad-3}.  The same
group-homogeneity and Fourier calculation gives a nonzero trace.
Retaining this product in the full coefficient expression doubles
its constant degree, exactly as in Proposition~\ref{qci:pair}.
Thus the selected $k2^r$ variables have a pure-constant certificate
of degree
\begin{equation}\label{eq:orthogonal-11}
(c+2)2^{r-1}(Q-1).
\end{equation}
Lower-set deletion and the source degeneration preserve original
constants.  Filling every unused original constant to exponent
$Q-1$ changes \eqref{eq:orthogonal-11} to $C_{c,r,N}(Q-1)$, because
\begin{equation}\label{eq:orthogonal-12}
(c+2)2^{r-1}+N-(2c+1)2^r=N-3c2^{r-1}.
\end{equation}
The complementary monomial Cartier map therefore proves global
sharp $F$-purity of the pair with that exponent of the
original-constant ideal.  Dense reduction for ideal pairs gives
its log canonicity in characteristic zero, as in
Proposition~\ref{qci:pair}.

The original cone is smooth away from its vertex, so its full
coefficient singular support is the zero set of the original
constants, by \eqref{eq:sing-support}.  The resulting
log-discrepancy bound is $C_{c,r,N}\ge3$.  It proves terminality
through source dimension $r$.  The normal-source comparison
Lemma~\ref{lem:quotient}, the ordinary jet criterion, and
the same closed-centre codimension argument used in
Theorem~\ref{thm:blocks} give normality and the
singular-codimension bound through source dimension $r+1$.

The complete residual-leading-form filtration of
Proposition~\ref{prop:coefficient-freedom} handles the stated source-valued
coefficients and every target.  Its regular initial sequences
transport geometric integrality and normality.  Applying this
normality to every ordinary jet gives terminality of the perturbed
$r$-source fibres.  Proposition~\ref{prop:factorial}
gives geometric factoriality, since the original affine dimension
$N-c$ is at least four.  Products handle nonlocal sources.  All
fibres are nonempty of the expected dimension, so miracle flatness
gives faithful flatness.  Finally the relatively ample divisor
argument excludes a projective crepant resolution of a singular
fibre.
\end{proof}

\begin{corollary}[All smooth triples]\label{tq:all-smooth-triples}
For $c=3$, all conclusions of Theorem~\ref{eq:all-smooth-quadrics}
hold as soon as $N\ge18\cdot2^r-12$. In particular every smooth
triple in at least $24$ variables has factorial terminal ordinary
jets and factorial normal generalized jets for two source directions.
\end{corollary}
\begin{proof}
Use $k=6$ and $b=2^r$ in Proposition~\ref{eq:orthogonal-sections}.
The bound is $6(3(b-1)+1)$. Each block is a smooth K3 complete
intersection, and the designated pair sums are smooth off the
vertex. Take simultaneous ordinary reductions as in
Theorem~\ref{qci:charzero}. Use the first-step assertion of
Theorem~\ref{qci:vector-transfer} on these pairs and its general
assertion thereafter. Proposition~\ref{qci:pair} gives exponent
$3\cdot2^{r-1}$ on the selected variables. The surplus variables
raise it to $N-9\cdot2^{r-1}$. The rest of the preceding proof
applies without change.
\end{proof}
\subsection{Exact ordinary invariants}

\begin{corollary}\label{eq:exact-ordinary-invariants}
For every smooth projective intersection of $c$ quadrics in
$N\ge(c+1)(2c+1)$ variables (or $N\ge24$ for $c=3$), put $Y_m=J_m(X)$, let $I_0$ be
its original-constant ideal, and let $o$ be the homogeneous origin.
Then
\begin{equation}\label{eq:orthogonal-13}
\operatorname{lct}(Y_m;I_0)=\operatorname{lct}_o(Y_m;I_0)
   =\operatorname{mld}(\operatorname{Sing}Y_m;Y_m)
   =\begin{cases}N-2c,&m=0,\\N-3c,&m\ge1.\end{cases}
\end{equation}
The minimum singular codimension over all finite local sources of
embedding dimension at most two is exactly $N-3c$.  The latter
minimum is attained by the length-three square-zero source.  The
minimal log discrepancy in \eqref{eq:orthogonal-13} is taken over the whole singular
support.
\end{corollary}

\begin{proof}
For $m=0$, the vertex blowup resolves the cone and has ideal order
one and log discrepancy $N-2c$.  For $m\ge1$, \eqref{eq:orthogonal-12} at $r=1$
gives the lower bound $N-3c$.  Take two orthogonal subspaces
$U_1,U_2$ of the preceding construction, and take nonzero common
zeros $u\in U_1$, $x_1\in U_2$.  Blow up the original-constant
subspace in the ambient jet space and write $x_0=\tau u$.
Divide the order-zero equations by $\tau^2$ and the order-one
equations by $\tau$.  At
$\tau=x_2=\cdots=x_m=0$ the divided equations vanish.  Their
Jacobian has independent blocks of $c$ rows in the $U_1$
coordinates of $u$ and the $U_1$ coordinates of $x_1$.  These
are all the blocks when $m=1$.  For $m\ge2$ there is a further
block in the $U_2$ coordinates of $x_1$, and for each
$3\le j\le m$ a block in the $U_2$ coordinates of $x_{j-1}$.
Orthogonality and smoothness of the two
restricted projective complete intersections give these independent
blocks.  No derivative in $\tau$ is needed.
Hence the divided scheme and its exceptional divisor are smooth
at this point, and the divided scheme is the actual strict
transform there.  Adjunction gives ideal order one and log
discrepancy $N-2c-c=N-3c$.  The contracting action shows that its
centre contains $o$ in its closure, proving all the equalities.

The lower singular-codimension bound is Theorem~\ref{eq:all-smooth-quadrics}.
For the length-three square-zero source, the vertex fibre has
dimension $2N$, while the whole coefficient scheme has dimension
$3(N-c)$.  Its singular codimension is therefore $N-3c$, as claimed.
\end{proof}

\section{An optimal arithmetic seed and an all-prime source bound}
\label{sec:all-prime-fermat-seed}

For a prime $p>d\ge2$, put
\begin{equation}\label{eq:seed-1}
q=p-1,\qquad h=\left\lfloor\frac{p-1}{d}\right\rfloor,
 \qquad
 M_p(d)=\max\left\{d+1,
              \left\lceil\frac{p-1}{h}\right\rceil\right\}.
\end{equation}
The integer $h$ is positive. Write $F_{d,M}=x_1^d+\cdots+x_M^d$.

\begin{proposition}[Exact strong $F$-regularity threshold for the seed]
\label{as:seed}
Over a field of characteristic $p>d$, the Fermat hypersurface
$V(F_{d,M})$ is geometrically strongly $F$-regular if and only if
$M\ge M_p(d)$. Its homogeneous local ring is $F$-pure if and only if
\begin{equation}\label{eq:seed-2}
Mh\ge p-1.
\end{equation}
When $M\ge M_p(d)$, a certificate already occurs at the first
Frobenius:
\begin{equation}\label{eq:seed-3}
x_1 F_{d,M}^{p-1}\notin(x_1^p,\ldots,x_M^p).
\end{equation}
\end{proposition}

\begin{proof}
Put $q=p-1$. The monomial indexed by $\sum n_i=q$ in $F_{d,M}^q$
has coefficient $q!/\prod n_i!\ne0$ and survives precisely when
$n_i\le h$ for every $i$. Thus $Mh\ge q$ is necessary and sufficient
for $F$-purity. Multiplication by $x_1$ lowers the first capacity
by one exactly when $d\mid q$. At $M\ge M_p(d)$ the remaining
capacity is still at least $q$, proving \eqref{eq:seed-3}.
The localization at $x_1$ is regular, so
Lemma~\ref{lem:height-certificate} applies.
For necessity, strong $F$-regularity implies $F$-purity, so \eqref{eq:seed-2}
forces $M\ge\lceil q/h\rceil$. If $2\le M\le d$, the element $x_1$
is a nonzerodivisor modulo $F_{d,M}$, since $x_1$ and $F_{d,M}$ are
relatively prime. For every $Q=p^e$, however,
\[
 \deg\bigl(x_1F_{d,M}^{Q-1}\bigr)
       =1+d(Q-1)>M(Q-1).
\]
Every monomial of that degree is divisible by some $x_i^Q$.
Consequently no Frobenius power can split $x_1$, which contradicts
strong $F$-regularity. The case $M=1$ is nonreduced. Thus $M\ge d+1$
is also necessary, completing the exact threshold.
\end{proof}

\begin{lemma}[A bound uniform in the prime]
\label{as:uniform}
For every prime $p>d\ge3$,
\begin{equation}\label{eq:seed-5}
M_p(d)\le2d-2.
\end{equation}
For $d=2$ one has $M_p(2)=3$. If $d\ge3$ and $2d-1$ is prime,
then $M_{2d-1}(d)=2d-2$, so \eqref{eq:seed-5} is attained in every such degree.
\end{lemma}

\begin{proof}
Continue to write $q=dh+\rho$. Then
$\lceil q/h\rceil=d+\lceil\rho/h\rceil$. If $h=1$, the possibility
$\rho=d-1$ would give $p=2d$, which is not prime. Hence
$\rho\le d-2$. If $h\ge2$, then
\[
 \left\lceil\frac{\rho}{h}\right\rceil
       \le\left\lceil\frac{d-1}{2}\right\rceil\le d-2.
\]
Also $d+1\le2d-2$. These inequalities prove \eqref{eq:seed-5}. For $d=2$, the
prime $p$ is odd, $q=2h$, and \eqref{eq:seed-1} is $\max\{3,2\}=3$.
Finally, for $p=2d-1$ one has $h=1$ and $q=2d-2$, which gives the
asserted equality.
\end{proof}

\begin{corollary}[Every prime greater than the degree]
\label{as:all-sources}
Let $p>d\ge2$, let $r\ge0$, and let
\begin{equation}\label{eq:seed-6}
N\ge M_p(d)d^r.
\end{equation}
For every finite source algebra $A$ of geometric embedding dimension
at most $r$, every $\eta\in A$, and every polynomial
$g\in A[x_1,\ldots,x_N]$ of degree less than $d$, the coefficient
fibre
\[
 \left\{x\in A^N:\ \sum_{i=1}^N x_i^d+g(x)=\eta\right\}
\]
is a geometrically strongly $F$-regular integral complete intersection
of dimension $(N-1)\dim_k A$. The corresponding coefficient morphism
is faithfully flat. In particular, for $d\ge3$ the sufficient bound
\begin{equation}\label{eq:seed-7}
N\ge(2d-2)d^r
\end{equation}
works for every prime $p>d$, with no restriction on the length of $A$.

The same bounds apply to scalar additive convolution of independent
residually degree-$d$ polynomials, with the number of summands replacing
$N$. Here the residue polynomial of each summand is required to have
degree exactly $d$ on every geometric local factor of $A$.
\end{corollary}

\begin{proof}
Starting with Proposition~\ref{as:seed}, apply
Theorem~\ref{qci:vector-transfer} with $c=1$ and $d$ independent
copies at each step. This gives $M_p(d)d^r$ variables after $r$
steps. The proof of Theorem~\ref{thm:fixed-ordinary} now supplies
all sources, extra variables and targets. To pass to independent
summands, restrict each leading form to a line on which it has
nonzero value and rescale over the algebraic closure. The full
residual restriction is the Fermat form. Give these line coordinates
larger weight than the remaining ones. The regular initial sequence
and Proposition~\ref{prop:coefficient-freedom} finish the proof.
\end{proof}

\begin{corollary}[Vector-valued convolution]\label{cor:vector-convolution}
Let $\Phi$ be a polynomial map with $c$ components of degree at
most $d$ over a finite source algebra of geometric embedding
dimension at most $r\ge1$. Suppose the residual degree-$d$ forms
are linearly independent on each geometric local factor.
Write $b=d^{r+1}$ in characteristic zero or at a prime covered
by Theorem~\ref{thm:fixed-ordinary}, and $b=M_p(d)d^r$ at any
other prime $p>d$. For $n\ge cb$ independent copies, the map
\[
                (x_1,\ldots,x_n)\longmapsto\sum_j\Phi(x_j)
\]
is faithfully flat with geometrically integral complete-intersection
fibres of the expected dimension. They have rational singularities
in characteristic zero and are strongly $F$-regular at the stated
primes. Lower terms can vary between copies and an arbitrary
polynomial map in additional independent variables may be added.
\end{corollary}
\begin{proof}
Geometrically, choose $c$ directions whose residual leading images
form a basis. Restrict $b$ copies to each direction and change
target basis. The resulting highest forms are $c$ independent
Fermat blocks. A positive weight on the selected lines dominating
all remaining terms gives their product as initial system with
free complementary coordinates. Apply the scalar result blockwise
and lift the regular initial sequence as above.
\end{proof}
\section{Generalized jets from high collective strength}
\label{sec:high-strength-jets}

An actual linear restriction to one fixed complete intersection suffices
for the complete finite-source conclusion. Universality of high-strength
polynomial mappings supplies such a restriction. In particular, sufficiently
large codimension of the singular locus gives a condition on the original
equations which works for every source length simultaneously.

\subsection{Conventions and the universality input}

Let $\mathbf d=(d_1,\ldots,d_c)$ with $d_i\ge2$, and put
$D=\max_i d_i$. Work geometrically over a field of characteristic zero
or characteristic $p>D$. The strength $\operatorname{str}(g)$ of a
homogeneous form of degree $e$ is the least number of products
\begin{equation}\label{eq:strength-1}
g=\sum_{j=1}^s a_jb_j,
 \qquad 0<\deg a_j<e,\quad \deg b_j=e-\deg a_j,
\end{equation}
with homogeneous factors, and $\operatorname{str}(0)=0$. For a homogeneous
tuple $\mathbf f=(f_i)$ of degrees $\mathbf d$, its collective strength
here means the minimum strength of the combinations within one degree
packet, taken over all nonzero coefficient vectors. Thus a linear
dependence gives collective strength zero.

We use the rank convention in Kazhdan--Ziegler precisely as follows.
For a polynomial $P$ of degree $e$, its non-classical rank
$\operatorname{rk}_{\mathrm{nc}}(P)$ is the Schmidt rank of its
polarization $\widetilde P$ on $V^e$. In Schmidt rank, the factors need
not be homogeneous and have degrees strictly less than $e$.
For a tuple, take the minimum over all nonzero coefficient vectors,
allowing combinations of different degrees and assigning rank zero
to the zero polynomial.

Let $\mathcal U(\mathbf d,m)\ge2$ be an integer bound from
Kazhdan--Ziegler \cite[Theorem~2.13]{KZ}, with its auxiliary parameter $t=1$. Thus, over
every algebraically closed field, a tuple of non-classical rank at
least $\mathcal U(\mathbf d,m)$ has the following property: every
tuple of polynomials of degrees at most $\mathbf d$ in $m$ variables
is obtained from it by one affine linear substitution. This bound is
uniform in the ground field and the original number of variables.
Their Remark~2.8 makes the bound effective and polynomial in $m,c$
for fixed $D$. We may and do enlarge it to be nondecreasing in $m$.

\begin{lemma}[The rank conventions]
\label{hj:rank-conventions}
If $P$ has degree $e\le D$ and homogeneous top part $g$, then
\begin{equation}\label{eq:strength-2}
\operatorname{str}(g)
          \le(e-1)\operatorname{rk}_{\mathrm{nc}}(P).
\end{equation}
Consequently collective strength at least
$(D-1)(\rho-1)+1$ implies non-classical rank at least $\rho$ for
the whole tuple, including scalar combinations of different degrees.
\end{lemma}

\begin{proof}
Polarization satisfies
$\widetilde P(x,\ldots,x)=e!g(x)$. Write the polarized form as $s$
products whose factors have degrees less than $e$, and restrict to
the diagonal. Taking the homogeneous component of degree $e$ in
each product gives at most $e-1$ products of positive complementary
degrees. Division by $e!$ is allowed under the characteristic
hypothesis, proving \eqref{eq:strength-2}. The top part of a nonzero mixed-degree
linear combination belongs to a single degree packet. Apply \eqref{eq:strength-2}
there and use that the rank is an integer.
\end{proof}

\begin{lemma}[Singular codimension forces collective strength]
\label{hj:singular-strength}
Suppose $X=V(f_1,\ldots,f_c)\subset\mathbb A^N$ is a homogeneous
complete intersection of codimension $c$. Put
\begin{equation}\label{eq:strength-3}
\sigma=\operatorname{codim}_{X}\operatorname{Sing}X,
\end{equation}
where the singular locus is taken geometrically and with its reduced
support. Then every nonzero combination $g$ in a single degree packet
satisfies
\begin{equation}\label{eq:strength-4}
2\operatorname{str}(g)\ge\sigma+1.
\end{equation}
\end{lemma}

\begin{proof}
Replace one equation in its degree packet by $g$ using an invertible
scalar change of generators. If \eqref{eq:strength-1} has $s$ terms, the common zero
set of its $2s$ factors and the other $c-1$ equations is contained
in $\operatorname{Sing}X$: the row of the Jacobian belonging to $g$
vanishes on this set. All equations are homogeneous of positive
degree. Their common zero set has dimension at least
$N-(2s+c-1)$ by the height theorem, and hence
\[
      N-c-\sigma=\dim\operatorname{Sing}X
                       \ge N-(2s+c-1).
\]
This is \eqref{eq:strength-4}. This argument uses the singular locus of the actual
complete intersection, rather than requiring every hypersurface in
its linear system to have an isolated singularity.
\end{proof}

\subsection{A fixed restriction controls every coefficient system}

Fix a source embedding-dimension bound $r\ge1$ and set
\begin{equation}\label{eq:strength-5}
M_r=\sum_{i=1}^c d_i^{r+1},\qquad
 \rho_r=\mathcal U(\mathbf d,M_r),\qquad
 b_r=2(D-1)(\rho_r-1).
\end{equation}
The integer $b_r$ is a sufficient bound.
For fixed $D$ it is bounded by a polynomial in $M_r$ and $c$.

\begin{proposition}[One simultaneous restriction]
\label{hj:restriction}
Let $k$ be any field, and let $\mathbf f=(f_i)$ be homogeneous of
degrees $\mathbf d$ in $N$ variables. Suppose that, after extension
to an algebraic closure, one linear map
$L:\bar k^{M_r}\longrightarrow\bar k^N$
gives the simultaneous restrictions
\begin{equation}\label{eq:strength-6}
f_i(Ly)=g_i(y),\qquad
 g_i=\sum_{a\in\{0,\ldots,d_i-1\}^r}
                      \prod_{j=0}^{d_i-1}y_{i,a,j},
\end{equation}
where the variables on the right are independently labelled.
For every finite source algebra $A$ of geometric embedding dimension
at most $r$, every coefficient fibre of $\mathbf f$ is a geometrically
integral complete intersection of dimension
\begin{equation}\label{eq:strength-7}
(N-c)\dim_k A.
\end{equation}
It has rational singularities in characteristic zero and is
geometrically strongly $F$-regular in every positive characteristic.
The coefficient morphism is faithfully flat.

The conclusion holds for every tuple $F_i\in A[x_1,\ldots,x_N]$
with $\deg F_i\le d_i$ whose residual top-degree tuple admits the stated
restriction at every geometric local factor of $A$. In particular, all
targets, all source-valued lower-degree terms, and arbitrary
nilpotent top-degree coefficient terms are included. The same linear
restriction works independently of the source length and multiplication law.
\end{proposition}

\begin{proof}
First work over an algebraically closed field and fix the tuple
$\mathbf f$ and its restriction \eqref{eq:strength-6}.
Propositions~\ref{prop:residue} and~\ref{prop:splitting-model}
give integral complete intersections with strong $F$-regularity
for all sources in positive characteristic. Their products have
the same properties. In characteristic zero dense reduction gives
rational singularities \cite{Hara,MehtaSrinivas}.

The linear map $L$ is injective. Indeed, if $Lv=0$, then
$\partial_vg_i=0$ for every $i$. The monomials
$\prod_{h\ne j}y_{i,a,h}$ occurring in these directional derivatives
are distinct. Their coefficients are exactly the coordinates
$v_{i,a,j}$, so all those coordinates vanish.

Extend $L$ to a choice of coordinates $(y,z)$ on $\mathbb A^N$.
Give every $A$-coefficient variable of $y$ weight two, and every
$A$-coefficient variable of $z$ weight one. A degree-$d_i$ term
involving $z$ has weight at most $2d_i-1$, while the restricted
terms have weight $2d_i$. Consequently the initial coefficient
equations of $f_i$ are precisely all coefficient equations of
$g_i$, with the $z$-coefficient variables free. They form a regular
sequence, so they generate the entire initial ideal. The positive filtered degeneration lifts these conclusions as
in Proposition~\ref{prop:coefficient-freedom}, first to the original
homogeneous tuple and then, using the maximal-ideal filtration of
the source, to arbitrary terms with the stated residual leading
forms and arbitrary targets.

After extending the ground field to an algebraic closure, a finite
source is a product of local sources. The coefficient fibres are
the corresponding products, so their dimensions add and their
geometric properties persist. The same argument proves the
assertions after any field extension. All fibres are nonempty
complete intersections of the common dimension \eqref{eq:strength-7}; their
nonemptiness also follows from the filtered degeneration of the
nonzero model coordinate ring. Miracle flatness for the map from
the affine coefficient space to $A^c$ gives flatness, and
nonempty geometric fibres give faithful flatness.
\end{proof}

\begin{theorem}[High-rank coefficient fibres over every finite source]
\label{hj:high-rank}
Let $\mathbf f=(f_i)$ be homogeneous of degrees $\mathbf d$ in $N$
variables, over a field of characteristic zero or characteristic $p>D$.
If its geometric non-classical rank is at least $\rho_r$, every
conclusion of Proposition~\ref{hj:restriction} holds. In particular,
all finite sources of geometric embedding dimension at most $r$,
every target and every source-valued coefficient tuple with such
residual top forms are included, with no bound on source length.
\end{theorem}

\begin{proof}
Over an algebraic closure, universality gives an affine map
$y\mapsto a+Ly$ with $f_i(a+Ly)=g_i(y)$ for the models \eqref{eq:strength-6}.
Taking the homogeneous component of degree $d_i$ gives
\begin{equation}\label{eq:strength-8}
f_i(Ly)=g_i(y).
\end{equation}
Thus Proposition~\ref{hj:restriction} applies. For source-valued
coefficients, apply the same argument to the residual top tuple
at each geometric local factor of the source. The characteristic
restriction enters only through universality and the rank comparison;
the transport proposition itself holds in every characteristic.
\end{proof}

\begin{theorem}[A singular-codimension criterion]
\label{hj:singular-codimension}
Let $X=V(f_1,\ldots,f_c)\subset\mathbb A^N$ be a homogeneous
complete intersection of degrees $\mathbf d$ over a field of
characteristic zero or characteristic greater than $D$. If
\begin{equation}\label{eq:strength-9}
\operatorname{codim}_X\operatorname{Sing}X
                                  \ge b_r,
\end{equation}
then every assertion of Theorem~\ref{hj:high-rank} holds, with
all its source, coefficient and target quantifiers.

In particular it holds for \emph{every} smooth projective complete
intersection of these degrees whenever
\begin{equation}\label{eq:strength-10}
N\ge c+b_r.
\end{equation}
For fixed maximal degree $D$, one can choose a constant $C_D$
such that a sufficient ambient bound has the form
\begin{equation}\label{eq:strength-11}
N\ge c+C_D\left(c+\sum_i d_i^{r+1}\right)^{C_D}.
\end{equation}
The constant is independent of the characteristic $p>D$, source
length, source multiplication and target value.
\end{theorem}

\begin{proof}
By Lemma~\ref{hj:singular-strength}, condition \eqref{eq:strength-9} gives
\[
 \operatorname{str}(g)\ge
       \left\lceil\frac{b_r+1}{2}\right\rceil
       =(D-1)(\rho_r-1)+1
\]
for every nonzero same-degree combination. Lemma~\ref{hj:rank-conventions}
therefore gives non-classical rank at least $\rho_r$, and
Theorem~\ref{hj:high-rank} applies. For a smooth projective complete
intersection the affine cone is smooth away from its vertex.
Since every degree is at least two, the vertex is singular and
$\sigma=N-c$, proving \eqref{eq:strength-10}. The effectiveness statement for
$\mathcal U$ gives \eqref{eq:strength-11}, after increasing $C_D$ if necessary.
\end{proof}

\subsection{One coefficient open, source families and stronger consequences}

\begin{corollary}[A simultaneous coefficient open]
\label{hj:coefficient-open}
Fix $\mathbf d,r,N$ with $N>c$. In the coefficient space of homogeneous tuples
of degrees $\mathbf d$ over $\mathbb Z[1/D!]$, the locus on which
the geometric zero fibre is a complete intersection and satisfies
\eqref{eq:strength-9} is Zariski open. Every geometric point of this one open has
the conclusions of Theorem~\ref{hj:high-rank} for every finite
source of embedding dimension at most $r$, simultaneously at
all lengths. When $N\ge c+b_r$, it contains the entire locus of
smooth projective complete intersections.

If the source algebra varies in any finite locally free family of
fixed rank, with geometric embedding dimensions at most $r$, the
corresponding coefficient morphism over this open is faithfully
flat with the stated geometric fibre properties. The same assertion
allows source-valued coefficient tuples whose residual top tuples
lie in this open at every geometric local source factor.
\end{corollary}

\begin{proof}
The expected-codimension condition for the projective homogeneous
intersection is open. On that locus the singular support is defined
by the equations and the $c\times c$ Jacobian minors. Its projective
incidence family is proper over the coefficient space, so upper
semicontinuity of fibre dimension makes the singular-codimension
condition open. The affine vertex causes no exception: it is present
in every fibre, and the codimension condition is equivalent to a
bound on the projective singular locus, with the empty locus included.
This construction defines one finite-type open, without an
intersection indexed by source length.

For a source family, coefficient spaces are vector bundles over
the parameter scheme. They are flat over that scheme, and every
geometric fibre of the coefficient morphism is flat by the theorem.
The fibrewise flatness criterion gives flatness of the relative
coefficient morphism. Its geometric fibres are nonempty, so it is
surjective. The singularity assertions are assertions about these
geometric fibres, supplied pointwise by the same theorem.
\end{proof}

\begin{lemma}[Square-zero sources and singular codimension]
\label{hj:square-zero-codimension}
Let $Y$ be a geometrically integral complete intersection of
dimension $n$ over a perfect field. If, for
\[
       B_s=k[\epsilon_1,\ldots,\epsilon_s]/(\epsilon_i\epsilon_j)
       \quad(s\ge1),
\]
the full scheme $J_{B_s}(Y)$ is normal and of expected dimension
$(s+1)n$, then
\begin{equation}\label{eq:strength-12}
\operatorname{codim}_Y\operatorname{Sing}Y
                                                    \ge s+2.
\end{equation}
\end{lemma}

\begin{proof}
Stratify the singular locus by the Jacobian corank $\delta\ge1$.
On a stratum of codimension $k$ in $Y$, the coefficient fibre of
the centre map is the $s$th power of the tangent space and has
dimension $s(n+\delta)$. Its inverse image therefore has
codimension $k-s\delta$ in the expected coefficient scheme.
Every such point is singular: the constant coefficient equations
already have deficient Jacobian rank, and each of the $s$ further
equation groups has rank at most its number of equations.
Normality forces $k-s\delta\ge2$. Thus $k\ge s\delta+2\ge s+2$
on every stratum, proving the assertion.
\end{proof}

\begin{corollary}[Terminality and factoriality from shifted bounds]
\label{hj:shifted-singularities}
Let $A$ have geometric embedding dimension at most $r$ and let
$Y$ be any coefficient fibre in Theorem~\ref{hj:high-rank},
including the allowed source-valued coefficients. If its residual
top tuple satisfies the rank or singular-codimension hypothesis
with $r+1$ in place of $r$, then $Y$ is terminal in characteristic
zero. If the hypothesis holds with $r+s$ in place of $r$, $s\ge1$,
then $\operatorname{codim}_Y\operatorname{Sing}Y\ge s+2$ in
every stated characteristic. In particular the $r+2$ bound gives
geometric local factoriality in characteristic zero and every
characteristic $p>D$.
\end{corollary}

\begin{proof}
Every ordinary jet of $Y$ is the corresponding coefficient fibre
with source $A\otimes_k k[t]/(t^{m+1})$, of embedding dimension
at most $r+1$. It is normal by the theorem. The normal-jet
criterion for local complete intersections proves characteristic-zero
terminality. Similarly $J_{B_s}(Y)$ is a coefficient fibre over
$A\otimes_k B_s$, of embedding dimension at most $r+s$.
It is normal of expected dimension, so Lemma~\ref{hj:square-zero-codimension}
applies. At $s=2$, the complete intersection is regular in
codimension three, and local complete-intersection parafactoriality
gives local factoriality.
\end{proof}

\begin{corollary}[The full normal range from one restriction]\label{hj:fermat-strengthening}
In characteristic zero or characteristic $p>D$, assume the
hypotheses of Theorem~\ref{hj:high-rank} or
Theorem~\ref{hj:singular-codimension}. If $M_r=\nu_{r+1}$, then
every coefficient fibre through embedding dimension $r+1$ is
geometrically integral, normal and factorial. Through embedding
dimension $r$ it is terminal. For the exceptional single quadric
at $r=1$ the same holds with $\mathcal U((2),5)$ in place of
$\mathcal U((2),4)$ in the bounds.
\end{corollary}
\begin{proof}
Extend the algebraically closed field to contain independent
parameters and restrict to a geometric generic tuple in $\nu_{r+1}$
variables. Universality gives the substitution, and its linear
part realizes the leading tuple. The restriction is injective
since a generic tuple has no common vanishing directional derivative.
Indeed this is an open rank condition, witnessed by disjoint
products as in Proposition~\ref{hj:restriction}, or by a
nondegenerate five-variable quadric in the exceptional case.
Theorems~\ref{main:integrality} and~\ref{main:regularity} and
Corollary~\ref{cor:all-p-generic} give normality through $r+1$.
Lifting the regular initial sequence as in
Proposition~\ref{hj:restriction} preserves normality by the
Jacobian-minor bound. At the residual cone it even gives singular
codimension at least $\nu_{r+1}-c\ge4$, since the restricted
cone is smooth off its vertex. Proposition~\ref{prop:factorial}
therefore gives affine factoriality, also for the perturbed
fibres. Ordinary jets and the terminal jet criterion
\cite{EinMustata,ISh} give terminality through $r$.
\end{proof}

Thus for every smooth projective hypersurface the iterated jets in
Musta\c{t}\u{a}'s Question~5.10 are integral above a bound depending
only on the degree and the number of directions. The same restriction
controls arbitrary ungraded sources of unbounded length.

\section{A single resolution for every square-zero source}
\label{sec:square-zero-sources}
Let $S=V(f_1,\ldots,f_c)\subset\PP^{N-1}$ be a smooth geometrically
integral complete intersection, with $d_i=\deg f_i\ge2$. Write $X$
for its affine cone. For $r\ge1$ set
\[
 A_r=k[\epsilon_1,\ldots,\epsilon_r]/(\epsilon_1,\ldots,\epsilon_r)^2,
 \quad Y=J_{A_r}(X),\quad
 \Delta_r=\sum_i(d_i+r(d_i-1)),\quad \delta=N-\Delta_r .
\]
In coordinates $x+\sum_j y_j\epsilon_j$ the equations are
\begin{equation}\label{sqzero:eq}
 f_i(x)=D_{y_j}f_i(x)=0,\qquad
 D_yf_i(x)=\sum_{\ell=1}^N y_\ell\partial_\ell f_i(x).
\end{equation}
Put $\fa=(x_1,\ldots,x_N)$ and $Z=V(\fa)\subset Y$.

\begin{theorem}[Exact square-zero thresholds]\label{sqzero:classification}
Geometric integrality holds exactly for $N>c(r+1)$ and geometric
normality exactly for $N\ge c(r+1)+2$. In the integral range $Y$
is a complete intersection of dimension $(r+1)(N-c)$ with singular
locus $Z=\A^{rN}$. In the normal range the blowup of $Z$ is a log
resolution with one smooth prime divisor $D$ and
\[
 K_T-\pi^*K_Y=(\delta-1)D,\qquad
 \mld(\eta_Z;Y)=
 \begin{cases}\delta&\delta\ge0,\\-\infty&\delta<0.\end{cases}
\]
Log canonicity, canonicity and terminality are equivalent respectively
to $\delta\ge0,1,2$. In characteristic zero rational singularities
are equivalent to $\delta\ge1$.
\end{theorem}
\begin{proof}
Work over the algebraic closure. Off $Z$ the $r$ tangent vectors
give a vector bundle of rank $r(N-c)$ over the punctured cone.
Its dimension $b=(r+1)(N-c)$ is a lower bound for the dimension
of every component. If $rN\ge b$, the proper closed set $Z$ prevents
integrality. Normality also fails since every component of this
homogeneous cone contains the origin. If $rN<b$, the smooth open
is dense and the equations form a regular sequence. Generic smoothness
and Cohen--Macaulayness give reducedness. On $Z$ the first $c$
Jacobian rows vanish, so the singular codimension is
$b-rN=N-c(r+1)$. Apply Serre's criterion.

Let $E$ be the kernel of the surjection
$\cO_S^N\to\bigoplus_i\cO_S(d_i-1)$ given by the gradients.
In an ambient blowup chart $x=tu$, the equations of
\eqref{sqzero:eq} become $t^{d_i}f_i(u)=t^{d_i-1}D_{y_j}f_i(u)=0$.
Dividing out these powers gives
\[
 T=\operatorname{Tot}_S(\cO_S(-1)\oplus E^{\oplus r}),\qquad
 D=\operatorname{Tot}_S(E^{\oplus r}).
\]
This smooth bundle has $t\ne0$ dense, hence is the scheme-theoretic
strict transform and the blowup of $\fa$. The exceptional divisor
dominates $Z$ by properness. Adjunction subtracts $\Delta_r$ from
the ambient discrepancy $N-1$.

For every valuation of a prime divisor $F$ centred over $Z$,
\[
 A_Y(F)=A_{T,D}(F)+\delta\ord_F D .
\]
The smooth pair has nonnegative log discrepancies, with equality
only for $D$. This proves the nonnegative case and the three
criteria. If $\delta<0$, at the generic point of a prime divisor
of $D$ dominating $Z$ take transverse monomial
weights $(m,1)$ with weight $m$ on a local equation of $D$.
Such a centre exists since the generic fibre has positive dimension.
The log discrepancy $m\delta+1$ tends to $-\infty$.
Finally $Y$ is Gorenstein, so in characteristic zero the rational
and canonical conditions agree.
\end{proof}

The fibre over $y$ is the simultaneous polar intersection
$f_i(u)=D_{y_j}f_i(u)=0$ in $\PP^{N-1}$. In characteristic zero
the general fibre is smooth of dimension $N-c(r+1)-1$, with
canonical bundle $\cO(-\delta)$ by adjunction. At $\delta=0$
one obtains K3 surfaces from a cubic in five variables with $r=1$,
or from three quadrics in $3(r+2)$ variables after the $3r$
linear equations. Two quadrics in $2(r+2)$ variables give genus-one
curves.

\begin{corollary}[The Nash problem]\label{sqzero:nash}
In the normal range over an algebraically closed field of
characteristic zero the Nash map is bijective. Its source and
target are singletons, with valuation $\ord_D$.
\end{corollary}
\begin{proof}
Every arc centred in $Z$ and generically off $Z$ lifts uniquely
to $T$. Arcs on $T$ centred on $D$ form an irreducible family by
smoothness, with contact order one on a dense open. Their generic
valuation is $\ord_D$, so the closure of the image is the unique
Nash component. Its divisor is essential by the Nash map theorem
\cite{IKnash}. Any essential valuation must have centre an
irreducible component of $\pi^{-1}(Z)$, hence the divisor $D$ itself.
\end{proof}

\begin{theorem}[The class group and all vertex powers]\label{sqzero:powers}
In the normal range,
\[
 \Cl Y=\Pic S/\Z[\cO_S(1)],\qquad
 \pi_*\cO_T(-jD)=\fa^j=\overline{\fa^j}\quad (j\ge0).
\]
The Rees algebra of $\fa$ is normal. The scheme $Y$ is geometrically
factorial if $\dim S\ge3$. The only smaller case is $(c,r,N)=(1,1,4)$.
In characteristic zero, for all real $\lambda\ge0$,
\[
 \mathcal J(Y,\fa^\lambda)
       =\fa^{\max(0,\lfloor\lambda\rfloor-\delta+1)} .
\]
In particular for $\delta\ge1$ the jumping numbers are exactly
$\delta,\delta+1,\ldots$.
\end{theorem}
\begin{proof}
Localize the class group of $T$ off $D$. The bundle projection
identifies $\Pic T$ with $\Pic S$ and $\cO_T(D)$ with the pullback
of $\cO_S(-1)$. Now $\codim_Y Z\ge2$, giving the quotient formula.
Apply Grothendieck--Lefschetz \cite{SGA2} in dimension at least three.
The normality inequality gives $\dim S\ge cr+1$.

Grade the coordinate domain by $\deg x_i=1$ and $\deg y_{ij}=0$.
Its degree-$\ge j$ part is $\fa^j$. The least degree in a nonzero
element is its order at $D$, as substitution of $x=tu$ shows
on a chart meeting the generic point. Thus the powers are valuation
ideals. Normality gives the pushforward formula and integral closure
of all powers gives normality of the Rees algebra. On the resolution,
\[
 \mathcal J(Y,\fa^\lambda)=
 \pi_*\cO_T((\delta-1-\lfloor\lambda\rfloor)D).
\]
For a nonnegative multiple of $D$ the pushforward is $\cO_Y$ by
normality. Otherwise use the power formula. Successive powers are
distinct since $x_i^j$ has degree exactly $j$ for any nonzero $x_i$.
\end{proof}

\begin{theorem}[Projective crepant resolutions]\label{sqzero:crepant}
In characteristic zero in the normal range $Y$ admits a projective
crepant resolution exactly when $N=\Delta_r+1$. The blowup above
is then crepant.
\end{theorem}
\begin{proof}
The discrepancy gives existence for $\delta=1$ and excludes
canonicity for $\delta\le0$. For $\delta\ge2$ the exceptional
case of Theorem~\ref{sqzero:powers} is impossible since there
$\delta=5-2d_1\le1$. A crepant resolution would be small by
terminality. On a small projective resolution a relatively ample
divisor is the pullback of its pushforward by factoriality, contrary
to positivity on a contracted curve. Such a curve exists by
singularity and normality of $Y$.
\end{proof}

\begin{proposition}[Stringy invariants]\label{sqzero:stringy}
In the normal range, writing $\mathbb L=[\A^1]$, one has
\[
 [Y]=\mathbb L^{rN}+[S](\mathbb L-1)\mathbb L^{r(N-c)}.
\]
For $\delta\ge1$ in characteristic zero the stringy motive is
\[
 \mathcal E_{\rm st}(Y)=[S]\mathbb L^{r(N-c)}
            \frac{(\mathbb L-1)\mathbb L^\delta}{\mathbb L^\delta-1}.
\]
Over $\mathbb C$ replace $[S]$ by $E(S;u,v)$ and $\mathbb L$ by $uv$
for the stringy Hodge--Deligne function. Thus $e_{\rm st}(Y)=e(S)/\delta$.
\end{proposition}
\begin{proof}
Stratify into $Z$ and $T\setminus D$. The one-divisor resolution
formula \cite{BatyrevSt} replaces $[Z]$ by
$[D](\mathbb L-1)/(\mathbb L^\delta-1)$ in the localized completed
Grothendieck ring. Use $[D]=[S]\mathbb L^{r(N-c)}$ and specialize.
\end{proof}

\begin{corollary}[Perturbations and sharp scalar convolution]\label{sqzero:scalar}
In characteristic zero all target fibres, with arbitrary coefficients
over $A_r$ preserving the residual highest forms, are rational
integral complete intersections of the expected dimension when
$\delta\ge1$, and terminal when $\delta\ge2$. The coefficient maps
are faithfully flat. The conclusions hold for products of geometric
local factors satisfying the respective bounds.
For sums of independent scalar polynomials of residual degree $d\ge2$,
the least numbers of summands guaranteeing these conclusions over
$A_r$ are respectively
\[
                   d+r(d-1)+1,\qquad d+r(d-1)+2.
\]
\end{corollary}
\begin{proof}
Apply the weights of Proposition~\ref{prop:coefficient-freedom} to
\eqref{sqzero:eq}, since $\gr A_r=A_r$. Apply them also to every
ordinary jet, giving each derivative coordinate its original
variable's weight. The leading systems are precisely the ordinary
jets of $Y$. By \eqref{eq:jet-criteria} they are integral for
$\delta\ge1$ and normal for $\delta\ge2$, with the expected dimension.
Lemma~\ref{lem:regular-initial} transfers these properties, and the
same jet criteria give the conclusions. Miracle flatness and
nonemptiness give faithful flatness. For the scalar assertion take
one pure-power direction per summand as in the proof of
Theorem~\ref{main:scalar}. The initial model is Fermat times an
affine space. The pure powers themselves give necessity by
Theorem~\ref{sqzero:classification}.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[The Nash map for a pencil of products]\label{q:pencil}
Let $A$ be a local algebra over $\mathbb C$ with
$\mathfrak m^3=0$ and Hilbert function $(1,r,2)$. Suppose the
pencil of quadratic forms dual to multiplication has $r$ distinct
singular members, with $r\ge4$. For the cone $X$ over a smooth
quadric, is the Nash map of $J_A(X)$ bijective whenever this jet
scheme is normal and integral? Can the set of essential valuations
over the vertex fibre change when the cross-ratios of those members
vary?
\end{question}

\end{document}